%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{front/style}
\newtheorem*{fullrange}{Theorem (Connectivity and mixing)}
\newtheorem*{mainresult}{Main theorem}
\newcommand{\shorttitle}{Optimal mixing on random regular graphs}
\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{ink}{\sffamily\bfseries #1}\quad}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\pr}{\mathbb P}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cJ}{\mathcal J}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\JS}{\textsc{JS}}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\paperauthors}{Magnús M. Halldórsson and Chhaya Trehan}
\author{\paperauthors}
\hypersetup{
  pdftitle={Optimal mixing and the connectivity threshold for random regular graph colourings},
  pdfauthor={\paperauthors}
}
\newcommand{\fr}{f_{\min}}

\newcommand{\band}{\mathcal B}
\input{front/figures}
\begin{document}
\input{front/intro}
% Roman numerals distinguish the overview and results from the proof
% sections, which keep the numbering of the mathematical source.
\begingroup
\renewcommand{\thesection}{\Roman{section}}
\renewcommand{\theHsection}{opening.\arabic{section}}
\input{front/overview}
\input{front/results}
\endgroup
\setcounter{section}{0}
\input{front/guide}
\input{heritage/heritage}
\clearpage
\input{entropy/criterion}
\input{entropy/derivative}
\input{entropy/decay}
\input{connectivity/application}
\input{connectivity/graphs}
\input{connectivity/tangent}
\input{connectivity/count}
\input{connectivity/redraw}
\input{connectivity/paths}
\input{mixing/forms}
\input{mixing/empirical}
\input{mixing/flow}
\input{mixing/sign}
\input{mixing/conditional}
\input{mixing/spatial}
\input{mixing/sweep}
\input{mixing/levels}
\input{mixing/weights}
\input{mixing/finish}
\input{mixing/degree}
\input{isolation/frozen}
\input{isolation/coarse}
\input{isolation/matching}
\input{isolation/number}

\input{front/sampler}
\input{front/references}
\end{document}

%% file: front/style.tex
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\makeatletter
\IfFileExists{T1SourceSansPro-TLF.fd}{%
  \def\SourceSansPro@scale{.94}%
  \def\bfseries@sf{b}\def\mdseries@sf{m}%
}{}
\makeatother
\usepackage{microtype,xcolor,booktabs,array,enumitem,titlesec,fancyhdr}
\usepackage[textwidth=448pt,top=24mm,bottom=25mm,headheight=16pt,
  headsep=12pt,footskip=23pt]{geometry}
\usepackage{tikz,needspace}
\definecolor{ink}{HTML}{1A3443}
\definecolor{accent}{HTML}{096860}
\definecolor{muted}{HTML}{526671}
\usepackage[unicode,colorlinks,linkcolor=accent,citecolor=accent,
 urlcolor=accent,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[1]
\titleformat{\section}{\sffamily\bfseries\LARGE\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\thesubsection}{.65em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\normalsize\color{ink}}{}{0pt}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\section}{0pt}{13pt plus 3pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\titlespacing*{\subsubsection}{0pt}{7pt plus 1pt}{2pt}
\titlespacing*{\paragraph}{0pt}{5pt}{.45em}
\fancypagestyle{first}{\fancyhead{}}
\newtheoremstyle{result}{6pt}{6pt}{\itshape}{}{\bfseries\sffamily\color{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}

\newcommand{\cP}{\mathcal P}

\newcommand{\cD}{\mathcal D}

\newcommand{\KL}[2]{D\!\left(#1\middle\Vert #2\right)}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sectionref}[1]{Section~\ref{#1}}
\newcommand{\fronttitle}[3]{%
 \thispagestyle{first}
 \noindent{\sffamily\small\bfseries\color{accent}#1\par}
 \vspace{8pt}
 \noindent{\sffamily\bfseries\fontsize{24}{27}\selectfont\color{ink}#2\par}
 \vspace{8pt}
 \noindent{\sffamily\Large\color{ink}#3\par}
 \noindent{\sffamily\normalsize Department of Computer Science, Reykjavik University, Reykjavík, Iceland\par}
 \noindent{\small\href{mailto:mmh@ru.is}{\nolinkurl{mmh@ru.is}}\quad
 \href{mailto:chhayat@ru.is}{\nolinkurl{chhayat@ru.is}}\par}
 \vspace{4pt}
 \noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par\vspace{4pt}}

%% file: front/figures.tex
\definecolor{vertex1}{HTML}{AE3848}
\definecolor{vertex2}{HTML}{275994}
\definecolor{vertex3}{HTML}{087459}
\definecolor{vertex4}{HTML}{925212}
\tikzset{
  example edge/.style={draw=muted,line width=.95pt,line join=round},
  example vertex/.style={circle,fill=vertex#1,text=white,inner sep=0pt,
    minimum size=16pt,font=\sffamily\bfseries\small},
  example caption/.style={text=ink,font=\sffamily\small,inner sep=1pt},
  example arrow/.style={->,>=stealth,draw=accent,line width=1pt}
}

\newcommand{\cyclewithleaf}[4]{%
  \draw[example edge] (90:32pt)--(30:32pt)--(-30:32pt)--
    (-90:32pt)--(-150:32pt)--(150:32pt)--cycle;
  \draw[example edge] (0,32pt)--(0,60pt);
  \foreach \pos/\col in {0/#1,1/#2,2/3,3/#1,4/#2,5/3}
    \node[example vertex=\col] at ({90-60*\pos}:32pt) {\col};
  \node[example vertex=#3] at (0,60pt) {#3};
  \node[example caption] at (16pt,60pt) {$u$};
  \node[example caption] at (0,-55pt) {#4};
}
\newcommand{\showtrappedcycle}{%
  \begin{tikzpicture}
    \begin{scope}[xshift=-150pt]
      \cyclewithleaf{1}{2}{2}{\textbf{A}\quad Start here}
    \end{scope}
    \draw[example arrow,<->] (-103pt,5pt)--(-47pt,5pt)
       node[midway,above=4pt,example caption] {Recolour $u$};
    \cyclewithleaf{1}{2}{3}{\textbf{B}\quad Only $u$ has changed}
    \draw[muted!50,line width=.45pt] (74pt,-39pt)--(74pt,65pt);
    \begin{scope}[xshift=150pt]
      \cyclewithleaf{2}{1}{1}{\textbf{C}\quad Swap red and blue in A}
    \end{scope}
  \end{tikzpicture}%
}

\newcommand{\showfourcolourpath}{%
  \begin{tikzpicture}
    \begin{scope}[xshift=-168pt]
      \cyclewithleaf{1}{2}{2}{\textbf{A}\quad Start}
    \end{scope}
    \begin{scope}[xshift=-56pt]
      \cyclewithleaf{4}{2}{2}{Red is unused}
    \end{scope}
    \begin{scope}[xshift=56pt]
      \cyclewithleaf{4}{1}{1}{Blue is unused}
    \end{scope}
    \begin{scope}[xshift=168pt]
      \cyclewithleaf{2}{1}{1}{\textbf{C}\quad Target}
    \end{scope}
    \foreach \arrowx/\steps in {-112/2,0/3,112/2}
      \draw[example arrow] (\arrowx pt-15pt,0pt)--(\arrowx pt+15pt,0pt)
        node[midway,above=3pt,example caption,font=\sffamily\footnotesize] {\steps~moves};
  \end{tikzpicture}%
}

\newcommand{\fivecycleexample}[5]{%
  \draw[example edge] (90:36pt)--(18:36pt)--(-54:36pt)--
    (-126:36pt)--(162:36pt)--cycle;
  \foreach \pos/\col in {0/1,1/#1,2/#2,3/1,4/#1}
    \node[example vertex=\col] at ({90-72*\pos}:36pt) {\col};
  \foreach \pos/\sgn in {0/#3,1/#3,2/#3,3/#3,4/#4}
    \node[inner sep=0pt,text=ink] at ({54-72*\pos}:42pt) {$\sgn$};
  \draw[example arrow] (135:12pt) arc (135:-120:12pt);
  \node[example caption] at (0,-59pt) {Sum $#5$};
}
\newcommand{\showsignedcycles}{%
  \begin{tikzpicture}
    \begin{scope}[xshift=-82pt]
      \fivecycleexample{2}{3}{+}{-}{+3}
    \end{scope}
    \begin{scope}[xshift=82pt]
      \fivecycleexample{3}{2}{-}{+}{-3}
    \end{scope}
  \end{tikzpicture}%
}

\newcommand{\pathexample}[3]{%
  \draw[example edge] (-33pt,0)--(33pt,0);
  \foreach \pos/\col/\name in {-1/#1/u,0/#2/v,1/3/w}{
    \node[example vertex=\col] at ({33*\pos*1pt},0) {\col};
    \node[inner sep=0pt,text=ink] at ({33*\pos*1pt},17pt) {$\name$};
  }
  \node[example caption] at (0,-22pt) {#3};
}
\newcommand{\showreleasedcolour}{%
  \begin{tikzpicture}
    \begin{scope}[xshift=-135pt]
      \pathexample{2}{1}{$v$ cannot move}
    \end{scope}
    \draw[example arrow] (-86pt,0)--(-50pt,0);
    \pathexample{3}{1}{Blue is free at $v$}
    \draw[example arrow] (50pt,0)--(86pt,0);
    \begin{scope}[xshift=135pt]
      \pathexample{3}{2}{$v$ takes blue}
    \end{scope}
  \end{tikzpicture}%
}

\newcommand{\neighbourcase}[3]{%
  \draw[example edge] (-27pt,0)--(27pt,0);
  \node[example vertex=#1] at (-27pt,0) {#1};
  \node[example vertex=1] at (0,0) {1};
  \node[example vertex=#2] at (27pt,0) {#2};
  \node[example caption] at (0,-21pt) {#3};
}
\newcommand{\showneighbours}{%
  \begin{tikzpicture}
    \begin{scope}[xshift=-155pt]
      \neighbourcase{2}{2}{Can take green (3)}
    \end{scope}
    \begin{scope}[xshift=-51pt]
      \neighbourcase{2}{3}{No change}
    \end{scope}
    \begin{scope}[xshift=51pt]
      \neighbourcase{3}{2}{No change}
    \end{scope}
    \begin{scope}[xshift=155pt]
      \neighbourcase{3}{3}{Can take blue (2)}
    \end{scope}
  \end{tikzpicture}%
}

\newcommand{\showclearred}{%
  \begin{tikzpicture}
    \foreach \dx/\cv/\cw/\cb/\captiontext in {
      -166/1/2/1/{$v$ cannot move},
       -56/1/4/1/{$w$ takes colour~4},
        54/2/4/1/{$v$ turns blue},
       164/2/4/4/{Red is now unused}}{
      \begin{scope}[xshift=\dx pt]
        \draw[example edge] (90:28pt)--(30:28pt)--(-30:28pt)--
          (-90:28pt)--(-150:28pt)--(150:28pt)--cycle;
        \draw[example edge] (0,28pt)--(0,54pt);
        \foreach \pos/\col in {0/\cv,1/\cw,2/3,3/\cb,4/2,5/3}
          \node[example vertex=\col] at ({90-60*\pos}:28pt) {\col};
        \node[example vertex=4] at (0,54pt) {4};
        \node[example caption] at (14pt,54pt) {$u$};
        \node[example caption] at (-13pt,36pt) {$v$};
        \node[example caption] at (36pt,22pt) {$w$};
        \node[example caption] at (0,-49pt) {\captiontext};
      \end{scope}
    }
    \foreach \arrowx in {-111,-1,109}
      \draw[example arrow] (\arrowx pt-14pt,0pt)--(\arrowx pt+14pt,0pt);
  \end{tikzpicture}%
}

%% file: front/intro.tex
% !TeX root = ../main.tex
\begingroup
\setlength{\parskip}{4pt}
\fronttitle{PREPRINT \quad / \quad 31 DECEMBER 2026}
{Optimal mixing and the connectivity threshold\\for random regular graph colourings}
{\paperauthors}
\linespread{1.055}\large
\pdfbookmark[1]{Abstract}{abstract}
\subsection*{Abstract}
\noindent
Let $q_{\mathrm{conn}}$ be the minimum number of colours needed to
move between any two proper colourings of a random $n$-vertex
$d$-regular graph by recolouring one vertex at a time. Jenssen and
Schiller~\cite{JS} showed that for every $\varepsilon>0$ and all
sufficiently large fixed $d$, with high probability,
\[
  \frac{d}{L+\varepsilon}<q_{\mathrm{conn}}\le
  \ceil{\frac{d}{L-\varepsilon}},
  \qquad L=\log d-2\log\log d+\log 2=\Theta(\log d).
\]
We considerably improve this result by finding $q_{\mathrm{conn}}$
exactly for almost all degrees. We call each such degree~$d$~\mbox{\emph{typical}}.
Let~$D$ be a positive integer. For sufficiently large $D$, all but
$O(D/\log D)$ of the degrees $1,\ldots,D$ are typical.

We say that a proper colouring is \emph{isolated} if no vertex can
legally change colour. Fix a typical degree~$d$. We show that with
high probability
\[
 q_{\mathrm{conn}}=1+\max\{a:\text{the graph has an isolated $a$-colouring}\}.
\]
We compute this maximum from $d$ alone.
On the space of proper $(q_{\mathrm{conn}}-1)$-colourings, the
worst-case mixing time of Glauber dynamics is infinite because
exponentially many colourings are isolated. We determine how their
number fluctuates from graph to graph.
Adding just \emph{one colour} reduces the mixing time to $O_d(n\log n)$.
This optimal bound holds for all $q\ge q_{\mathrm{conn}}$, improving
on Jenssen and Schiller's quadratic bound. For
$q_{\mathrm{conn}}\le q\le 2d$, we prove a log-Sobolev inequality
with constant $C_d$ when each vertex updates at rate one. It implies
entropy tensorisation with the same constant.

For a non-typical degree $d$, we narrow $q_{\mathrm{conn}}$ to two
consecutive integers. In either case, write $b(d)$ for our upper bound on
$q_{\mathrm{conn}}$. When $d$ grows with $n$ and $d^6\log d\le n$,
Glauber dynamics mixes in $O(d^3(\log d)^{11}n\log n)$ steps
with high probability for any $q\ge b(d)$.
\par\bigskip
\pdfbookmark[1]{AI acknowledgement and formal verification}{ai-acknowledgement}
\subsection*{AI acknowledgement and formal verification}
\noindent
We developed the mathematical ideas in this paper with the help of
OpenAI Astra. We used AI to develop proofs, draft the text and
formalise the results in Lean. We wrote the Introduction with AI
assistance to explain the main ideas to a broad audience in
theoretical computer science.

Lean has verified both parts of the main theorem in
Section~\ref{sec:results} and the result on the first connected
palette. Both proofs passed a fresh kernel check after a clean
rebuild. Section~\ref{sec:lean} gives the scope of the verification.
\par
\endgroup
\clearpage

\pdfbookmark[1]{Introduction}{introduction}
\markboth{Introduction}{}
\section*{Introduction}
\begingroup
\linespread{1.05}\fontsize{11.5}{14}\selectfont
\setlength{\parskip}{3.5pt}
\titlespacing*{\subsection}{0pt}{11pt}{4pt}
\titlespacing*{\paragraph}{0pt}{7pt}{.45em}
Let $G$ be an $n$-vertex $d$-regular graph chosen uniformly from all such
simple labelled graphs. For now, fix a large $d$. \emph{With high probability}
means with probability tending to one \mbox{as $n\to\infty$ with $nd$ even.}

A \emph{colouring} assigns a colour to each vertex of $G$. In a
\emph{$q$-colouring} the available colours are $1,\ldots,q$, and some
may go unused. A colouring is \emph{proper} if adjacent vertices have
different colours. The least $q$ for which $G$ has a proper
$q$-colouring is its \emph{chromatic number} $\chi(G)$.

\paragraph{The recolouring graph}
Fix an integer $q\ge\chi(G)$, so at least one proper $q$-colouring
exists. The vertices of $R_q(G)$ are all such colourings. Two are
adjacent if they differ at exactly one vertex of $G$. A colouring with
no neighbour is \emph{isolated}. We call $R_q(G)$ \emph{connected}
if every pair of colourings is joined by a sequence of these
single-vertex changes. The least such $q$ is $q_{\mathrm{conn}}$.

\paragraph{Glauber dynamics}
In this random walk on $R_q(G)$, choose a vertex of $G$ uniformly
at each step and give it a uniformly chosen colour absent from its
neighbours, possibly its current colour. The walk converges to the
uniform distribution from every start exactly when $R_q(G)$ is connected.

The \emph{mixing time} $t_{\mathrm{mix}}(\eta)$ is the least number of
steps after which, from every start, the probability of any set of
colourings is within $\eta$ of its uniform probability. This is the
total variation criterion. If $R_q(G)$ is disconnected, the walk
cannot leave its component, so $t_{\mathrm{mix}}(1/4)=\infty$.

\pdfbookmark[2]{Our results}{our-results}
\subsection*{Our results}
\phantomsection\label{intro:results}
\begin{fullrange}
Fix a sufficiently large $d$ and set $L=\log d-2\log\log d+\log 2$.
We give explicit integers $a=a(d)$ and $b=b(d)$ with $b-a\in\{1,2\}$.
With high probability the following hold.
\begin{enumerate}[label=(\roman*),itemsep=5pt]
\item For $\chi(G)\le q\le a$, $R_q(G)$ has at least $q!$ connected components.
For every integer $q$ from $\ceil{d/(L+1/10)}$ to $a$, $G$ has
exponentially many isolated $q$-colourings.
\item For every $q\ge b$, $R_q(G)$ is connected and
$t_{\mathrm{mix}}(\eta)=O_d(n\log(n/\eta))$ for $0<\eta\le1/2$.
\item For $b\le q\le 2d$, the uniform distribution on proper $q$-colourings
satisfies a log-Sobolev inequality and entropy tensorisation with
the same constant $C_d$, independent of $n$.
\end{enumerate}
Call $d$ \emph{typical} if $b=a+1$. With high probability
$q_{\mathrm{conn}}=b$ for typical $d$ and $q_{\mathrm{conn}}\in\{b-1,b\}$ otherwise.
\end{fullrange}

\paragraph{Growing degrees}
Suppose $d$ grows with $n$ and $d^6\log d\le n$. For $q\ge b(d)$ and
$0<\eta\le1/2$, we have $t_{\mathrm{mix}}(\eta)=O(d^3(\log d)^{11}n\log(n/\eta))$
with high probability. For $b\le q\le2d$, both inequalities in (iii)
hold with $C_d=O(d^3(\log d)^{11})$.
\endgroup

\pdfbookmark[2]{Scope of the Lean verification}{lean-scope}
\subsection*{Scope of the Lean verification}
\phantomsection\label{intro:lean}
Lean verifies the three parts of the theorem above, the bound on
the number of non-typical degrees and the growing-degree estimates.

For typical $d$, isolation at $a$ and rapid mixing from $a+1$
onwards tell us where the transition occurs. To show that $a+1$
is the \emph{first} connected palette, we also have to rule out
connectivity for every $q$ between $\chi(G)$ and $a-1$.
Below the transition band we cite Jenssen and
Schiller~\cite[Theorem~1.1]{JS} for the bound of $q!$ components.
The Lean proof derives this bound directly. Section~\ref{sec:lean}
explains the argument.

%% file: front/overview.tex
% !TeX root = ../main.tex
\clearpage
\section{Technical overview}\label{sec:overview}
\begingroup
\setlength{\parskip}{1.6pt plus .4pt}
\titlespacing*{\paragraph}{0pt}{5pt}{.45em}
Start with a proper colouring of a graph $G$. A \emph{legal move} changes
the colour of exactly one vertex to a different colour that none of
its neighbours uses. How many colours do we need to get from any
proper colouring of $G$ to any other using only legal moves?

For a random $d$-regular graph, Jenssen and Schiller gave lower and
upper bounds on the minimum number of colours needed to connect
every pair of proper colourings by legal moves. Below the lower
bound, some colourings cannot reach one another. At the upper bound,
every colouring can reach a common target. For almost all degrees
$d$, we close the gap. We find the largest palette admitting a
colouring with no legal move and show that one more colour suffices.

\paragraph{A colour we need only along the way}
Let $G$ consist of a single edge $uv$. Write $(1,2)$ when $u$ has colour~1
and $v$ has colour~2. With just these two colours we cannot get from
$(1,2)$ to $(2,1)$, since neither vertex can change colour first.
With a third colour we can make the swap in three legal moves.
\[
 (1,2)\ \longrightarrow\ (\textcolor{accent}{3},2)\
 \longrightarrow\ (\textcolor{accent}{3},1)\ \longrightarrow\ (2,1).
\]
Colour~3 appears only in the two intermediate colourings.

\paragraph{A path between two colourings}
Take two proper $q$-colourings $X$ and $Y$ of the same graph $G$.
We want to get from $X$ to $Y$ by legal moves. To see which moves
are possible, form the \emph{recolouring graph} $R_q(G)$. Each vertex
of $R_q(G)$ represents a proper $q$-colouring of $G$. An edge joins
two colourings if one legal move takes us from one to the other.

A path from $X$ to $Y$ in $R_q(G)$ lists the successive colourings of
$G$. Every move from $X$ to $Y$ uses the same palette $1,\ldots,q$.
For example, the path from $(1,2)$ to $(2,1)$ in $R_3(G)$ uses three
colours, even though only two appear at any one time.

If every pair $X,Y$ is joined by such a path, $R_q(G)$ is connected.
The least such $q\ge\chi(G)$ is the \emph{connectivity threshold} $q_{\mathrm{conn}}$.

\paragraph{Adding a colour}
Enlarging the palette from $q$ to $q+1$ leaves $G$ unchanged.
In $R_{q+1}(G)$ we keep every vertex of $R_q(G)$ and add all
proper colourings of $G$ that use colour $q+1$. The new colourings
can join previously separate components, as $(3,2)$ and $(3,1)$ did above.

Even if we can now get from any original colouring to any other,
we still have to show that every new colouring can reach an original
one. This amounts to removing colour $q+1$ by legal moves.

For the single edge, each new colouring uses colour~3 at one end
and either~1 or~2 at the other. We can replace~3 by whichever of~1 and~2
is unused. Every new colouring therefore reaches an original one in
one move, so $R_3(G)$ is connected.

\subsection{Jenssen and Schiller's bounds on the connectivity threshold}\label{overview:js}
Let $G$ be a random $d$-regular graph. For any $\varepsilon>0$
and all sufficiently large fixed $d$, the bounds below hold with
high probability~\cite[Theorem~1.1]{JS}. Write $L=\log d-2\log\log d+\log 2$.
For palette sizes $q$ with $d/(L+\varepsilon)<q<d/(L-\varepsilon)$,
these bounds leave open whether $R_q(G)$ is connected.

\paragraph{Disconnection for $\chi(G)\le q\le d/(L+\varepsilon)$}
Jenssen and Schiller find a proper $q$-colouring $\sigma$ of $G$ and
a nonempty set $S\subseteq V(G)$ of vertices. Each vertex of $S$ has
neighbours in $S$ of all $q-1$ other colours.

Start at $\sigma$ and consider the first attempt to recolour a vertex
$v$ in $S$. Its neighbours in $S$ still have their original colours
and rule out all $q-1$ alternatives. No vertex of $S$ can be the
first to change colour. All vertices of $S$ therefore keep their
colours along every path in $R_q(G)$ starting at $\sigma$. We call $S$ \emph{frozen}.

\paragraph{Swapping two whole colour classes}
Fix distinct colours $c_1$ and $c_2$. Swap them everywhere in $\sigma$
at once, leaving all other colours unchanged. This \emph{block update}
gives another proper colouring because
adjacent vertices still have different colours.

A vertex of $S$ and its neighbours in $S$ use all $q$ colours, including
$c_1$ and $c_2$. The swap changes a vertex in $S$ from $c_1$ to $c_2$.
Each edge of $R_q(G)$ represents one legal move. Since $S$ is frozen,
no path in $R_q(G)$ from $\sigma$ can make this change. Therefore, the two colourings lie in
different components of $R_q(G)$.
\par\endgroup
\clearpage
\begingroup
\setlength{\parskip}{2pt plus .4pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\titlespacing*{\paragraph}{0pt}{5pt}{.45em}
\subsubsection{Connectivity for \texorpdfstring{$q\ge d/(L-\varepsilon)$}{large palettes}}\label{overview:target}
For this many colours, Jenssen and Schiller show that every proper
$q$-colouring $\sigma$ of $G$ can reach the same \emph{target colouring}
$\tau$ in finitely many legal single-site updates.
This suffices to prove that $R_q(G)$ is connected.

To see why, take any two proper $q$-colourings $X$ and $Y$.
Choose paths in $R_q(G)$ from $X$ to $\tau$ and from $Y$ to $\tau$.
Follow the first forwards and the second backwards. We can reverse each
move because restoring the old colour at the one vertex that changed
gives back the preceding proper colouring. The diagram illustrates
this with intermediate colourings $P$ and $Q$.
\[
 X\longrightarrow P\longrightarrow\tau
 \qquad\text{and}\qquad
 \textcolor{accent}{Y\longrightarrow Q}\mathrel{\textcolor{accent}{\longrightarrow}}\tau
 \qquad\Longrightarrow\qquad
 X\longrightarrow P\longrightarrow\tau
 \mathrel{\textcolor{accent}{\longrightarrow}}\textcolor{accent}{Q\longrightarrow Y}.
\]

\paragraph{Choosing the common target}
For $d/(L-\varepsilon)\le q\le 2d$, Jenssen and Schiller choose
$\tau$ to use at most three quarters of the palette, rounded up.
Only the target colouring $\tau$ has to satisfy this bound. The
starting colouring $\sigma$ and every intermediate colouring on
a path from $\sigma$ to $\tau$ in $R_q(G)$ may use all $q$ colours.

To see that we can choose such a target, consider the smallest
palette in this range, $q=\ceil{d/(L-\varepsilon)}$. The minimum
number of colours needed for a proper colouring of $G$ is $\chi(G)$.
For a random $d$-regular graph, a theorem of
\href{https://arxiv.org/pdf/0812.2937}{Kemkes, P\'erez-Gim\'enez and Wormald}
gives $\chi(G)\sim d/(2\log d)$ with high probability~\cite[Section~1]{JS}.
Since $L\sim\log d$, we have $q\sim d/\log d$. Thus the fraction
of the palette needed for a single proper colouring satisfies
\[
 \frac{\chi(G)}{q}\ \sim\ \frac{d/(2\log d)}{d/\log d}\ =\ \frac12 .
\]
The fraction can still exceed one half for large $d$, but it is below
three quarters, even below two thirds. Increasing $q$ only decreases
the fraction. We may take any proper $\chi(G)$-colouring as $\tau$.

Since $\tau$ uses at most $\ceil{3q/4}$ colours, at least
$q-\ceil{3q/4}=\floor{q/4}$ colours are absent from $\tau$.
They are available along the way, just as colour~3 was on a single edge.

\paragraph{Recolouring vertices to match the target}
We start from a proper $q$-colouring $\sigma$ of $G$ and aim to reach
$\tau$ by legal moves. The target $\tau$ never changes. The vertices
$v$ with $\tau(v)=c$ form the \emph{colour class} of $c$ in $\tau$.
We take these classes from largest to smallest.

We first \emph{free} $c$ in the current colouring by making legal moves
until no vertex uses $c$. For the first colour we start from $\sigma$.
For each later colour we start from the colouring we have reached so far.

Once $c$ is unused, we give it to each vertex $v$ with $\tau(v)=c$,
one at a time. No two such vertices are adjacent, so each move is legal.
From then on, these vertices keep $c$ and no others use it.

For example, take a three-vertex path with just red, blue and green.
Start at $\sigma=(\text{blue},\text{red},\text{green})$ and aim for
$\tau=(\text{red},\text{green},\text{red})$. To free red, we need to
change the centre, but its neighbours use both alternatives. Recolour
the blue endpoint green. The centre can now take blue, freeing red
for the two endpoints. Give them red one at a time.

We now turn to green, starting from $(\text{red},\text{blue},\text{red})$.
Green was in use in $\sigma$ but is now free. We give it to the
centre and reach $\tau$.

\paragraph{Starting with the largest colour classes}
We set aside one colour per class, whatever its size. To see why the
order matters, take a palette of 12 colours and a target $\tau$ on
90 vertices with nine colour classes of sizes
\[
 \textcolor{accent}{18,\quad 15,\quad 12},\quad 10,\quad 9,\quad 8,\quad 7,\quad 6,\quad 5.
\]
Starting with the three smallest classes gives $7+6+5=18$ vertices
their final colours. Starting with the three largest gives
$18+15+12=45$ vertices their final colours. Either way, we have nine
colours left for the remaining vertices.

For any nine class sizes, the average is $90/9=10$, so the largest class
has at least 10 vertices. The three largest also average at least 10.
Thus we can give at least a third of the vertices their final colours
while setting aside only a quarter of the palette.

\paragraph{Existence and reachability}
At $q=q_{\mathrm{conn}}-1$ a target $\tau$ using at most
$\ceil{3q/4}$ colours may still exist. The difficulty is reaching
it. Since $R_q(G)$ is disconnected, whichever target we choose, some
proper $q$-colouring $\sigma$ lies in another component and cannot
reach $\tau$ by legal moves.
\par\endgroup
\clearpage
\subsubsection{The same target with three colours and with four}
\begingroup
\linespread{0.97}\selectfont
\titlespacing*{\paragraph}{0pt}{4pt}{.45em}
\setlength{\parskip}{1.4pt plus .3pt}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
To see how an extra colour can connect two colourings, let $H$ be
a six-cycle with a vertex $u$ attached to the top. We compare
$R_3(H)$ and $R_4(H)$ for this same graph.

In A the colours clockwise from the top are red~(1), blue~(2),
green~(3), then red, blue and green again. Vertex $u$ is blue. To obtain the target C, swap red and blue
everywhere in A and leave green unchanged.
\[
 \showtrappedcycle
\]
\paragraph{The obstruction in $R_3(H)$}
The red vertex at the top sees blue and green on the cycle.
Every cycle vertex sees both other colours on the cycle, so the
six cycle vertices form a frozen set.

The only possible change is at $u$. Its sole neighbour is red,
so $u$ can turn green, giving B. From B we can only return to A.
The top of the cycle is blue in C, so we cannot reach C.

In A the first three cycle vertices clockwise from the top have
colours $(1,2,3)$. Permuting the colours throughout A gives all
$3!=6$ orders. In each of the six colourings the cycle is frozen.
On any path in $R_3(H)$ starting from one of these colourings, only
$u$ can change colour. The three cycle vertices keep their colours,
so we cannot reach any of the other five colourings. Hence $R_3(H)$
has at least six connected components.

\paragraph{At least $q!$ connected components of $R_q(G)$}
The argument applies to the frozen set $S$ in the colouring $\sigma$ of
$G$ on page~\pageref{overview:js}.
For any permutation $\rho$ of the $q$ colours, replace $\sigma(v)$
by $\rho(\sigma(v))$ at every vertex $v$ of $G$. Neighbours still
have different colours and $S$ stays frozen.

A vertex of $S$ and its neighbours in $S$ use all $q$ colours.
Two distinct permutations send some colour $c$ to different colours.
They therefore assign different colours to a vertex of $S$ that
originally had colour $c$. Since that vertex cannot change colour,
no path joins the two colourings.

\paragraph{A path from A to C in $R_4(H)$}
Now start at A with $q=4$ from the outset. Colour~4 is unused.
We can use it temporarily to exchange red and blue. Each arrow
shows how many single-vertex moves we make.
\[
 \showfourcolourpath
\]
\begin{enumerate}[label=\arabic*.,leftmargin=2em,itemsep=2pt,topsep=2pt]
\item Give colour~4 to the two red vertices one at a time. They are nonadjacent.
\item Red is now unused. Give it to the three blue vertices, including $u$, one at a time.
\item Blue is now unused. Give it to the two vertices of colour~4 in turn. We have reached C.
\end{enumerate}

A and C already belong to $R_3(H)$. All six intermediate colourings
use~4 and are new vertices of $R_4(H)$.

\paragraph{Reaching any chosen colouring when $q\ge d+2$}
Now take any graph $G$ of maximum degree $d$. Given two proper
$q$-colourings $X,Y$, we can use $Y$ itself as the target,
even if it uses all $q$ colours~\cite[Section~5]{JS}.

Start at $X$. To give a vertex $v$ its colour $Y(v)$, first recolour
each neighbour $u$ currently using $Y(v)$, one at a time. At most $d$ colours
occur on the neighbours of $u$. That leaves $u$ at least two legal
colours, so it can switch to a different one. No neighbour already given its final colour uses $Y(v)$
because $Y$ is proper. Give $v$ colour $Y(v)$ and leave it unchanged.
Repeat for each vertex to reach $Y$.
\par\endgroup
\clearpage
\begingroup
\linespread{1}\selectfont
\setlength{\parskip}{1.5pt plus .3pt}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
\titlespacing*{\paragraph}{0pt}{4pt}{.45em}
\subsection{Jenssen and Schiller's path to the common target}\label{overview:build}
We return to the random regular graph $G$ with $d/(L-\varepsilon)\le q\le 2d$.
Our goal is to get from an arbitrary proper $q$-colouring $\sigma$
to the common target $\tau$ on page~\pageref{overview:target}, even if
$\sigma$ uses all $q$ colours.

\paragraph{One colour class at a time}
Suppose the red colour class is the largest in $\tau$.
Starting from $\sigma$, we \emph{free red} in the current colouring.
We recolour every red vertex without turning any other vertex red.

Now give red to the vertices that are red in $\tau$, one by one.
No two are adjacent, so any order works. Keep them red, use the other
$q-1$ colours elsewhere and repeat until the colouring is $\tau$.

\paragraph{Moving a neighbour first}
A red vertex may have no legal alternative.
Take $H$ with $q=4$ and target C. Start as in A but give $u$ colour~4.
The red vertex $v$ at the top now sees blue, green and colour~4.
We must recolour a neighbour first.
\[
 \showclearred
\]
The blue neighbour $w$ can take colour~4 because its two neighbours
are red and green. This frees blue for $v$. The bottom vertex can
now take colour~4, so red is unused. Give red in turn to $u$, $w$
and the lower left vertex. The red class now agrees with C.
In this example, turning the bottom vertex blue completes C.

\paragraph{Planning the moves on the random graph $G$}
A neighbour may need help too.
On a copy of the remaining graph, Jenssen and Schiller delete all
vertices with at least ten alternatives, meaning other unreserved
colours absent from their neighbours in the copy. Deletions can free
more colours, so they repeat once. They then delete vertices with
few neighbours left~\cite[Lemmas~3.1 and~4.1]{JS}.

Just before each deletion, record four alternatives for the vertex,
excluding red. So far \emph{no vertex has changed colour}. Any neighbour
blocking a recorded choice in the original graph left the copy earlier.

Take the red vertices in batches of $\floor{n/d^9}$, with a smaller
last batch if needed. Add each neighbour blocking a choice and repeat for
each vertex added. How can we keep this set small?

The target $\tau$ uses at most $q_0=\ceil{3q/4}$ colours.
After setting aside $j<q_0$ colours we have $p=q-j\ge q/4$ left.
With at most $p/2$ neighbours left, a vertex has at least $p/2-2$
choices besides red and its current colour. Among the $d$ original neighbours the average count per choice
is $O(d/q)=O(\log d)$. At least half the choices occur at most
twice that often. Pick four of them~\cite[Lemma~4.1]{JS}.

\paragraph{Avoiding new conflicts}
Two adjacent vertices might choose the same replacement. In $G$, every
sufficiently small nonempty set contains a vertex with at most three neighbours
in the set. Set it aside and choose for the others first. At most
three of its four choices are then taken.

Recolour the vertices we collected in deletion order. All neighbours
blocking a chosen colour have already moved, and adjacent vertices
get different colours. Each batch takes at most $n$ moves.
At most $2d^9+1$ batches free $c$ in the current colouring. At most $n$ further moves
give $c$ to all vertices $v$ with $\tau(v)=c$. The path from $\sigma$ to $\tau$
takes at most $q_0(2d^9+2)n$ moves~\cite[Section~4]{JS}.

\paragraph{The largest colour classes}
The largest class in $\tau$ contains at least $\ceil{n/q_0}$ vertices.
The $j$ largest have average size at least $n/q_0$, leaving a fraction
$t\le1-j/q_0$ of the vertices.
With about $dt$ neighbours left we expect $dt/(q-j)$ per colour.
For $q\ge12$, $q/q_0\ge5/4$, so
\[
 \frac dq-\frac{dt}{q-j}
 \ \ge\ \frac dq\left(\frac q{q_0}-1\right)\frac j{q-j}
 \ \ge\ \frac dq\,\frac{j}{4(q-j)} .
\]
Fewer neighbours per colour make it easier to find a colour they all miss~\cite[Lemma~3.1, before~(7)]{JS}.
If $\tau$ used all $q$ colours equally often, we would have $t=1-j/q$
and the gain would be zero.
\par\endgroup
\clearpage
\begingroup
\linespread{1}\selectfont
\setlength{\parskip}{1.7pt plus .3pt}
\subsection{Where the argument falls short and how we close the gap}\label{intro:count}
The bounds in Section~\ref{overview:js} leave about
$2\varepsilon d/(\log d)^2$ possible values for $q_{\mathrm{conn}}$.
Even for small fixed $\varepsilon$, this number grows with $d$.
Near the threshold, Jenssen and Schiller's estimates guarantee
neither an isolated colouring nor enough vertices with ten alternatives
to start their construction.

\paragraph{Our approach}
For almost all degrees we can pinpoint the last $q$ for which an
isolated colouring exists. What can we do with one more colour?
We look one move ahead and count the colours that changing one
vertex would free for its neighbours.

\paragraph{What prevents a vertex from changing colour}
Let $Y$ count the isolated proper $q$-colourings.
Every vertex in such a colouring is stuck.
What does it take to stop one vertex from changing colour?

Consider a path of three vertices and just three colours, red~(1),
blue~(2) and green~(3). The middle vertex is red. Each neighbour
must therefore be blue or green. In each
drawing below, keep the two outer colours fixed. Can we change the
middle vertex to blue or green without matching either neighbour?
\[
  \showneighbours
\]
When both neighbours are blue, green is free. When both are green,
blue is free. Only the middle two cases prevent a change. If each
neighbour independently chooses blue or green with equal probability,
the chance that the red vertex is stuck is therefore $2/4=1/2$.

\paragraph{Now give the vertex $d$ neighbours}
For now, check only the edges meeting the red vertex.
Put one ball of each of the $q-1$ other colours in a bag.
For each neighbour, draw a ball at random and put it back.
This way two neighbours can receive the same colour.

After $d$ draws, any colour still unseen is a colour the red vertex
can take. Write $p_0(d,q)$ for the probability that \emph{every}
colour in the bag appears at least once. We just saw that $p_0(2,3)=1/2$.

Give the middle vertex in the drawings a fourth colour to choose
from. Its two neighbours can rule out at most two of its three
alternatives. It can always change colour, so $p_0(2,4)=0$.

\paragraph{From one vertex to the whole graph}
Following Jenssen and Schiller~\cite[Section~17]{JS}, start with
the $q^n$ assignments. Fix the colour of one endpoint of an edge.
Exactly $q-1$ of the $q$ choices at the other endpoint are legal,
so a fraction $1-1/q$ of all assignments pass this check.

There are $nd/2$ edges. We also need each of the $n$ vertices to
see every other colour. If we treated all these checks as independent,
we would predict the following average over random graphs.
\[
 \E_G Y \;\approx\;
 \underbrace{q^n}_{\text{assignments}}
 \;\cdot\;
 \underbrace{(1-1/q)^{nd/2}}_{\text{proper at every edge}}
 \;\cdot\;
 \underbrace{p_0(d,q)^n}_{\text{no vertex can change colour}}
 \;=\; \exp(ns).
\]
Neighbourhoods overlap, so this is a prediction. The exponent
$s=s(d,q)$ tells us what to look for. If $s>0$, the predicted
count grows exponentially with $n$. If $s<0$, it tends to zero.

\paragraph{Why one colour matters}
An extra colour makes it easier to satisfy every edge and harder
to keep every vertex stuck. Which effect wins?
Jenssen and Schiller count isolated colourings for $s$ at least a
positive constant times $\log d$. We prove isolation for
$s\ge e^{-(\log d)^2/10}$ and rapid mixing for $s\le-1/q$ near the
threshold. Even a small error in $p_0$ could change the answer.

Imagine that blue appeared just once in the $d$ draws. If the new
colour takes the place of that one blue draw, the vertex can now turn
blue. Section~\ref{sec:tangent} estimates this loss starting from
the exact probability $p_0(d,q)$. Near the connectivity threshold this loss outweighs both the
increase in the number of assignments and the gain at each edge.

In fact, increasing $q$ by one lowers $s$ by more than $2/q$ here.
So at most one integer separates our two ranges. For almost all
degrees, the last $q$ with an isolated colouring and the first $q$
for which $R_q(G)$ is connected are consecutive integers.
\par\endgroup
\clearpage
\subsection{From the average count to a typical graph}\label{overview:pairs}
Suppose we found that the average number of isolated colourings
was $2^n$. Could almost every graph still have none? Yes. A fraction
$2^{-n}$ of the graphs could have $4^n$ each and account for the
entire average. How do we rule this out for $Y$?

\paragraph{Counting pairs}
If a graph has $Y$ isolated colourings, it has $Y^2$ ordered pairs
of them. An unusually large count therefore affects the average of
$Y^2$ even more strongly. Following Jenssen and Schiller~\cite[Sections~17--23]{JS},
we group pairs by their \emph{overlap}. This is a table whose
$(i,j)$ entry is the fraction of vertices coloured $i$ in the
first colouring and $j$ in the second. If the two colours were
chosen independently and uniformly, each entry would have mean
$1/q^2$. Call the table with these entries the \emph{independent overlap}.

We first count only colourings whose colour classes are close to
equal in size. Among such pairs, the independent overlap alone
attains the largest exponential rate, $2s$. We bound the number
of remaining colourings separately in Section~\ref{sec:howmany}.

One family of pairs comes close to that rate. Choose an isolated
colouring and permute its $q$ colours. The new colouring is isolated too. This gives $q!$ choices,
a constant as $n$ grows, so the rate for these pairs is $s$.
The gap is just $s$. We need to detect it even at the scale
$e^{-(\log d)^2/10}$, far smaller than $1/q$. Section~\ref{sec:coarse} shows that any other overlap that could
match the independent rate requires the two colourings to agree
almost everywhere after relabelling.

\paragraph{The cost of a small disagreement}
Now look at just the neighbours of a vertex that is red in both
colourings. Make a new table, counting neighbours. Suppose the only
other colours are blue and green and there are two neighbours.
\[
 \begin{array}{c|cc}
  & \text{blue in the second} & \text{green in the second} \\ \hline
  \text{blue in the first} & 1 & 0 \\
  \text{green in the first} & 1 & 0
 \end{array}
\]
Both rows are occupied, so the vertex cannot change in the first
colouring. The empty column means it can turn green in the second.

We bound the chance of hitting all rows by the exact $p_0$, then
estimate the extra cost of hitting every column. This preserves the
gap $s$. For fixed large $d$, $|d/q-L|\le1/10$ and
$s\ge e^{-(\log d)^2/10}$, we get $Y=\exp((s+o(1))n)$ with high
probability. Section~\ref{sec:howmany} shows how short cycles make
$Y/e^{ns}$ fluctuate from graph to graph.

\subsection{Why having a move is still not enough}\label{overview:paths}
Suppose no colouring is isolated. Can we now conclude that the
recolouring graph is connected? Try a cycle of five vertices with
three colours. Read the cycle clockwise.
Mark an edge $+$ if the colours follow $1\to2\to3\to1$, and $-$ if
they go the other way. Starting at the top, add the signs around the whole cycle, counting
each $+$ as $1$ and each $-$ as $-1$.
\[
 \showsignedcycles
\]
Five steps in the same direction around the three colours cannot
return to the starting colour. So both signs occur and somewhere two
consecutive signs differ. The vertex between them has neighbours of
the same colour and can move. Conversely, a vertex can move only when its
neighbours agree, since otherwise both alternatives are taken.
A move simply swaps $+,-$ with $-,+$. The sum never changes. Thus \emph{every} colouring can
move, but the two displayed colourings can never reach one another.

\clearpage
\subsection{How we reach the target when few vertices can move}\label{overview:choices}
Return to the random regular graph. Near the threshold, $s\le-1/q$
rules out isolated colourings with high probability. The five-cycle
shows why we still need to prove connectivity. As in Section~\ref{overview:build}, choose a target $\tau$
using at most $\ceil{3q/4}$ colours. Suppose the largest class in $\tau$
is red. How can we free red in the current colouring when few vertices can move?
We only need one good place to start in each connected component.

\paragraph{Look one move ahead}
The argument of Jenssen and Schiller~\cite[Lemma~3.1]{JS} starts with a positive
fraction of vertices that have many alternatives. The fraction
depends on their fixed margin $\varepsilon$. Near the last isolated
colouring, our initial estimate guarantees only that at least
$1/(q(\log d)^2)$ of the vertices can change colour at all.

Return to the three-vertex path on page~\pageref{overview:target}.
Number red, blue and green $1,2,3$. The middle vertex $v$ cannot
move. Its only blue neighbour $u$ can turn green. Once it does,
$v$ can turn blue.
\[
 \showreleasedcolour
\]
The same argument works at a vertex of any degree. We count a colour
as an opportunity at $v$ if just one neighbour uses it and that
neighbour can move.
A counting argument shows that if very few vertices can move, then
on average each one blocks many such changes elsewhere. With high
probability this holds for \emph{every} proper colouring of the graph.

\paragraph{Resampling a few neighbours}
When $u$ gives up blue, another neighbour could take it. To limit
that risk, take neighbours of $v$ with no edges between them and,
independently at each, redraw its colour with probability $1/\log d$.
For the opportunities retained in our count, the probability that
blue becomes free is at least a constant times $1/\log d$.
There are enough opportunities for the gains to outweigh the losses
when choices are scarce.

\paragraph{An argument inside one component}
Every colouring in the same component as our initial colouring
is a possible starting point for clearing red. Imagine picking
one uniformly at random.

Now hold fixed all colours except those on a set of pairwise
nonadjacent vertices. Any legal choices there can be made one
vertex at a time, so they all stay in our component. They are
therefore equally likely. Redrawing those colours independently
and uniformly leaves the distribution unchanged.

For each vertex, ask whether it can move now and how likely it is
to be able to move after we redraw its neighbours. The two answers
agree on average over the component. Can we find \emph{one} colouring
where they nearly agree on average over the vertices?

Take two vertices far apart.
Redrawing the neighbours of one leaves the test at the other
unchanged. This makes the two differences uncorrelated. For fixed
$d$, almost all pairs are far apart, so averaging the differences
over vertices gives a number close to zero with high probability.

If too few vertices could move, the sum of the probabilities from
these separate redraws would exceed twice the number of vertices
that can move now. This contradicts the close agreement of the
averages. We repeat the comparison for vertices with few legal colours.

\paragraph{Clearing the next colour}
The comparison gives a colouring in our component in which very
few vertices have short lists of legal colours, and very few of
these are red. For each red vertex with too few choices,
we trace which neighbours must move first, as on
page~\pageref{overview:build}. So few vertices need help that we
can plan the moves for \emph{all} the red vertices in one pass.

Once red is unused, give it to the vertices that are red in $\tau$, one at a time.
Repeat until few enough vertices remain to use the small batches
of Section~\ref{overview:build}. This takes us to $\tau$ from every
component. Two distinct components cannot both contain $\tau$, so
$R_q(G)$ is connected.

The argument also works when we prescribe colours at a small set
of vertices, provided every other vertex has few fixed neighbours.
We will use this stronger conclusion to study random recolourings.

\clearpage
\begingroup
\linespread{1}\selectfont
\setlength{\parskip}{1.7pt plus .3pt}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\setlength{\belowdisplayshortskip}{3pt}
\subsection{How Jenssen and Schiller obtain a quadratic mixing bound}\label{overview:gap}
We know how to reach $\tau$ if we choose the moves. What if we
choose them at random? How soon will Glauber dynamics be close to
uniform, even from the worst starting colouring?

Suppose a red vertex $x$ has $k$ legal colours, including blue.
The chance of picking $x$ and then blue is $(1/n)(1/k)$.
Its neighbours stay the same, so the reverse move has the same
probability. This is \emph{reversibility} for the uniform distribution.

\paragraph{Two vertices and two colours}
Place two vertices side by side with no edge between them. Start with both red.
At each step pick one vertex at random and toss a fair coin to
decide whether to colour it red or blue.
\[
 \begin{array}{lcccc}
  &\text{Both red}&\text{Only left red}&\text{Only right red}&\text{Both blue}\\ \hline
  \text{At the start} &1&0&0&0\\
  \text{After one update} &1/2&1/4&1/4&0\\
  \text{After two updates} &3/8&1/4&1/4&1/8\\
  \text{Uniform distribution} &1/4&1/4&1/4&1/4
 \end{array}
\]
On the first update both vertices stay red if the coin says red.
To leave only the left vertex red, we must pick the right vertex
and toss blue. This has probability $(1/2)(1/2)=1/4$.

The first entry after two updates is $3/8$. To see why, notice that
after one update each vertex is red with probability $1/2+1/4=3/4$. Whichever vertex we pick next,
the other stays red with probability $3/4$. The new coin toss
gives red with probability $1/2$. Multiply to get $3/8$.

\paragraph{Measuring the error}
Suppose there are $N$ proper colourings. Under the uniform distribution
each has probability $1/N$. Divide each current probability by $1/N$
and subtract one. These are the \emph{relative errors}. After one
update they are $(1,0,0,-1)$, since the first probability is twice
$1/4$ and the last is zero. After two updates they are $(1/2,0,0,-1/2)$.

To stop positive and negative errors cancelling, square them,
average over the $N$ colourings and take the square root. Call this
error $D_k$ after $k$ updates. In the table, $D_2=D_1/2$.

\paragraph{The spectral gap}
We have seen the error halve for one starting colouring.
How much of it does one update remove in the worst case?
For Glauber dynamics the largest fraction $\gamma$ we can guarantee is the \emph{spectral gap}.
In symbols, for every starting distribution,
\[
                      D_{k+1}\le(1-\gamma)D_k .
\]
The name comes from comparing two numbers. An update leaves the
uniform distribution unchanged, so its multiplier is $1$. Some patterns of errors keep their shape
and shrink by a fixed factor. Each such multiplier is an \emph{eigenvalue}.
The gap is the distance from $1$ to the largest multiplier for a
nonzero pattern of errors.

In our example the new colour matches the untouched vertex half
the time, whatever the start. So after one update the first and last
probabilities sum to $1/2$, as do the middle two. The errors have the
form $(a,b,-b,-a)$. The next update halves each entry. For instance,
the first becomes $a/2+b/4-b/4=a/2$. The remaining pattern,
$(1,-1,-1,1)$, disappears in one update. Thus the gap is $1-1/2=1/2$.

\paragraph{The cost of one halving}
Back on the random regular graph, Jenssen and Schiller compare
pairs of moves. Some compete for a colour. Others can be made
in either order. For $q\ge d/(L-\varepsilon)$ the comparison gives
$\gamma\ge c/n$ for a constant $c>0$ independent of $n$~\cite[Theorem~1.1]{JS}.
How long until half the error is gone? After $t$ updates,
\[
                D_t\le(1-c/n)^tD_0\le e^{-ct/n}D_0 .
\]
At $t=\ceil{n/c}$ the fraction left is at most $1/e<1/2$.
So $O(n)$ updates suffice for one halving.

\paragraph{The number of halvings}
If we start at a single colouring, its relative error is $N-1$
and each of the other $N-1$ errors is $-1$. Hence
$D_0^2=((N-1)^2+(N-1))/N=N-1$. Total variation distance is half
the mean absolute relative error, at most $D_k/2$.
So we can stop as soon as $D_k\le 1/2$.

Since $N\le q^n$, we start with $D_0<q^{n/2}$.
Halving this $\ceil{(n/2)\log_2 q}+1$ times suffices.
For fixed $q$, that gives $O(n)$ halvings at $O(n)$ updates each,
hence a mixing time of at most $O_{d,q}(n^2)$.
\par\endgroup
\clearpage
\begingroup
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\subsection{From quadratic time to \texorpdfstring{$O_d(n\log n)$}{O(n log n)}}\label{overview:time}
The number of halvings depends on the initial error. A walk starts at
just one of the $N$ colourings, so its initial error is $\sqrt{N-1}$.
This can be exponentially large in $n$. Could we measure the error on a logarithmic
scale and still halve it in $O_d(n)$ updates?

\paragraph{The chance that two walks agree}
Start two independent copies of Glauber dynamics at the same proper
colouring. At time zero they agree with certainty. If each had the
uniform distribution, the chance of agreement would be just $1/N$.
How quickly does that probability fall?

Write $p_k(\sigma)$ for the probability that one walk is at colouring
$\sigma$ after $k$ updates. The probability that both are at $\sigma$
is $p_k(\sigma)^2$. Sum over $\sigma$ and divide by $1/N$ to measure
how much more often the two walks agree than they would at equilibrium.
Call this ratio $z_k$. Expanding the square gives
\[
 z_k=N\sum_\sigma p_k(\sigma)^2,\qquad
 D_k^2=\frac1N\sum_\sigma\bigl(Np_k(\sigma)-1\bigr)^2=z_k-1 .
\]
At the start $z_0=N$. At equilibrium $z_k=1$. To see why this
measures mixing, collect the colourings whose probabilities exceed
$1/N$. This set has the largest possible excess probability. The
excess equals the total shortfall on the other colourings. Hence
the total variation distance is
\[
 \frac12\sum_\sigma |p_k(\sigma)-1/N|
 =\frac1{2N}\sum_\sigma|Np_k(\sigma)-1|
 \le\frac12 D_k .
\]
The last step uses the fact that the mean absolute error is at most
the square root of the mean squared error. Thus $z_k\le5/4$
guarantees distance at most $1/4$.

\paragraph{A different quantity to halve}
Suppose we could halve $\log z_k$ in $O_d(n)$ updates. The starting
value is only $\log N\le n\log q$. For fixed $q$, we could bring
it below $\log(5/4)$ in $O(\log n)$ halvings. To see the difference,
take $N=2^{1000}$. Both rows below give the same guarantee on total
variation distance.
\[
 \begin{array}{lccc}
 \text{Quantity}&\text{Initial value}&\text{Target}&\text{Halvings needed}\\ \hline
 D_k&\sqrt{2^{1000}-1}&1/2&501\\
 \log z_k&1000\log 2&\log(5/4)&12
 \end{array}
\]
There is a catch. When $z_k$ is large, halving $z_k$ only subtracts $\log 2$ from its
logarithm. To halve $\log z_k$ we must bring $z_k$ all the way down
to $\sqrt{z_k}$. Why should we expect such a large drop?

\paragraph{How entropy measures concentration}
The two walks often agree when much of the probability sits on just
a few colourings. We need to show that the more concentrated
it is, the faster it spreads. We measure concentration using
\emph{entropy}. Write $\pi[g]$ for the average of $g$ under the
uniform distribution $\pi$. For a nonnegative function $g$, set
\[
   \Ent_\pi(g)=\pi[g\log g]-\pi[g]\log\pi[g],\qquad 0\log0=0 .
\]

For instance, let $g$ equal $1/p$ on a fraction $p$ of the
colourings and zero elsewhere. Its average is one and its entropy
is $\log(1/p)$. Concentrating the same mass on fewer colourings
increases the entropy.

\paragraph{From entropy to a faster mixing bound}
Take $g_k(\sigma)=N p_k(\sigma)$, the probability at $\sigma$ divided by
its uniform value. Then $\pi[g_k]=1$ and $\pi[g_k^2]=z_k$.
A short calculation in Section~\ref{sec:mix} gives
\[
 z_k\log z_k\ \le\ \Ent_\pi(g_k^2)\
            \le\ C_d n\,(z_k-z_{k+1}).
\]
The first inequality holds for any distribution. The second tells
us how much one update spreads the probability out. Divide by $z_k$
to see that $z_k$ drops by a fraction of at least
$\log z_k/(C_d n)$. So the more often the two walks agree compared
with equilibrium, the larger the guaranteed drop.

It follows that $\log z_{k+1}\le e^{-1/(C_dn)}\log z_k$.
Now $O_d(n)$ updates halve $\log z_k$, just as we hoped.
After $O_d(n\log n)$ updates the walk is within $1/4$ of uniform.
The remaining question is how to prove the second inequality
when an update changes at most one vertex.
\par\endgroup
\clearpage
\begingroup
\linespread{1}\selectfont
\setlength{\parskip}{1.7pt plus .3pt}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\subsection{How single-vertex moves control entropy}\label{overview:local}
Suppose most of the probability sits on a small set of colourings.
How quickly can it spread to the rest? We need to know which moves
can take us out of the set.

Give each colouring in the set a score $f$ of one and every other
colouring a score of zero. Pin all colours except at $x$. If all legal choices at
$x$ give the same score, updating $x$ cannot take us across the
boundary. If half give one and half give zero, we cross with
probability $1/2$.

\paragraph{Measuring the effect of a move}
This idea works for any real score $f$. Keeping the other colours
fixed, take the average score over the legal choices at $x$.
The mean squared distance from this average is the \emph{conditional
variance} at $x$. Average it over all proper colourings and sum over
$x$. We call the result the \emph{energy} of $f$.

The spectral gap bounds the overall variance of $f$ by its energy
divided by $n\gamma$. We need to bound the entropy of $f^2$ by a
constant times the energy. This is the \emph{log-Sobolev inequality}.
Why is it harder? If our set contains a fraction $p$ of all colourings,
our score has variance $p(1-p)$ but $\Ent_\pi(f^2)=p\log(1/p)$.
The smaller the set, the more we need from moves across its boundary.

For the score $f=g_k$ on the previous page, one update reduces
$z_k$ by at least the energy divided by $n$.
So the log-Sobolev inequality gives exactly the bound we need.
Writing $\cE(f)$ for the energy, we get
\[
 \Ent_\pi(g_k^2)\le C_d\,\cE(g_k)\le C_d\,n(z_k-z_{k+1}).
\]

\paragraph{How one move affects another}
Take a six-cycle with $q=3$ and colour it alternately red and blue.
Pick two red vertices $u,v$. Score one if $u,v$ have the same colour
and zero otherwise. Either can turn green first.
\[
 \begin{array}{c|cc}
    &v\text{ stays red}&v\text{ turns green}\\ \hline
  u\text{ stays red}&1&0\\
  u\text{ turns green}&0&1
 \end{array}
\]
Changing $u$ lowers the score by one if $v$ is red and raises it by
one if $v$ is green. The difference is two. Jenssen and
Schiller~\cite[Section~5]{JS} square this difference to measure how
much the moves affect each other.

Suppose a move at $x$ changes the score a lot but $x$ has few choices.
Updating nearby vertices can give $x$ more choices. If the move then
has much less effect, the comparison itself gives a large square.

Two adjacent vertices cannot both turn blue. We handle this conflict
by averaging over the sets of vertices that use blue. Each such
set is \emph{independent}, meaning that no two of its vertices are adjacent.

\paragraph{Choosing which vertices to freeze}
Jenssen and Schiller can sum over all pairs to get their spectral gap.
We need to repeat the comparison with a few more vertices held fixed
each time. Which vertices should we fix?

Subtract from $f$ its average over the legal colours at $x$. Call the
result the deviation at $x$. As updates average out the scores, we
bound the rate of decrease of $\Ent_\pi(f^2)$ using the energy and
the entropies of the squared deviations. This gives us a separate
entropy problem for each $x$.

For that problem we switch off updates at $x$, its neighbours and
the few other vertices that contribute most to the comparison at $x$.
Sections~\ref{sec:forms}--\ref{sec:finish} show that freezing
$O(d^2)$ vertices per step suffices, up to a correction of order
$1/n$ times the full sum. For fixed $d$ we can therefore repeat this
a number of times proportional to $n$.

\paragraph{Why we proved connectivity with prescribed colours}
Suppose that after fixing some colours we had two components.
A score equal to one on one component and zero elsewhere would have
positive entropy, yet no remaining move could change it. Our
connectivity result rules this out for every prescription we use.
We also bound how rare each prescription can be.

We work backwards. With the most vertices frozen we use $\Ent_\pi(f^2)\le\log N\le n\log q$ for $\pi[f^2]=1$.
Each step back replaces part of this error by a multiple of the
energy. By the time all vertices can update, the error is gone and
the multiplier depends only on $d$. This proves the log-Sobolev
inequality. For a typical degree $d$, just one extra colour takes
the worst-case mixing time from infinity to $O_d(n\log n)$.

The idea of freezing vertices is related to the restrictions of
Halldórsson and Trehan~\cite{HT} and the random marks of
Zhang~\cite[Appendices~F and~G]{Zhang}.
\par\endgroup

%% file: front/results.tex
% !TeX root = ../main.tex
\clearpage
\section{The main theorem and the connectivity threshold}\label{sec:results}
\subsection{Isolation and rapid mixing}\label{intro:test}
For an integer $q\ge2$, let $Y$ count the isolated proper
$q$-colourings. As in Section~\ref{intro:count}, let $p_0=p_0(d,q)$ be the
probability of seeing all $Q=q-1$ colours in $d$ independent uniform
draws with replacement. We use natural logarithms, set $\log 0=-\infty$ and write
\[
 \ell=\log d,\quad L=\ell-2\log\ell+\log2,\quad r=d/q,\quad
 s=\log q+\tfrac d2\log(1-1/q)+\log p_0 .
\]

\paragraph{The distribution and the walk}
When $G$ has a proper $q$-colouring, let $\pi$ be the uniform
distribution on all such colourings. Let $P$ be the transition
matrix of Glauber dynamics on this space. Starting from $\sigma$,
the probability of being at $\tau$ is $P(\sigma,\tau)$ after one
update and $P^k(\sigma,\tau)$ after $k$ updates.

\paragraph{Entropy and single-vertex updates}
As in Section~\ref{overview:time}, write $\pi[g]$ for the average of $g$
and $\Ent_\pi(g)=\pi[g\log g]-\pi[g]\log\pi[g]$ for its entropy
when $g\ge0$. Let $X$ be a colouring sampled from $\pi$ and write $X_{-x}$ for the
colours at all vertices except $x$. The inequalities below bound the
entropy over all colourings by a sum of local terms. Each term measures
variance or entropy when we fix $X_{-x}$ and vary only the colour at $x$.

To see why isolation matters, suppose $g$ equals $1$ at one isolated
colouring of probability $p$ and $0$ elsewhere. Then
$\Ent_\pi(g)=p\log(1/p)>0$, yet no single-vertex update can change $g$.
With $f=g$, both \eqref{eq:LS} and \eqref{eq:ET} would have a positive
left side and a zero right side.

\begin{mainresult}
Fix a sufficiently large $d$ and a palette size $q\ge2$. Let $n\to\infty$ with $nd$ even.
\begin{enumerate}[label=(\roman*)]
\item If $|r-L|\le1/10$ and $s\ge e^{-\ell^2/10}$, then with high probability $Y=\exp((s+o(1))n)$.
The normalised count $e^{-ns}Y$ converges in distribution to the
positive, nonconstant random variable in Corollary~\ref{cor:cycles}.
\item Suppose that
\begin{equation*}\tag{Q}\label{eq:threshold}
 q\le2d,\qquad
 \big[\ r\le L-1/10\quad\text{or}\quad
             (|r-L|\le1/10\text{ and }s\le-1/q)\ \big].
\end{equation*}
With high probability $R_q(G)$ is nonempty and connected and the
following bounds hold. For every real function $f$ on proper colourings,
\begin{equation*}\tag{LS}\label{eq:LS}
 \Ent_\pi(f^2)\le C_d\sum_x\pi[\Var(f\mid X_{-x})].
\end{equation*}
By Section~\ref{sec:mix}, this log-Sobolev inequality implies entropy
tensorisation. For every $g\ge0$,
\begin{equation*}\tag{ET}\label{eq:ET}
 \Ent_\pi(g)\le C_d\sum_x\pi[\Ent(g\mid X_{-x})].
\end{equation*}
For $0<\eta\le1/2$ we have
\[
 \max_{\sigma,\tau}\left|\frac{P^k(\sigma,\tau)}{\pi(\tau)}-1\right|
 \le\eta \qquad\text{for }k\ge C'_d\,n\log(n/\eta).
\]
\end{enumerate}
Part (ii) also holds for growing $d$ with $d^6\ell\le n$,
with $C_d,C'_d=O(d^3\ell^{11})$. More precisely, an absolute
constant times $n(d^3\ell^{11}\log n+\log(1/\eta))$ updates suffice
for the relative error bound, by Section~\ref{sec:uniform}.
\end{mainresult}

\noindent
Averaging the absolute relative error over $\tau\sim\pi$ and halving
gives total variation distance at most $\eta/2$. For fixed $d$, Hayes and
Sinclair~\cite[Theorem~1.1]{HS} show that $n\log n$ is optimal even
at total variation distance $1/4$.

\paragraph{How the two parts fit together}
The same probability $p_0$ enters both proofs. In
Sections~\ref{sec:lower}--\ref{sec:howmany} it controls the number of
isolated colourings. In Sections~\ref{sec:tangent}--\ref{sec:paths} it
helps us rule out colourings with too few moves. The connectivity
argument also works after we prescribe some colours, as the entropy
argument in Sections~\ref{sec:criterion}--\ref{sec:application} requires.

\smallskip\noindent
Section~\ref{sec:lean} describes the formal proofs of both parts of
the theorem and their consequences for the connectivity threshold.

\clearpage
\subsection{The two candidate thresholds}\label{intro:threshold}
Increasing $q$ by one changes $r=d/q$ by only $d/(q(q+1))$.
Near $q=d/L$ this is of order $(\log d)^2/d$. To distinguish
successive integers we use the exact coverage probability in $s$.
Let $\band$ consist of the integers $q\ge2$ with $|d/q-L|\le1/10$.
The integers $a$ and $b$ in the theorem on page~\pageref{intro:results} are
\[
 a=\max\{q\in\band:s(d,q)\ge e^{-\ell^2/10}\},\qquad
 b=\min\{q\in\band:s(d,q)\le-1/q\}.
\]

\begin{proof}[Proof of the connectivity and mixing theorem]
Section~\ref{sec:tangent} shows that $s>1/q$ at the small-$q$ end
of $\band$ and $s<-1/q$ at the large-$q$ end. For consecutive
integers in $\band$, it gives
\[
 s(d,q)-s(d,q+1)\ge c\ell^2/q>2/q .
\]
For large $d$, $e^{-\ell^2/10}<1/q$ throughout $\band$. Any $q$ that
passes neither test satisfies $-1/q<s(d,q)<e^{-\ell^2/10}$, hence
$|s(d,q)|<1/q$. The gap above allows at most one such $q$, so
$b-a\in\{1,2\}$. For fixed $q$, increasing $d$ by one raises $s$
by more than $2/q$ throughout the band and at all smaller degrees
down to $q-1$. Thus each $q$ accounts for at most one exceptional degree.
Only $O(D/\log D)$ values of $q$ occur in the bands for $d\le D$,
so at most that many degrees are non-typical. We take the graph limit
separately for each fixed $d$.

Since $s(d,q)$ decreases on $\band$, part~(i) of the main theorem
applies from $\ceil{d/(L+1/10)}$, the first integer in $\band$, through $a$.
Each isolated colouring uses all $q$ colours, since a missing colour would
allow a move. Its $q!$ permutations give distinct singleton components. For $\chi(G)\le q<\min\band$, the $q!$
bound follows from Jenssen and Schiller~\cite[Theorem~1.1]{JS} with
$\varepsilon=1/10$. For $b\le q\le2d$, part~(ii) gives the mixing bound,
\eqref{eq:LS} and \eqref{eq:ET}. A finite union bound suffices for fixed $d$.

For $q>2d$ use Jerrum's coupling~\cite{Jerrum}. Update the same
vertex in both chains and couple the uniform choices to maximise
agreement. If $j$ neighbours disagree, the larger list of legal
colours contains at most $j$ colours outside the other list, and
each list has size at least $q-d$. The probability of disagreement
at the updated vertex is at most $j/(q-d)$. If the Hamming distance
is $H$, summing $j$ over all vertices gives $dH$. The expected
distance after one step is at most
\[
 H\left(1-\frac{1-d/(q-d)}{n}\right)
 \le H\left(1-\frac{1}{(d+1)n}\right).
\]
Starting one copy in stationarity gives total variation distance at most
$n\exp(-k/((d+1)n))$ after $k$ steps. Thus $R_q(G)$ is connected and
$t_{\mathrm{mix}}(\eta)\le\ceil{(d+1)n\log(n/\eta)}$ even for growing $d$.
\end{proof}

\noindent
Thus, with high probability, $q_{\mathrm{conn}}\in\{a+1,b\}$ and the
recolouring graph is connected exactly for $q\ge q_{\mathrm{conn}}$
among feasible palettes. No monotonicity assumption is needed.
For $q\ge b$, swapping two colours in use gives a second colouring,
so connectivity rules out isolated ones. For typical $d$,
$b=a+1$, so $a$ is the largest integer for which an isolated
$a$-colouring exists. For a non-typical degree $d$, we have $b=a+2$, and
connectivity and mixing at $q=a+1$ remain open. Even if $s<0$ there,
the first moment excludes only isolated colourings, as
Section~\ref{sec:howmany} explains.

\clearpage
\subsection{Computing the threshold from the degree}
For a given $d$, we can decide which integers pass the two tests
without sampling a graph. The only probability we need is $p_0(d,q)$.
How accurately do we need to compute it? A rough estimate locates
the transition, but deciding between consecutive palette sizes can
require much more precision.

\paragraph{Computing the probability}
A specified set of $j$ colours is missed by all $d$ draws with
probability $(1-j/Q)^d$. There are $\binom Qj$ such sets.
Subtracting the probabilities of missing one colour, adding back
those of missing two, and continuing gives the inclusion--exclusion formula
\[
 p_0=\sum_{j=0}^{Q}(-1)^j\binom Qj\left(1-\frac{j}{Q}\right)^d .
\]

\paragraph{Comparing consecutive numbers of colours}
Begin with $d$ draws from the $Q=q-1$ alternatives. Independently
replace each draw by the new colour with probability $1/q$.
Each old colour now has probability $(1-1/q)/Q=1/q$, just like the
new one. To see all $q$ colours we must still see all the old ones.
Replacing the sole occurrence of an old colour prevents this.
To bound the loss, we count a draw of the new colour as a blank.
Section~\ref{sec:tangent} uses this comparison to prove the spacing
bound for $s(d,q)-s(d,q+1)$ in Section~\ref{intro:threshold}.

To see how the two tests use this probability, write
\[
 F(d,q)=q(1-1/q)^{d/2}p_0(d,q)=e^{s(d,q)}.
\]
Within $\band$, the isolation test asks for $F(d,q)\ge\exp(e^{-\ell^2/10})$.
The rapid mixing test asks for $F(d,q)\le e^{-1/q}$. As we increase
$q$ through the band, the first inequality eventually fails and
the second begins to hold. At most one integer lies between the two
tests. When there is no such integer, the first palette that passes
the rapid mixing test gives $q_{\mathrm{conn}}$ with high probability.

\paragraph{The location of the transition}
Put $M=q e^{-r}$ and $A=\log q-r/2$. The expected number of
labels missed in the experiment defining $p_0$ is
$Q(1-1/Q)^d=(1+o_d(1))M$. A Poisson approximation suggests
$\log p_0\approx-M$. More precisely, Section~\ref{sec:tangent} gives
$s=A-M+O(\ell^4/d)$ in $\band$.
For $r=\ell-2\log\ell+x$ with $x$ fixed, we have
$M\sim e^{-x}\ell$ and $A\sim\ell/2$. These balance at $x=\log 2$,
giving $r=L$ to leading order.

For a closer look, let $r$ vary continuously and put $q=d/r$. At $r=L$,
\[
 M-A=\log\ell+O((\log\ell)^2/\ell),\qquad
 (M-A)'=-\ell/2+O(\log\ell).
\]
Throughout the band $(M-A)'=-\Theta(\ell)$ and $(M-A)''=O(\ell)$.
Taylor's theorem puts the root of $M=A$ at
$r_*=L+2\log\ell/\ell+O((\log\ell)^2/\ell^2)$.
Since $s(d,b)\le-1/b$ and $s(d,b-1)>-1/(b-1)$, the derivative
bound gives $|d/b-r_*|=O(\ell^3/d)$, allowing for
one step in $q$. Hence
\[
 \frac dL-b=(2+o_d(1))\,\frac{d\log\ell}{\ell^3}.
\]

\paragraph{The exact value for typical degrees}
Thus $\ceil{d/L}$ colours suffice for rapid mixing. When $b=a+1$,
$s(d,a)>0>s(d,b)$ and $s(d,q)$ decreases from $b$ to $\floor{d/L}$
in $\band$. Since $e^{s(d,q)}=q(1-1/q)^{d/2}p_0(d,q)$, we obtain
with high probability
\[
 q_{\mathrm{conn}}=1+\max\bigl\{q\in\mathbb Z: 2\le q\le d/L,\quad
 q(1-1/q)^{d/2}\,p_0(d,q)>1\bigr\}.
\]

\clearpage

%% file: front/guide.tex
% !TeX root = ../main.tex
\pdfbookmark[1]{Guide to the proofs}{proof-guide}
\markboth{Guide to the proofs}{}
\section*{Guide to the proofs}
The two parts of the main theorem ask different questions about
the same vertex. In an isolated colouring every alternative colour
already occurs on a neighbour. On the rapid side, we ask how to
give that vertex a choice by changing some of its neighbours.
The exact probability of seeing all the other colours enters both
answers. The two proofs can be read independently.

\subsection*{Mixing from every start}
Jenssen and Schiller~\cite{JS} obtain a quadratic bound by comparing
pairs of updates. We need the comparison to keep working after we
prescribe colours at some vertices. At each stage, we can then
use a different set of prescribed vertices for each contribution
to the entropy. Sections~\ref{sec:criterion}--\ref{sec:mix} explain
why this gives a bound even from a single starting colouring.

\paragraph{The dependence on the degree}
Each stage uses up some of the vertices at which we may prescribe
colours. We can prescribe up to $n/(2d\ell^{10})$ vertices and use
only $O(d^2)$ more per stage. This allows order $n/(d^3\ell^{10})$
stages. The initial entropy bound is $n\log q$. Dividing it by the
number of stages gives $O(d^3\ell^{11})$ since $q\le2d$.
Section~\ref{sec:application} accounts for the error in this division.
The estimates that justify it occupy Sections~\ref{sec:graphs}--\ref{sec:finish}.

\subsection*{Counting isolated colourings}
For a fixed degree, the gap between the rates for independent and
identical pairs is $s$. At the smallest positive value covered by
our theorem, even the error $O(\ell^4/d)$ in the approximation to
$\log p_0$ can exceed the entire gap. We use the approximation to
narrow the search for competing pairs. For the final comparison,
we retain $p_0$ exactly and charge for missing a colour in the
second colouring after seeing every colour in the first.

\paragraph{The remaining fluctuations}
The exponential rate by itself does not tell us how often the
count vanishes. Section~\ref{sec:howmany} shows how short cycles
affect the count. After division by $e^{ns}$, the count converges
in distribution to a positive random variable. This proves that
an isolated colouring exists with high probability.

\subsection*{Reading order}
All references to Jenssen and Schiller (\JS) use version~1.
The background and related work start on page~\pageref{b:history}.
\par\medskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Argument & Sections & Page\\\midrule
Entropy and the reduction to colourings & \ref{sec:criterion}--\ref{sec:application} & \pageref{sec:criterion}\\
Graph estimates, the coverage probability and connectivity & \ref{sec:graphs}--\ref{sec:paths} & \pageref{sec:graphs}\\
Comparing pairs of updates & \ref{sec:forms}--\ref{sec:finish} & \pageref{sec:forms}\\
Degree dependence, accuracy and Lean verification & \ref{sec:degree} & \pageref{sec:degree}\\
Isolated colourings and their fluctuations & \ref{sec:lower}--\ref{sec:howmany} & \pageref{sec:lower}\\
Finding a starting colouring from the graph alone & \ref{sec:sampler} & \pageref{sec:sampler}\\
\bottomrule
\end{tabular*}
\clearpage

%% file: heritage/heritage.tex
% !TeX root = ../main.tex
\pdfbookmark[1]{Background and related work}{background}
\markboth{Background and related work}{}
\section*{Background and related work}\phantomsection\label{b:history}

One isolated colouring rules out a mixing guarantee from every start.
How likely are we to see one if we choose a colouring uniformly?
Even in the range where there are exponentially many of them, their
combined probability can be exponentially small.

\subsection*{The number and the fraction of isolated colourings}

A colour class in a proper colouring is an independent set. A vertex outside the class
can join it in one move precisely when it has no neighbour in it.
Thus an isolated $q$-colouring partitions the vertices into $q$
labelled \emph{maximal} independent sets. This is a \emph{fall
colouring} in the terminology of Dunbar et al.~\cite{histFall}.
For $q=d+1$ every vertex of a $d$-regular graph would have to see
each other colour exactly once. Bonamy, Bousquet and
Perarnau~\cite[Proposition~6]{histBBP} showed that the probability of
this event on a uniform simple random regular graph is exponentially
small in $n$ for each fixed $d\ge3$.

\lead{The transition found by Jenssen and Schiller.}
Write $r=d/q$ and $L=\log d-2\log\log d+\log 2$ as before.
Jenssen and Schiller~\cite[Theorem~1.1]{JS}
fix a margin $\epsilon>0$, take $d$ sufficiently large depending
on it, then let $n$ grow at fixed $d$. With high probability, for
$r\le L-\epsilon$ the recolouring graph has diameter $O_{d,q}(n)$,
the gap of the random-site heat bath lies between $c_\epsilon/n$
and $1/n$, and $O_\epsilon(n^2\log q)$ updates suffice from every
start for total variation error $1/4$. For $r\ge L+\epsilon$ they
give at least $q!$ components whenever a proper colouring exists.

There are two different obstructions in the latter proof.
For $L+\epsilon\le r\le\log d+10$, \JS~Lemma~17.1 gives an isolated
colouring. For smaller feasible palettes their Section~24 gives a colouring
with a nonempty set of vertices each seeing all other colours
\emph{inside that set}. No path can have a first change on the set.
The largest such set is the $(\sigma,1)$-core of a colouring
$\sigma$ in the terminology of Coja-Oghlan, Efthymiou and
Hetterich~\cite[Definition~4.8]{histCEH}. The latter authors study
cores with prescribed colour frequencies and edge counts. Their
Theorem~1.1 places the chromatic number of the random regular graph
at $(1+o_d(1))d/(2\log d)$ with high probability. Thus it takes
asymptotically twice as many colours for connectivity as for existence.

\lead{The role of the exact coverage probability.}
The two endpoints in \JS\ leave
$(2\epsilon+o_d(1))d/(\log d)^2$ colours between them.
Their Section~17 gives the exact rate $s$ used in Section~\ref{intro:test}.
In their isolation range it exceeds a positive multiple of
$\ell$ depending on $\epsilon$. We need only $s\ge\exp(-\ell^2/10)$
for isolation in the band and $s\le-1/q$ for mixing there.
Section~\ref{sec:tangent} compares the remaining interval with
the change in $s$ on adding one colour or one draw.

The same conclusion locates the \emph{fall achromatic number},
the largest number of classes in a fall colouring~\cite{histFall}.
Recall the last palette $a$ certified isolated and the first palette
$b$ certified connected in the connectivity theorem. With high
probability this number belongs to $[a,b-1]$. Indeed isolation at
$a$ gives the lower bound. For $q\ge b$ an isolated colouring and
the colouring obtained by exchanging two of its colours would
contradict connectivity. In particular the number equals
$a$ for a set of degrees of natural density one.

\lead{A separate consequence for a uniform colouring.}
Let $Y$ count the isolated colourings and $Z$ all proper colourings.
For sufficiently large fixed $d$, $|r-L|\le1/10$ and
$s\ge\exp(-\ell^2/10)$,
with probability tending to one over the graph,
\[
       Y=\exp\{n(s+o(1))\},\qquad
       \frac YZ=\exp\{n(\log p_0+o(1))\}.
\]
The first estimate is Section~\ref{sec:howmany}. For the second,
Chen, Wang and Zhang~\cite[Definition~2.5 and Theorem~4.3(3)]{histCWZ}
give $n^{-1}\log Z\to\log q+(d/2)\log(1-1/q)$ in probability,
taking their equal-colour edge weight to be zero. Their upper
threshold on $d$ is $(2+o_q(1))q\log q$, whereas here
$d=(1+o_q(1))q\log q$. Subtraction gives the claim. Since
$0<p_0<1$, exponentially many isolated colourings together have
exponentially small probability. This use of the estimate for $Z$
is independent of the proof of isolation in the band.

\subsection*{What the choice of experiment changes}

\lead{A random boundary on a tree.}
In a uniformly coloured ball of the infinite $d$-regular tree,
look at the distribution of the root colour given the colours on
the outermost level. Uniqueness requires convergence to uniform
as the radius grows, uniformly over feasible outer levels. For
large $d$ the threshold is $q=d+1$~\cite{histJon}. Indeed for
$q\le d$ we can force the root by giving the children of each
vertex all the other colours. In the non-reconstruction question we
average the total variation distance to uniform over the outer
level of the random colouring. Sly~\cite[Theorem~1]{histSly}
places this transition at
\[
      (d-1)/q=\log q+\log\log q+O(1),
      \qquad\text{or equivalently}\qquad d/q=\log d+O(1).
\]
His branching number is $d-1$. An extra branch at the root preserves
reconstruction by ignoring that branch, and preserves
non-reconstruction by conditional independence of the branches
given the root and subadditivity of entropy~\cite[p.~3]{JS}.
Sly and Zhang~\cite[Theorem~1.1]{histSZ} also distinguish retaining
information about the root from determining it uniquely.

\lead{A random colouring of a finite graph.}
Krzakala et al.~\cite[between (3) and (4)]{histKMR} related loss
of decorrelation under a random boundary to a partition of the
solution space into parts with exponentially small relative mass
near their outer boundaries. Zdeborov\'a and Krz\k{a}ka\l{}a%
~\cite[p.~25]{histZK} discuss a further transition at which clusters
carrying most of the probability have a positive fraction of
fixed variables. These are statistical physics predictions.
Molloy~\cite[Theorem~2.3]{histMolloy} gives a rigorous freezing
threshold in the uniform graph with a fixed number of edges. He
samples a uniform colouring and asks which vertices can change
along paths allowing several changes at each step. In particular,
his theorem distinguishes logarithmic and small linear bounds on
the number of changes per step. Our event concerns the existence
of an exceptional start with no single-site exit. The calculation
of $Y/Z$ explains why this event alone tells us little about a
colouring drawn at equilibrium.

There is a related distinction even with single-site moves.
In the uniform graph with $dn/2$ edges, Anastos, Frieze and
Pegden~\cite[Theorem~1.1]{histAFP} obtain a component containing a
$1-o(1)$ fraction of all colourings at $q\ge c d/\log d$ for fixed
$c>3/2$ and sufficiently large fixed $d$. Anastos and
Frieze~\cite[Theorem~1.1]{histAF} obtain full connectivity and
linear diameter for
$q\ge d/(\log d-5\log\log d)+6(\log d)^6+1$.
For the graph in which each edge occurs independently with
probability $d/n$, Schiller~\cite[Theorem~1.1]{histSch} gives
polynomial mixing for $q\ge d+d^{1/2+\epsilon}$, for fixed
$0<\epsilon\le1/2$ and sufficiently large fixed $d$.
In these models $d$ specifies an average degree. The regularity
assumption enters both our counts and the control of individual
updates.

\lead{Sampling with a changing target.}
On the same random regular graphs as here, Galanis and
Zhang~\cite[Theorem~1.4]{histGZ} use edge insertion. Their paper
focuses on independent sets but also treats colourings. Galanis,
\v{S}tefankovi\v{c} and Zhang~\cite[Theorem~1.6 and Corollary~1.8]{GSZ}
use simulated annealing. Both algorithms reach all $q\ge d/\log d$
for sufficiently large fixed $d$, with total variation error
smaller than any inverse polynomial in $n$. For example, the
annealing algorithm begins with independent spins, changes the
interaction, resamples balls and uses a final acceptance test.
For $q=\lceil d/(L+1/20)\rceil$ and large $d$, both sampling
guarantees apply, yet \JS~Lemma~17.1 already gives an isolated
colouring with high probability. A chain started there and updating
one vertex at a time under the final constraint stays there forever.

\subsection*{Why changing one neighbour matters on both sides}

How much can we learn from the expected number of isolated
colourings? Even a large expectation can be due to a few
exceptional graphs. And even if we can rule out isolated
colourings, there could still be two large components. We use
different parts of \JS\ to resolve these difficulties.

\lead{When the expected count is large.}
Kemkes, P\'erez-Gim\'enez and Wormald~\cite{histKPW} applied small
subgraph conditioning to balanced proper colourings of random
regular graphs. The method compares the first two moments of a
count and accounts for the fluctuations due to short cycles.
For isolation, \JS\ record at each vertex the word of colours at
its $d$ incident edge ends opposite that vertex. The word must
contain all other names. For two colourings this requires hitting
all rows and columns of a table of pairs of names.
We use their variational problem, the interpolation for these
joint coverage probabilities and the calculation of the effect
of cycles~\cite[Sections~18--23]{JS}.

The delicate case is a pair of colourings that agree almost
everywhere after permuting the names. At exact agreement their
exponential rate is $s$ compared with $2s$ at independence.
Thus an additive error of order one can reverse the comparison.
Sections~\ref{sec:lower} and~\ref{sec:coarse} retain the savings
on individual entries of the table until all competing pairs are
this close or have independent colour frequencies. Near agreement,
Section~\ref{sec:matching} bounds the probability of covering the
rows by the exact $p_0$ and then charges for a column still missing
when all rows are covered. This is the extra comparison needed
before returning to the quadratic, lattice and cycle calculations
of \JS. Their fixed-margin lemma alone would leave this case open.

\lead{When the expected count is small.}
As in \JS~Sections~3--4, we recolour vertices to match a single
target $\tau$, one colour at a time. Near the transition the count need only
guarantee that a tiny fraction of the vertices can move.
Suppose a vertex cannot move but sees green just once. A change
at the unique green neighbour can free green. We count such
opportunities and test them by redrawing a sparse subset of the
neighbours. Taking a uniform colouring \emph{within the current
component} preserves this distribution under each legal heat-bath
update. Thus the gain from the redraw can be used before
connectivity has been proved. Section~\ref{sec:paths} keeps the
next target colour available until all its users can be moved in
one sequence. A premature ban would cost a colour at precisely the
point at which a single colour matters.

\subsection*{The moves that control the mixing time}

\lead{Dependence on the graph.}
For graphs of maximum degree $d$, Jerrum~\cite{Jerrum} proved
rapid mixing for $q>2d$ by coupling. The connectivity theorem
gives the argument for the heat bath. Vigoda~\cite{histVig} used exchanges of two
colours on a connected component of the subgraph they induce.
Shao and Shi~\cite[Theorems A and B]{histSS} give polynomial
mixing for $q\ge d+2$ and $O_\epsilon(n\log n)$ updates for
total variation error $1/4$ when also $q\ge(1+\epsilon)d$.
See also Boban et al.~\cite[Theorem~1.1]{histBoban} for the latter
result at large degree. Taking $\epsilon=2/d$ in Shao and Shi's Theorem~B
already gives the optimal order in $n$ for every fixed $d$ and
$q\ge d+2$.

There are obstacles to uniform bounds even just above $d$.
For each $q\ge d+2$, $d\ge2$, Shao and Shi~\cite[Sharpness on
bipartite graphs]{histSS} exhibit arbitrarily large $d$-regular
bipartite graphs requiring at least
$\frac{q}{40(q-d)}n\log(4n)$ updates at the same accuracy.
Below $d$, Galanis et al.~\cite[Theorem~1]{histHard} show that
for fixed $3\le q<d$ it is NP-hard to approximate the number of
colourings within a factor $\exp(c_q n)$, for some $c_q>0$, on
bipartite graphs of maximum degree at most $d$. This is a
worst-case counting result. Our probability statements use the
uniform simple regular graph without a bipartiteness constraint.

\lead{Squaring the generator.}
Write $A$ for the negative generator, the sum of the operators
taking a function to its deviation from its one-site conditional
mean, possibly multiplied by update rates
(Section~\ref{sec:criterion}). For a reversible chain the spectral
gap on the orthogonal complement of the kernel is at least $c$ if
and only if $\|Af\|_2^2\ge c\langle f,Af\rangle$ for every real
$f$, with inner product under the stationary distribution.
The discrete Bochner method expands this square over pairs of
updates~\cite[Proposition~1.1 and Corollary~2.2]{histBCDP}.
Chen et al.~\cite[Theorem~1.2]{histChen} related rapid mixing for
independent sets to the least adjacency eigenvalue. G\"obel et
al.~\cite{histGoebel} recovered their spectral criterion by adapting
a calculation for spatial birth and death processes due to
Kondratiev, Kuna and Ohlerich~\cite[Theorem~4.2]{histKKO}.

For colourings, Li and Oveis Gharan~\cite[Theorem~1.5]{histLi}
give quadratic mixing when each initial list exceeds the vertex
degree by more than twice the absolute value of the least adjacency
eigenvalue. On our graphs this suffices with $q=d+C\sqrt d$ for
large enough $C$~\cite[Theorem~1.1]{CGJ}.
Near $r=L$ a vertex may have only its present colour.
The estimate of order $\sqrt d$ on the eigenvalue can overwhelm
even the scale $q\exp(-d/q)$ of a typical list, which is only of
order $\log d$ there.

\lead{Keeping the squares.}
Let $g$ be the change of $f$ on recolouring a specified vertex.
Perform a second move legal at both ends of the first move, and
let $g'$ be the change on the resulting parallel move.
The square $(g'-g)^2$ measures how much the second move affects
the first. Two uses of these squares are central to
\JS~Sections~5--16.
First, when we select a move with weight proportional to its
stationary probability times its rate times $g^2$, the selected
vertex could have a short list even if almost every vertex has a
long one. Redrawing its neighbourhood can lengthen the list. If
the increment is lost in the process, we charge its loss to the
squares. Second, adjacent vertices trying to take the same colour
give signed products of increments. Using an idea of
Yang~\cite[Section~6]{histYang}, \JS\ randomly replace some
users of one colour by alternatives. They record the resulting
colouring, keeping secret which vertices changed. Given this
record the set of changed vertices is an independent set with
probability proportional to a product of vertex weights.
The squares now control averaging the two increments in this
conditional distribution.

We use both arguments. To obtain entropy decay we also need to
limit how many pairs enter the estimate for each site. For the
signed products, comparison on a vertex and its neighbours keeps
the principal squared differences within distance two
(Sections~\ref{sec:sign}--\ref{sec:spatial}). For the selected
vertex, the recursion and the comparison of distant changes
(Sections~\ref{sec:sweep}--\ref{sec:weights}) give weights with a
bounded row sum at each fixed degree. The residual multiple of the
full square is allowed explicitly in Theorem~\ref{thm:abstract}.

\lead{The step from a gap to entropy.}
Caputo, Dai Pra and Posta~\cite[Lemma~2.1 and Proposition~2.5]{histCDP}
use a nonlinear second derivative of entropy to obtain a modified
log-Sobolev inequality. A closer precedent for the classical
inequality \eqref{eq:LS} is Chengzong Zhang's work on independent
sets of random regular graphs~\cite[Appendices F and G]{Zhang}.
Zhang restricts the sum to nearby pairs, marks sites with
probabilities proportional to squared relative increments of an
extremising function, and smooths inside balls. The coefficient
one in the estimate for the energy outside a ball permits exact
cancellation of the distant terms.

Section~\ref{sec:derivative} applies induction to the one-site
deviations of a real function. For each deviation we freeze its
site and its neighbours, then the sites contributing most to the
remaining row. We add vertices with too many frozen neighbours.
The energy left over is bounded by the full square minus the
weighted sum. A bound on component probabilities handles functions
of zero energy, as the example in Section~\ref{sec:criterion}
shows is necessary. At a positive maximum of the excess in the
entropy inequality the derivative in the direction of the
generator gives a contradiction.

\subsection*{Prescribing colours at selected vertices}

Spectral independence, introduced by Anari, Liu and Oveis
Gharan~\cite{histALO}, controls the spectrum of a matrix measuring
how fixing one coordinate changes the marginal probabilities of
others. Chen, Liu and Vigoda~\cite[Theorem~2.9]{histCLV} obtain
entropy tensorisation for bounded-degree spin systems with
connectivity, spectral independence and a lower bound on positive
marginals under every feasible pinning. Blanca et
al.~\cite[Theorem~1.7]{histBlanca} treat general distributions on
blocks of coordinates. Even restricting the number of pins is a
substantial hypothesis. For instance, the sparse localisation
theorem of Jain, Pham and Vuong~\cite[Theorem~1.2]{histJPV} uses
an influence bound under every pinning of at most a fixed fraction
of the binary coordinates, together with a marginal lower bound
for the original distribution.

\lead{A path with two possible colourings.}
Take fixed $d,q$ in \eqref{eq:threshold} with $6\le q\le d$.
Fix any $k\ge2$ before letting $n$ grow. With high probability
there is a path on $k$ vertices in a tree ball containing also
the vertices within distance two of the path, and there is a
proper colouring omitting colour $q$ (Section~\ref{sec:graphs}).
Pin every neighbour off the path, using all the names $3,\ldots,q$
at each path vertex. There are $k(d-2)+2$ pins. These requirements
are consistent since the off-path neighbourhoods are disjoint
and their union is independent.

For feasibility, keep the colouring omitting $q$ beyond the pins,
except that we recolour to $q$ every outside vertex conflicting
with its pin. Each such vertex has a unique pinned neighbour and
that neighbour uses a colour other than $q$. The changed vertices
are independent by the tree property. Either alternation of $1,2$
on the path now completes the colouring. In fact every compatible
exterior allows precisely these two choices. The conditional
distribution gives them equal probability, and no single-site
move can change the alternation. Thus the event of one alternation
has positive entropy and zero one-site losses.

The $k$ indicators that a path vertex agrees with the first
alternation are identical unbiased bits. The variance of their
sum is $k$ times the sum of their variances. Equivalently, in
the binary representation by site-colour indicators the matrix
of conditional probabilities of these bits given one of them
equal to one, minus those given it equal to zero, is all ones.
Since $k$ was arbitrary, even this restricted matrix has no
uniform norm bound. The pin sets in this example violate the
closure condition of Section~\ref{sec:criterion} at every path
vertex.

\lead{Why the choice of pins matters.}
For two probability distributions $\nu,\mu$ on the same assignments, with
$\nu$ supported on the support of $\mu$, write
$D(\nu\Vert\mu)=\sum_{\nu(x)>0}\nu(x)\log(\nu(x)/\mu(x))$.
Entropic independence~\cite[Definition~2 and Theorem~4]{histAJ}
controls the sum of the marginal divergences by a multiple of this
joint divergence. These are the contributions from revealing each
site \emph{first}. Entropy tensorisation bounds the joint divergence
by a multiple of the sum of the contributions from revealing each
site \emph{last}, conditional on all the other answers.

Random restrictions interpolate between these observations.
Halld\'orsson and Trehan~\cite[Theorem~1]{HT} use retention of relative
entropy and expected conditional influence estimates after every
feasible initial pinning. Boban et al.~\cite[Condition~8.1 and
Theorem~8.2]{histBoban} bound marginal divergences at sites of low
remaining degree under every feasible pinning. The two alternations
above show why here we need the freedom to choose which sets to
freeze. In Section~\ref{sec:derivative} this choice may depend on
the function whose entropy we are bounding.

%% file: entropy/criterion.tex
% !TeX root = ../main.tex
\section{A local criterion for entropy decay}\label{sec:criterion}

Consider a finite spin system. A lower bound on the spectral gap
controls the rate at which the chain forgets a small perturbation
of equilibrium. We need control even for a function supported on a
single configuration. To obtain it we keep track of which pairs of
updates contribute to the squared generator. For independent spins
the diagonal terms alone suffice. With hard constraints two adjacent
updates can interfere, so we also retain a limited number of other
terms in each row.

Let $\pi$ be a positive probability distribution on a finite set $\Omega$ of configurations
on the $n$ vertices of a graph $G$ of maximum degree $d$.
All norms and inner products in Sections~1--3 use $\pi$.
For each site $x$ let
\[
 P_x f=\pi[f\mid X_{-x}],\qquad Q_x=I-P_x,\qquad A_x=r_x Q_x ,
\]
where $0\le r_x\le1$ depends only on $X_{-x}$. Thus
$A_x$ is self-adjoint and $0\le A_x\le I$.
Assume $A_x,A_y$ commute at distinct nonadjacent sites.
This holds for proper colourings if rates depend only on neighbours.
Write $U$ for the active sites, $W=V\setminus U$ and
\begin{align}
 A=A_U&=\sum_{x\in U}A_x,\qquad
 \cE(f)=\av{f,Af},\nonumber\\
 B_w(f)&=\sum_{x,y\in U} w_{xy}\av{A_xf,A_yf}.\label{eq:B}
\end{align}
For each $U$ use weights $0\le w_{xy}\le1$ equal to one on the
diagonal and on edges, with row sums at most an integer $M_*\ge1$.
In particular every active vertex has at most $M_*-1$ active
neighbours. Each weight is a number for the given $U$, common to
all configurations.
Commutation gives nonnegative terms at every other ordered pair, so
$B_w(f)\le\norm{Af}^2$. The weights need not be symmetric.

\lead{Freezing sites.}
Switching off all updates in $W$ leaves the space and measure unchanged.
The chain separates into components, each having fixed values on $W$.
Two configurations are in the same component if one can reach the other
using active updates of positive rate. The kernel of $A$ consists of
functions constant on each component, by the conditional variance formula.

\begin{theorem}[Local second moments]\label{thm:abstract}
Suppose $\min_\omega\pi(\omega)\ge e^{-B}$ for $B>0$ and every set
of at most $\gamma n$ vertices spans at most $h/2$ times its size in edges,
where $0<\gamma\le1$ and $h\ge 1$ is an integer. Call $W$ closed if each vertex outside it has fewer
than $h$ neighbours in $W$. For every closed $W$ of size at most
$\gamma n$, assume the following, with constants $b,c>0$ and $K\ge0$.
\begin{enumerate}[label=(\roman*)]
\item Every component with active sites $V\setminus W$ has
$\pi$-mass at least $e^{-b|W|}$.
\item For every real $f$ on $\Omega$,
\begin{equation}\label{eq:criterion}
 B_w(f)+(K/n)\norm{Af}^2\ \ge\ c\cE(f).
\end{equation}
\end{enumerate}
Put $J=\ceil{\gamma n/(4M_*)}$. Suppose $J=1$ or $2M_* bJ\le B$.
Then $\Ent_\pi(f^2)\le C\sum_{x\in V}\av{f,A_xf}$ for every real $f$,
where one may take
\[
 C=(B/J+2)(1+KJ/n)/c .
\]
\end{theorem}

In particular one may verify (i) by proving connectivity on each
nonempty prescription and a lower bound on its probability.
One may check (ii) separately for each prescription using its
conditional law. All three forms sum with the same probability
weights. Condition (ii) allows signed functions, with no restriction
on how many coordinates they use.

\lead{Why the mass condition matters.}
On the path with $n$ sites take $\sigma_k=1^k0^{n-k}$, $0\le k\le n$,
with probabilities proportional to $\theta^k$, $0<\theta<1$ fixed.
Use unit rates. Freezing sites gives intervals of $k$. A change at
$x$ only joins $k=x-1$ to $k=x$, so nonadjacent products vanish
and $B_w=\norm{Af}^2$. Conjugating by square roots of probabilities
gives $A=D^\top D$ on an interval, where each row of $D$ has entries
$(-\sqrt\theta,1)/\sqrt{1+\theta}$ in two consecutive columns.
The tridiagonal $DD^\top$ has minimum eigenvalue at least
$1-2\sqrt\theta/(1+\theta)>0$. Thus (ii) holds with $K=0$.
But freezing the last bit at one isolates $\sigma_n$ of exponentially
small probability. For its indicator the ratio of entropy to energy
is of order $n$.

%% file: entropy/derivative.tex
% !TeX root = ../main.tex
\section{Freezing a neighbourhood for each deviation}\label{sec:derivative}

Fix the active set $U$ and put $A=A_U$.
At $x\in U$ take the weighted deviation
\[
 v_x=A_x^{1/2}f=\sqrt{r_x}(f-P_x f).
\]
The identity $\sum_{x\in U}\norm{v_x}^2=\cE(f)$ will pay for
freezing sites. All $v_x$ live on the same probability space as $f$.

\begin{lemma}[Entropy derivative]\label{lem:secant}
If $\pi[f^2]=1$, then
\[
 \av{Af,f\log f^2}\le\sum_{x\in U}\Ent_\pi(v_x^2)+2\cE(f).
\]
The left side is half the derivative of $\Ent_\pi((f+tAf)^2)$
at zero.
\end{lemma}
\begin{proof}
Fix $x$ and write $u=P_x f$, $v=v_x$ and $H(s)=s\log s^2$,
with $H(0)=0$. Conditioning gives
$\av{A_xf,H(f)}=\pi[r_x(f-u)(H(f)-H(u))]$.
Where $f\ne u$, integrate $H'$ along the segment and apply Jensen's inequality to obtain
\[
 \frac{H(f)-H(u)}{f-u}
 =2+\int_0^1\log\!\big(((1-t)u+tf)^2\big)\,\dd t
 \le 2+\log Z,\qquad Z=\frac{f^2+fu+u^2}{3}.
\]
The logarithmic singularity is integrable even if the segment crosses
zero. Since $\pi[fu]=\pi[u^2]\le1$, we have $\pi[Z]\le1$.
For $E=\pi[v^2]>0$, Jensen under the density $v^2/E$ gives
$\pi[v^2\log(ZE/v^2)]\le E\log\pi[Z]\le0$, with zero
contribution off the support. Thus the contribution at $x$ is at most
$\Ent_\pi(v^2)+2E$, also when $E=0$. Sum over $x$.
The derivative identity follows since $s^2\log s^2$ has derivative
zero at the origin.
\end{proof}

\lead{The induction step.}
Suppose that for each $x\in U$ we may choose a set $U_x\subseteq U$
by the rule below and have
\begin{equation}\label{eq:child}
 \Ent_\pi(g^2)\le M'\av{g,A_{U_x}g}+L'\norm g^2
 \qquad\text{for all real }g ,
\end{equation}
where $M'\ge0$. Assume \eqref{eq:criterion} at $U$ and set
\[
 M=(1+K/n)M',\qquad L=L'+2-cM'.
\]
If every component at $U$ has probability at least $e^{-L}$,
we claim \eqref{eq:child} at $U$ with coefficients $M,L$.

For each nonadjacent $y\ne x$, commutation and the spectral
theorem give
$\av{v_x,A_yv_x}=\av{A_x f,A_y f}\ge0$.
At each given $f$ choose $N_x$ of size at most $M_*$ containing
$x$ and all active neighbours, then filling available slots with the
largest other terms $\av{A_xf,A_yf}$. Ordering these nonnegative
terms shows that their sum on $N_x$, with the mandatory terms,
is at least the fractional sum in row $x$. Let $U_x$ omit all of $N_x$
and possibly further sites. We then have
\begin{equation}\label{eq:far}
 \sum_{x\in U}\av{v_x,A_{U_x}v_x}\le\norm{Af}^2-B_w(f).
\end{equation}
For any unit $f$ the lemma, \eqref{eq:child}, \eqref{eq:far}
and \eqref{eq:criterion} now give
\[
 \av{Af,f\log f^2}
 \le M'\big(\norm{Af}^2-B_w(f)\big)+(L'+2)\cE(f)
 \le M\norm{Af}^2+L\cE(f).
\]

It remains to recover the entropy inequality from its derivative.
Maximise
$\Ent_\pi(f^2)-M\cE(f)-L\norm f^2$
on the unit sphere and call the maximum $\theta$. If $\theta>0$,
a maximiser must have positive energy. Indeed a unit vector in the
kernel is constant on each component, so $f^2\le e^L$ by the mass bound.
By homogeneity the same expression with $L+\theta$ in place of $L$
has global maximum zero at $f$. Differentiating there in direction $Af$
gives
\[
 \av{Af,f\log f^2}=M\norm{Af}^2+(L+\theta)\cE(f),
\]
contradicting the preceding upper bound.

\begin{proof}[Proof of Theorem~\ref{thm:abstract}]
Let $J=\ceil{\gamma n/(4M_*)}$ and $r_*=(1+K/n)^{-1}$. For
$0\le j\le J$ use coefficients
\[
 M_j=M_0 r_*^j,\qquad
 M_0=\frac{B+2J}{c\sum_{i=1}^{J}r_*^i},\qquad
 L_j=c\sum_{i=1}^j M_i-2j .
\]
These obey the recurrences above, taking the primed coefficients
at $j+1$. We have $L_0=0$, $L_J=B$ and $L_j\ge Bj/J$ by concavity.
At depth $J$ every set of active sites works by the atom bound.

At each depth $j<J$ use all closed $W$ of size at most
$\gamma n$ satisfying
\[
 h|W|-e(W)\le hM_*j ,
\]
where $e(W)$ counts edges inside $W$. Thus $|W|\le2M_*j$ by sparsity.
In particular $b|W|\le L_j$, by $2M_* bJ\le B$ if $J>1$. The empty set qualifies at depth zero.

To take the step, freeze $N_x$. If $j+1=J$
we may simply freeze everything. Otherwise at most $M_*$ sites are added, so the new size is at most $2M_*(j+1)<\gamma n/2$.
The quantity $h|W|-e(W)$ increases by at most $hM_*$.
Until the set is closed, add any vertex with at least $h$
neighbours in it. These additions do not increase this quantity.
The size stays at most $2M_*(j+1)$ by sparsity, since one extra
vertex still leaves the size at most $\gamma n$. This supplies
the required sets $U_x$. Backward induction proves the result with
coefficient $M_0$.

Finally for $K>0$ sum the geometric progression and use
$(1+K/n)^J\ge1+KJ/n$ to get
\[
 \sum_{i=1}^{J} r_*^i=\frac{1-(1+K/n)^{-J}}{K/n}
 \ge\frac{J}{1+KJ/n}.
\]
For $K=0$ the sum is $J$. Hence
\[
 M_0\le\frac{(B/J+2)(1+KJ/n)}c.
\]
\end{proof}

Only the derivative bound uses the sets $N_x$. They may be chosen
afresh for each function since the next stage holds simultaneously
for all eligible closed sets. No derivative of this choice is needed.

%% file: entropy/decay.tex
% !TeX root = ../main.tex
\section{From the functional inequality to pointwise sampling}\label{sec:mix}
Since $A_x\le Q_x$, the conclusion of Theorem~\ref{thm:abstract}
implies \eqref{eq:LS}. Here are two consequences, stated to fix
the normalisation of time and the error criterion.

\subsection{Entropy tensorisation}
For a probability law $\nu$ and $g\ge0$ with $\nu[g]=1$, Jensen's
inequality under $g\nu$ gives
\[
 \Ent_\nu(g)\ge-2\log\nu[\sqrt g]\ge 1-\nu[\sqrt g]^2
                      =\Var_\nu(\sqrt g).
\]
Rescale and apply on each one-site conditional space to see that
\[
 \Ent_\pi(g)\le C\sum_x\pi[\Ent(g\mid X_{-x})].
\]
The conditional entropy here is the entropy of $g$ as a function
of the one remaining site. Its mean equals
$\Ent_\pi(g)-\Ent_\pi(P_xg)$ by the chain rule. Since
$P=n^{-1}\sum_x P_x$ and entropy is convex, one update reduces
relative entropy to equilibrium by a factor at most $1-1/(Cn)$.

\subsection{A bound simultaneously at every target}
We include the short discrete-time derivation. For the classical
mixing implication see also Diaconis and Saloff-Coste~\cite[Corollary 3.8]{DSC}.
Let $g\ge0$ with $\pi[g]=1$, set $z=\pi[g^2]\ge1$ and
$z'=\pi[(Pg)^2]$. Jensen's inequality under $g^2\pi/z$ applied
to $1/g$ on its support gives
$\Ent_\pi(g^2)\ge z\log z$.
The squared norm of the average of the $P_xg$ is at most the
average of their squared norms. Since these are orthogonal
projections, \eqref{eq:LS} gives
\[
 z\log z\le C\sum_x\pi[\Var(g\mid X_{-x})]\le Cn(z-z').
\]
Thus $\log z'\le\log z+z'/z-1\le e^{-1/(Cn)}\log z$.

Take $g_\sigma=\1_{\{\sigma\}}/\pi(\sigma)$ and
$B\ge\log(1/\pi_{\min})$, where $\pi_{\min}$ is the smallest
atom. Iteration gives
$\norm{P^k g_\sigma-1}^2\le\exp(B e^{-k/(Cn)})-1$.
By reversibility,
\[
 \frac{P^{2k}(\sigma,\tau)}{\pi(\tau)}-1
    =\av{P^k g_\sigma-1,P^k g_\tau-1}.
\]
Cauchy--Schwarz bounds the absolute value by $\eta$ whenever
$k\ge Cn\log(B/\log(1+\eta))$. Further updates preserve the
bound by averaging. We have $B=n\log q$ available for colourings.

%% file: connectivity/application.tex
% !TeX root = ../main.tex
\section{Reduction for random regular graphs}\label{sec:application}
Write \JS\ for the first version of Jenssen and Schiller
\cite{JS}. We use their counting argument and estimates on fields
of moves and on independent sets. We identify these inputs by section
and check the degree range in \sectionref{sec:graphs}.

Put $\ell=\log d$. The two cutoffs play different roles. We take
\[
 \gamma=(2d\ell^{10})^{-1},\quad\delta_*=(d^2\ell^{13})^{-1},\qquad h=\floor{\alpha_0\ell}.
\]
We allow prescriptions on at most $\gamma n$ sites.
The parameter $\delta_*$ bounds the squared generator norm per site
at unit energy in the signed estimate. Choose $\alpha_0>0$
small enough for the deletion steps in \sectionref{sec:paths}.
For the range $r\le L-1/10$ use fixed $\eps=1/10$ when applying
\JS. Constants denoted by a dependence on $\eps$ in the band
$|r-L|\le1/10$ will also be absolute. We write
$o_d(1)$ for deterministic errors uniformly small as $d$ increases
in the stated range, after choosing all fixed constants. Such errors
need only be sufficiently small when $d$ is fixed. Failure probabilities
of graph events must tend to zero also at every fixed eligible degree.
All graph events are imposed simultaneously on the original graph.
No new graph is sampled after prescribing vertices.

\subsection{Prescribed colours and update rates}
Write $W$ for the prescribed set, $U=V\setminus W$ and $\mu$ for
the uniform conditional law. The list $L_v$ of a free vertex removes
the colours of prescribed neighbours. Write $a_v$ for the number of
currently legal colours at $v$, including its own colour. A rate
$s_v$ per choice corresponds to $r_v=a_v s_v$ in
\sectionref{sec:criterion}. Use
the rates of \JS,
\begin{equation}\label{eq:rates}
 s_v=\frac1{\max\{\kappa\ell,a_v\}},\qquad
 \frac1{\kappa\ell}\le r_v\le1 .
\end{equation}
Here $\kappa$ is a sufficiently large absolute constant. These
operators on the free vertices are precisely the original ones
restricted to the prescription. We henceforth compute the forms
with $\mu$. For a vector supported on the event this changes all
forms in \eqref{eq:criterion} by the same factor.

\begin{proposition}\label{prop:seq}
Assume \eqref{eq:threshold} and the simultaneous graph events
of Sections~\ref{sec:graphs}--\ref{sec:paths}. The following hold
for every closed $W$ of size at most $\gamma n$ and every feasible
prescription on it.
\begin{enumerate}[label=(\alph*)]
\item The conditional space is connected by free single-site changes.
\item For each free $v$ and $i\in L_v$ we have $\mu(X_v=i)\ge 2^{-d}/q$.
\item There are weights as in \sectionref{sec:criterion} with
$M_*=\ceil{C d^2}$ and an absolute $c>0$ such that the following holds.
The weights depend only on the free and ambient graphs and fixed
parameters. In particular they are the same for every feasible
colouring of $W$. For all real $f$,
\[
 \cE(f)=1,\quad\norm{Af}_\mu^2\le\delta_* n
       \quad\Longrightarrow\quad B_w(f)\ge c .
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Reduction of the main theorem to Proposition~\ref{prop:seq}]
We first remove the cutoff on each conditional space.
In Lemma~\ref{lem:square}, valid without the cutoff, only
the term $J$ in \eqref{eq:SJ} can be negative. For each colour its
summand is the adjacency form on the vector with entries
$s_v g_{v,i}$, extended by zero outside the free sites. The constant
direction is nonnegative. By \eqref{eq:graph} and \eqref{eq:rates},
\[
 B_w\ge J\ge-C\sqrt d\,\mu\sum_{v,i}s_v^2g_{v,i}^2
        \ge-\frac{2C\sqrt d}{\kappa\ell}\cE(f).
\]
Here $J$ denotes a signed form. If $\norm{Af}_\mu^2$ exceeds
$\delta_* n\cE(f)$, the term $(K/n)\norm{Af}_\mu^2$ in
\eqref{eq:criterion} covers this loss and leaves $c\cE(f)$ for
\[
 K=(2C\sqrt d/(\kappa\ell)+c)/\delta_*=O(d^{5/2}\ell^{12}).
\]
Otherwise use (c) by homogeneity. At zero energy all increments
vanish. Since the weights agree across prescriptions, averaging
these inequalities with their original probabilities gives
\eqref{eq:criterion}. A cutoff imposed only after averaging
would give no corresponding bound on each conditional space.

Remove vertices of degree below $h$ successively within $G[W]$,
by \eqref{eq:set} with $j=\floor{h/2}$. Prescribe in reverse order.
Every prefix is closed, since unprescribed vertices of $W$ have at
most $h-1$ earlier neighbours, and vertices outside $W$ satisfy the
bound even at the end. Each next prescribed colour belongs to the list allowed by the
prefix, since the final prescription is feasible. Multiplying (b)
along the prefixes gives mass at least $(2^{-d}/q)^{|W|}$.
By (a) the prescription is a single component. Thus we may take
\[
 b=d\log 2+\log q,\qquad B=n\log q.
\]
Indeed each atom has probability at least $q^{-n}$. Now $J$
denotes the induction depth $\ceil{\gamma n/(4M_*)}$.
If $J>1$ then $2M_* bJ\le b\gamma n\le B$. Also
\[
\begin{aligned}
 KJ/n&\le K/n+K\gamma/(4M_*)
       =O(d^{5/2}\ell^{12}/n+\ell^2/\sqrt d)=o_d(1),\\
 B/J&\le 4M_*\log q/\gamma=O(d^3\ell^{11}),
\end{aligned}
\]
since $n\ge d^6\ell$. Apply Theorem~\ref{thm:abstract} and
\sectionref{sec:mix} to finish.
\end{proof}

\lead{Guide to the proof.}
\sectionref{sec:paths} proves connectivity. To prove (c), expand the
square of the generator in \sectionref{sec:forms}. The only negative
term of importance comes from two adjacent vertices trying to take
the same colour. We control it by representing each colour as an
independent set. A separate argument shows that a move weighted by
its contribution to the energy usually has enough available colours,
or else the mixed differences in the square pay for the shortage.
That argument also gives the one-site estimate (b). Both use the
empirical estimates starting in \sectionref{sec:emp}.

%% file: connectivity/graphs.tex
% !TeX root = ../main.tex
\section{Simultaneous properties of the original graph}\label{sec:graphs}
We record the graph estimates carefully because a theorem for every fixed
degree need not hold along a growing sequence. Write $A_G$ for adjacency,
$M_G=A_G-(d/n)\1\1^\top$ and $H(s)=s\log(\ee n/s)$ with $H(0)=0$.
By Cook, Goldstein and Johnson~\cite[Theorem 1.1]{CGJ}, with high probability
\begin{equation}\label{eq:graph}
 \norm{M_G}_{\rm op}\le C\sqrt d .
\end{equation}
Throughout this section $d^6\ell\le n$. All assertions hold simultaneously
with high probability, including for every $q$ in \eqref{eq:threshold}.

\subsection{Switches and small sets}
A uniform pairing of $nd$ labelled stubs gives the uniform simple graph
on conditioning on simplicity. The cost of conditioning is at most
$\exp(O(d^2\log(nd)))$. Indeed the expected number of loops plus
unordered pairs of parallel edges is $O(d^2)$ by exposing one and two
pairs. At least half the pairings have at most $Cd^2$ such defects.
Switch a loop or copy of a repeated edge $ab$ with an ordinary edge
$xy$ away from $a,b$ and their neighbours, making $ax,by$. For a loop
take $a=b$. There are only $O(d^2)$ excluded edges including defective
ones. Such a switch decreases the defect count. Counting reverse
sequences of at most $Cd^2$ switches, each with $O((nd)^2)$ choices,
proves the bound.

Small events will be estimated in the simple graph. Given a feasible
prescription of at most $nd/4$ distinct edges, write $r_a$ for the
number of unprescribed edges still needed at $a$. The probability of
an additional specified edge $ab$ is at most $4r_a/n$. From a graph
containing $ab$, switch it with an oriented unprescribed edge $xy$
away from $a,b$ and their neighbours. At least $nd/4$ choices work.
There are at most $r_a d$ reverse choices. Consequently any fixed
$t\le nd/4$ edges have inclusion probability at most $(4d/n)^t$.

A union over sets of size $s=un$ thus bounds the probability that
some such set spans at least $js$ edges by
\begin{equation}\label{eq:set}
 \left[\frac{\ee}u\left(\frac{2\ee d u}j\right)^j\right]^s
 \qquad(js\le nd/4).
\end{equation}
Use $(j,u_{\max})=(2,d^{-3}),(6,d^{-2}),(\floor{h/2},1/(2d\ell^{10}))$ and
$(\ceil{20\ell/\log\ell},\sqrt\ell/d)$. In each case the bracket
is at most $1/2$. At fixed $s$, $d\le n^{1/6}$ and $j\ge2$
give an upper bound $(\ee n/s)(\ee ds/n)^2\le\ee^3s n^{-2/3}$
for large $n$. The summable bound $2^{-s}$ therefore suffices along
every admissible sequence. In the third case the log bracket at the upper end is
$\ell+O(\log\ell)-\Omega_{\alpha_0}(\ell\log\ell)$.
The first gives $3$-degeneracy up to size $d^{-3}n$, meaning
a vertex of degree at most three in every nonempty induced subgraph
of such a set. The third gives degree less than $h$ by the same
argument up to size $\gamma n$.

For any $X_0$ of size at most $n\sqrt\ell/d$, the edges incident to
$X_0$ admit an orientation of outdegree $o_d(\ell)$. For small induced
sets use the last choice of $j$ above. For a larger set $D$ of size
$s$ count edges between $D\cap X_0$ and $D$, using at most
$s n\sqrt\ell/d$ possible edges and $2^s$ choices of $D\cap X_0$.
The new bracket is at most
$(2\ee/u)(4\ee\sqrt\ell/j)^j=o_d(1)$, and $js>nd/4$ would require
more edges than can touch $X_0$. Remove minimum-degree vertices
successively and direct the edges out of the removed vertex.

\subsection{Trees used for conditional experiments}
No neighbourhood spans more than one edge and no two vertices have
more than two common neighbours. Each violation has a witness with
at most six edges and at least one more edge than vertices, costing
$O(d^6/n)$ in total. For fixed $r$ the expected number of non-tree
radius-$r$ balls is $O_r(d^{2r+1})$. Count the two paths in a
breadth-first tree from the centre to the endpoints of an extra edge,
together with that edge.
Thus at most $n/(d\ell^{12})$ centres fail the
radius-one test and at most $n\sqrt\ell/d$ fail the radius-two test,
by Markov. These bounds suffice for empirical and signed estimates.

For a test at a specified centre we cannot discard even a single
bad ball. Instead observe that every radius-two ball has at most
five extra edges beyond a spanning tree. Six such edges, together
with the twelve paths to their endpoints from the centre in a
breadth-first tree, give a connected witness with at most $30$
edges and five more edges than vertices. The expected number is
$O(d^{30}/n^5)=o(1)$. This last property persists on every induced
subgraph, since a free ball is a connected subgraph of the ambient
ball and its number of independent cycles cannot increase.

\subsection{A target with spare colours}
We need a proper colouring with $q_0=\ceil{3q/4}$ colours. For a
uniform proof choose $k=\ceil{0.70d/\ell}$ and first pair stubs at $n'$
vertices, where $n'$ is the largest multiple of $2k(k-1)$ at most $n$.
Count balanced $k$-colourings with precisely $n'd/[k(k-1)]$ stubs
from each class to each other one. For the count $Y$, the pairing
formula in \JS, Section 3 and Stirling give
\[
 \log\E Y=n'[\log k+(d/2)\log(1-1/k)]+O(k^2\log(nd)).
\]
To bound the second moment from above, allow all pairs of proper balanced
colourings. Their overlap table $P$ of joint frequencies has row and
column sums $1/k$. The mass of allowed ordered pairs of independent
joint labels is $T=1-2/k+\norm P_2^2$, where the norm is Euclidean
on the entries. Draw $n'd$ joint labels independently with law $P$, pairing
consecutive positions. Conditional on the exact histogram $n'dP$,
this gives the labels in a uniform pairing. The conditioning
costs $\exp(O(k^2\log(nd)))$ by Stirling. Thus the probability of
joint properness is at most $T^{n'd/2}\exp(O(k^2\log(nd)))$.
Counting assignments by their entropy $H(P)=-\sum P_{ij}\log P_{ij}$
gives a log first moment at most
$n'[H(P)+(d/2)\log T]+O(k^2\log(nd))$. Summing over histograms
costs another $O(k^2\log(nd))$ on this scale.

For $P_*$ the uniform table put $u=\norm{P-P_*}_2^2$. Since
$k^2P_{ij}\le k$,
\[
 H(P)\le2\log k-k(\log k-1)u,\qquad
 \log T\le2\log(1-1/k)+u/(1-1/k)^2 .
\]
Indeed $(z\log z-z+1)/(z-1)^2$ on $[0,k]$ is at least
$(\log k-1)/k$, by its decreasing integral representation
$\int_0^1(1-s)/(1+s(z-1))\,ds$ with removable values understood.
Now $k(\log k-1)>d/(2(1-1/k)^2)$ for large $d$. Hence
$\pr(Y>0)\ge\exp(-O(k^2\log(nd)))$ by Cauchy--Schwarz.

In the full pairing prescribe internal pairs on the remaining vertices,
at extra logarithmic cost $O(dk^2\log(nd))$. The fewest vertices $Z$
one must delete to obtain a $k$-colouring therefore satisfies
$\pr(Z\le2k^2)\ge\exp(-O(dk^2\log(nd)))$. A switch changes $Z$ by at
most four. Exposing pairs sequentially, two next choices couple by
one switch, so the tails at distance $t$ from the mean are at most
$\exp(-\Omega(t^2/(nd)))$. The lower tail yields
$\E Z\le2k^2+O(dk\sqrt{n\log(nd)})=o(n/\ell^2)$.
The upper tail gives $Z\le n/\ell^2$ even after conditioning on simplicity.
By \eqref{eq:graph} the removed vertices induce a graph of degeneracy
at most $d/\ell^2+C\sqrt d$. Colour them in reverse minimum-degree order
with fresh colours. In total we use fewer than $0.72q$ colours.

\subsection{Uniformity of the estimates used from \JS}
We check the degree range of the estimates needed from \JS.
The first two estimates below are proved here.

\lead{A bound for missing colours.}
Let $H$ count the colours in a fixed test set missed by independent
draws, possibly with different distributions. For $\lambda\ge0$,
\begin{equation}\label{eq:miss-mgf}
 \E e^{-\lambda H}\le\exp(-(1-e^{-\lambda})\E H).
\end{equation}
Indeed, conditioning on missing one colour can only help hit the
others, by redrawing its occurrences. Thus the probability of hitting
every colour in any subset is at most the product of the individual
hit probabilities, by induction. Expand the product of the factors
$e^{-\lambda}+(1-e^{-\lambda})\1_{\{\text{colour hit}\}}$
to obtain \eqref{eq:miss-mgf}.

\lead{Poor vertices.}
We give one version of the calculation of \JS, Lemma~3.1, for both
the initial deletion rounds and the list estimates in
\sectionref{sec:flow}. Put $q_0=\ceil{3q/4}$ and $M=qe^{-r}$.
Take $0\le j<q_0$, a set of $tn\le(1-j/q_0)n$ vertices and a proper
colouring of its induced graph from $p=q-j$ colours. A vertex is
poor if fewer than $2\delta M$ colours other than its own are absent
among its neighbours in the set. Take $\xi=1/100$. There are absolute
$\delta>0$, $0<\alpha<1/10$ and $C_0>0$ such that the following
bounds hold simultaneously for $r\le L-1/10$, and also in the band
$|r-L|\le1/10$ when $t\le1-C_0/\ell$.
\begin{itemize}
\item At most $d^{-\alpha}n$ vertices are poor if $t\le1-\xi$
or $q>2d/\ell$.
\item For $t\ge d^{-\alpha}$ at most a fraction $1-2\xi$ are poor.
\end{itemize}

Here are details. Set $R=dt/p$, $M_t=pe^{-R}$. We have $p\ge q/4$,
$j/q\le0.8(1-t)$ and $R\le r$, so $M_t\ge M/4$.
For a proposed set of $yn$ poor vertices, $y\ge d^{-\alpha}/2$,
use the pairing count \eqref{eq:pair} below, marking just these
vertices besides the colours and the exterior. Its proof works for
all $p=O(d)$ and all $t$. Discard $D>10\ell/d$ as there.
Since $D\ge t^2/p$, before testing the vertices the log count
divided by $n$ is at most
\[
 O(1)+t(\log p-R/2).
\]
In the independent draws of that count the mean internal target
mass over the selected vertices is at most
$t+\sqrt{2D}/y$ by Pinsker. Thus by convexity of $(1-z)^d$ the
mean number of missed alternatives per selected vertex is at least
\[
 (p-1)\left(1-\frac{t+\sqrt{2D}/y}{p-1}\right)^d
       =(1-o_d(1))M_t,
\]
since $d/p=O(\ell)$ and $y\ge d^{-\alpha}/2$. Apply
\eqref{eq:miss-mgf} with $\lambda=6$ and choose $\delta$ small
enough that the tests subtract at least $0.99yM_t$ from the rate.

If $t\le1-\xi$ then $R\le(1-0.2\xi)r$, and if $q>2d/\ell$
then $R\le\ell/2$. In either case $M_t$ exceeds $d^{2\alpha}$
for small enough $\alpha$. This excludes even $d^{-\alpha}n/2$
poor vertices, proving both bounds in these cases.

Otherwise $t>1-\xi$ and $p\ge0.99q$. We have $R\le L-1/10$
also in the band, since $t\le1-C_0/\ell$ gives
$R\le r-C_0/6$ for large enough $C_0$. The ratio
$pe^{-R}/(\log p-R/2)$ decreases with $R$ up to $L-1/10$.
At that endpoint it is at least $(0.99-o_d(1))e^{1/10}$
since $q\ge d/(L+1/10)$. Thus $0.99(1-2\xi)M_t$ exceeds
$\log p-R/2$ by $\Omega(\ell)$. All violations have negative
rate of order at least $\ell$, including the costs of conditioning
and summing over stages and palettes.

\lead{Short lists, \JS\ Section 7, on the whole range.}
For the independent-edge exposure in their proof, conditioning on
regularity costs at most $d^n$. Indeed in their exact formula the log
probability equals $-n(\log(d!)-d\log d+d)+O(d^2\log(nd))$ by
Stirling and our simplicity bound. The error in the mean of their
$\beta_i$ is $O(d^2/(nq))$ by expanding $\log(1-d/n)$.
Their bound
$d^{-5n}$ absorbs regularity conditioning, the $nq^2(4q)^n$ choices
and the $O(d(1+\log\ell))$ palette and grid choices. Here only edges
touching the outside of the proposed short set are exposed. One uses
the independent trials before conditioning on validity of the proposed
colouring.

\lead{The probability estimates needed here.}
The short-list exposure just discussed is the random graph input
to the proof of \JS, Proposition~7.1. We use the grid inequalities
from that proof with the new conditional tests in
Sections~\ref{sec:grid} and~\ref{sec:flow}. We also repeat the
balance argument of \JS, Lemma~8.2 in Section~\ref{sec:flow}.
Their probability of an exceptional move at fixed $d$ would
not give the estimate we need. Our tests are for our prescribed
lists and their errors are summed over colours in
Section~\ref{sec:emp}. In contrast, the product entropy inequality
in their Section~5 and the vacant-corner and sparse-edge
bounds in their Section~12 are inequalities on fixed finite
spaces. For those steps it suffices to check the list lengths,
activities and incidence conditions at the point of use. We give
the double-star comparison in Section~\ref{sec:cond}.

\lead{Independent sets, \JS\ Lemma 8.1.}
The size bound $4n\ell/d$ follows directly in the pairing model.
For $m=\ceil{4n\ell/d}$ vertices, avoiding internal pairs costs at most
$\prod_{i=0}^{dm-1}(1-(dm-i-1)/(nd))\le\exp(-dm^2/(2n)+1)$
by sequential exposure. This absorbs the $\binom nm$ choices and
the cost of simplicity. We also use the \JS\ bounds on the number of vertices outside an independent set with
no neighbour in it when $qe^{-d/q}\le K\ell$, for any fixed $K$,
with constants depending on $K$. Conditional
on independence, exterior stubs paired into the set form a uniform
subset of the prescribed size. The cost of conditioning independent
markers on this size is at most $nd+1$ since the size is a mode.
The exponential margins of order $n\ell^2/d$ absorb this and all
conditioning and size costs.

\lead{Weighted cuts and spectrum, \JS\ Section 14 and appendix.}
We use their Lemma 14.1 and their row cut. In the proof of
the integer test, if the sum of support sizes is at most $n/d^2$,
use \eqref{eq:set} at $j=6$. At larger sums $s$ the pairing switching
inequality gives a margin $\exp(-c s\ell)$ after union over the
$\exp(O(s\ell))$ tests by choosing a large deviation multiplier.
This absorbs simplicity conditioning. The fractional and weighted
consequences are deterministic.

We will also use their switching inequality with a refined union bound.
For all sets $X,Y$ of sizes $a,b$ we have
\begin{equation}\label{eq:cut}
 |\1_X^\top M_G\1_Y|
 \le C\left(\sqrt{\tfrac dn ab(H(a)+H(b))}+H(a)+H(b)\right).
\end{equation}
At $a+b\le n/d^2$ use \eqref{eq:set} as before.
Otherwise use
the symmetric weights $(\1_X\1_Y^\top+\1_Y\1_X^\top)/2$ in
the switching lemma of the appendix. The variance parameter is
$O(dab/n)$, the bias is $O(1)$, and the maximum pair weight is at
most two. The remaining margin $\exp(-c(H(a)+H(b)))$ after counting
the sets suffices since $H(a)+H(b)\ge n/d^2$.

%% file: connectivity/tangent.tex
% !TeX root = ../main.tex
\section{An exact tangent for the coverage probability}\label{sec:tangent}

Here and through \sectionref{sec:redraw} we consider the band
$|r-L|\le1/10$. The spacing argument applies to both sides.
Otherwise we assume $s\le-1/q$ and work toward (ii). We will count colourings that have few legal
changes, even after accounting for the effect of changing a neighbour.
Here a Poisson approximation alone loses too much. We use the exact probability of
hitting every required label and an elementary comparison under
that event.

For $1\le k\le Q$ define $P_k(z)$ as the probability that $d$ draws
hit all of $k$ labels, each with probability $z/k$, with a blank
of probability $1-z$. Set $p_0=P_Q(1)$ and $a=e^{-r}$.

\begin{lemma}\label{lem:tangent}
Uniformly over $k$ and $0\le z\le1$,
\begin{equation}\label{eq:tangent}
 \log P_k(z)\le \log p_0+O((Q-k)a)
        + (1+\epsilon_k)d a(z-k/Q),\qquad
 \max_k|\epsilon_k|=o_d(1/\ell).
\end{equation}
The same upper bound applies to any distribution giving these
labels total mass $z$.
\end{lemma}

\begin{proof}
For fixed $k$ and $z$ the uniform allocation maximises coverage.
Condition on the number of draws hitting a given pair of labels
and on the other outcomes. Equalising the two probabilities can
only help. Among the maximisers choose one minimising the sum of
squared probabilities, which exists by compactness and continuity.
Any unequal pair could be averaged to reduce this sum.

We show that $\log P_k$ is concave. Write $a_j$ for the probability
of covering $k$ uniform labels in $j$ draws. This nondecreasing
sequence is log-concave, as the distribution function of the sum of
independent geometric waiting times for successive new labels.
Here are details. Starting with the sequence $\1_{\{j\ge0\}}$,
each convolution produces a sequence
$g_j=p\sum_{i\ge0}(1-p)^i f_{j-1-i}$ from a sequence $f$ vanishing
below its first positive index. Then
$g_{j+1}/g_j=1-p+p f_j/g_j$ is nonincreasing on the positive
support since every ratio $f_{j-1-i}/f_j$ is nondecreasing
there by log-concavity of $f$.

Let $B\sim\Bin(d-1,z)$, $U=\E a_B$ and $V=\E a_{B+1}$.
Then $P_k=(1-z)U+zV$ and $P'_k=d(V-U)$ by marking one draw.
The ratio $U/V$ is nondecreasing in $z$, since
$a_j/a_{j+1}$ is nondecreasing where defined and the law
of $B$ tilted by $a_{B+1}$ puts relatively more weight on higher
indices as $z$ grows. This last statement follows by taking the
ratio of its probabilities at two values of $z$.
Hence $P'_k/P_k=d(1-U/V)/(z+(1-z)U/V)$ is nonincreasing.

Write $B_j$ for the probability of hitting $j$ specified labels in
$d$ uniform draws from $Q$ labels. Write $U_j,V_j$ for the
probabilities with $Q-1$ labels and $d,d-1$ draws respectively.
In particular $B_0=U_0=V_0=1$. Put
$u=(1-1/Q)^d$, $D=d(1-1/Q)^{d-1}$ and $t=D/Q$.
At $z=k/Q$ the logarithmic derivative is $D V_{k-1}/B_k$.
Indeed on marking one draw, the others must miss the marked label
and cover the other $k-1$ required labels.

We bound this slope using only $d\ge Q\ge2$ and $t\le1/20$.
For $0\le j<Q$,
\[
 B_{j+1}=B_j-uU_j,\qquad B_{j+1}\le V_j\le U_j,\qquad B_j\le U_j .
\]
The identity subtracts the event of missing one more label.
After one draw at least $j$ required labels remain. Deleting an
unneeded label from the alphabet can only help hit them.

Induct on $j$ to bound $V_j/B_{j+1}$. For $j>0$ the preceding
ratio is at most $1+10t\le2$. Apply the tangent for $P_j$ at
$j/Q$ to the mass $j/(Q-1)$ to obtain
\[
 \log(U_j/B_j)\le D\,\frac{V_{j-1}}{B_j}
           \left(\frac j{Q-1}-\frac jQ\right)\le2t.
\]
For $j=0$ the left side is zero. Hence $B_j\ge(1-2t)U_j$ and
$B_{j+1}\ge(1-3t)U_j$, since $u\le t$. This proves
$V_j/B_{j+1}\le1+10t$ and also
\[
 u\le\log(B_j/B_{j+1})\le u(1+10t)
\]
by bounding the logarithm between $1-B_{j+1}/B_j$ and
$B_j/B_{j+1}-1$. Summing from $k$ to $Q-1$ costs at most
$(Q-k)u(1+10t)$, exactly zero for $k=Q$.

In the band $u/a$ and $D/(da)$ are both $1+O(\ell^2/d)$ by
expanding $\log(1-1/Q)$, and $t=O(\ell^3/d)$.
This proves \eqref{eq:tangent} with $\epsilon_k=O(\ell^3/d)$,
using the actual slope for either sign of $z-k/Q$.
Summing from $0$ gives $\log p_0=-M+O(\ell^4/d)$ for $M=q e^{-r}$.
\end{proof}

\lead{How one extra draw or one extra colour changes the test.}
Let $p(m,k)$ be the probability of covering all $k$ labels in
$m$ uniform draws. For $m\le d$ and $u=(1-1/Q)^d$,
\[
 p(m,Q)\le (1-u)p(m+1,Q).
\]
Indeed $p(m+1,Q)$ is the probability of covering $Q-1$ specified
labels in $m$ draws, by conditioning on the first draw. Conditioning on
absence of the remaining label can only increase this probability,
since we may resample each occurrence uniformly from the other labels.
By Bayes' rule the chance that the remaining label is absent given
coverage of the specified labels is at least $(1-1/Q)^m\ge u$
whenever the conditioning event has positive probability.

Now add one label. Its number $B$ of occurrences has law
$\Bin(d,1/q)$. Ignore the requirement to see it and iterate to get
\[
 p(d,Q+1)\le \E p(d-B,Q)\le (1-u/q)^d p(d,Q).
\]
Taking logarithms in these two comparisons gives
\begin{align*}
 s(d+1,q)-s(d,q)&\ge u-1/(2Q)>2/q,\\
 s(d,q+1)-s(d,q)&\le 1/q+d/(2(q^2-1))-du/q\le -c\ell^2/q.
\end{align*}
Here $q\sim d/\ell$ and $u\sim e^{-r}=\Theta(\ell^2/d)$ uniformly
in the band. In particular at most one integer palette in the band
has $|s|<1/q$. At fixed $q$ the first difference bound persists at
all smaller degrees down to $Q$ since $u$ only increases. Thus
each $q$ accounts for at most one exceptional degree. There are
$O(D/\log D)$ possible palettes for these bands up to degree $D$.

\lead{Signs in the band.}
For $r=L+x$ in this band the approximation above gives
\[
 s=\log q-r/2-qe^{-r}+O(\ell^4/d)
   =\tfrac\ell2(1-e^{-x})+O(\log\ell).
\]
Consecutive values of $r$ differ by $O(\ell^2/d)$, so the first
and last integer palettes in the band satisfy $s\ge0.04\ell$
and $s\le-0.04\ell$, respectively.

For $q=\ceil{d/L}$ we can evaluate the sign more precisely.
Here $r=L+O(\ell^2/d)$, whence
$q e^{-r}=\ell^2/(2L)+o(1)=\ell/2+\log\ell-(\log 2)/2+o(1)$
and $\log q-r/2=\ell/2-(\log 2)/2+o(1)$.
Thus $s=-\log\ell+o(1)$, as claimed in the introduction.

\subsection{A penalty for a changeable sole blocker}
In $d$ independent draws, give each required colour $i$ mass
$v_i$, of which $u_i$ is designated flexible. Set $H$ equal to
the number of absent required colours and $U$ to the number seen
exactly once with the occurrence flexible. Then
\begin{equation}\label{eq:unique}
 \E[\1_{\{H=0\}} e^{-U}]
 \le \pr(H=0)\exp\left(-(1-e^{-1})
                      \sum_i d u_i(1-v_i)^{d-1}\right).
\end{equation}
To prove this, integrate the flexible indications given the colour
counts. On positive counts each singleton has multiplier
$1-(1-e^{-1})u_i/v_i$. Insert these factors one colour at a time.
Just before inserting the factor for $i$, the law of its count
conditioned to be positive is a positive-truncated $\Bin(d,v_i)$
tilted by a nonincreasing weight. Indeed conditional on count $k$,
the other $d-k$ draws are independent draws avoiding $i$.
Hitting the other labels, with any already inserted singleton
penalties, is an increasing function of their counts, because
absence has weight zero. More draws can only increase its expectation.
The tilted probability of count one therefore is at least
$d v_i(1-v_i)^{d-1}$. Multiplying the bounds for the factors proves
\eqref{eq:unique}. If coverage has probability zero the inequality
is immediate.

%% file: connectivity/count.tex
% !TeX root = ../main.tex
\section{Legal moves that give a neighbour a choice}\label{sec:count}
Assume $|r-L|\le1/10$, $s\le-1/q$. Recall that $M=q e^{-r}$ and $A=\log q-r/2$.
Consider partial colourings simultaneously over the following data.
As in the argument of \JS\ for reaching a common target,
put $q_0=\ceil{3q/4}$. Take $j\in\{0,\ldots,q_0-1\}$,
a set $S$ of $tn$ vertices, and a proper colouring $\sigma$ on $S$
using a palette of size $p=q-j$, where
\[
 1-C_0/\ell\le t\le1-j/q_0,\qquad R=dt/p,\qquad M_t=p e^{-R}.
\]
Thus $p\asymp d/\ell$, $R\asymp\ell$. We have
\begin{equation}\label{eq:shrink}
 R\le r,\qquad
 M_t\ge M\exp(c\ell(1-t)),\qquad
 \log p-R/2\le A+\ell(1-t)
\end{equation}
for some absolute $c>0$. Indeed $j/q\le0.8(1-t)$ and
$r-R=r(1-t-j/q)/(1-j/q)$.

Here $C_0$ is the large fixed constant of \sectionref{sec:graphs}.
At each site test all $p-1$ labels except its present colour.
A set $Z\subseteq S$ of size at most $\rho_Z n$,
$\rho_Z=1/(d\ell^{10})$, may have extra forbidden colours
or sites declared immovable. Current colours are always allowed.
Let $F$ consist of the vertices that can legally change and
$f=|F|/(tn)$. Write
\begin{align*}
 H_z&=\#\{\text{tested colours absent from }N(z)\cap S\},\\
 U_z&=\#\{\text{tested colours with exactly one user in }N(z)\cap S,
                        \text{ who belongs to }F\}.
\end{align*}
At $z\notin Z$ each colour counted by $U_z$ can become available if its sole blocker
changes. We shall redraw only a small fraction of the neighbours,
so that the released colour has a good chance of staying available.

\begin{lemma}\label{lem:count}
Fix an arbitrarily large constant $B>1$ and $\eta_0=10^{-3}$.
There are constants $f_0>0$ and $a_0>0$ such that with high probability
the following hold for all the data above.
\begin{enumerate}[label=(\alph*)]
\item $f\ge\fr=1/(q\ell^2)$. If $f\le f_0$, then
\[
 \sum_{z\in S\setminus(F\cup Z)}\min(U_z,\ell)>B f\ell n .
\]
\item If $f\ge f_0$ and at least $\eta_0 n$ vertices have
$H_z\le\ell$, then $U_z\ge a_0\ell^2$ at all but
$\eta_0 n/10$ centres in $S$.
\end{enumerate}
\end{lemma}

\noindent In particular (a) does not assume that any prescribed fraction
of the vertices has a large list. That is the problematic input at
the finer threshold.

\subsection{Profile count and independent draws}
We detail the modifications to the calculation of \JS, Section~3.
Use a uniform pairing of the $nd$ stubs, that is, $d$ labelled
half-edges per vertex. Label the exterior by $0$ and vertices of $S$
by colour, membership in $F$, and membership in a proposed test
set $Y\subseteq S$. Let $x_u$ be a type frequency and $y_{uv}$
the fraction of directed stubs with source type $u$ and target $v$.
The table is symmetric with row sums $x_u$ and has zero entries
between types of the same positive colour. Put
$D=\KL{y}{x\otimes x}$, the relative entropy, using natural logarithms.
For these data the logarithm of the expected count divided by $n$
before testing is
\begin{equation}\label{eq:pair}
 \mathcal H(x)-dD/2+O(d^2\log(nd)/n).
\end{equation}
Here $\mathcal H(x)=-\sum x_u\log x_u$. Indeed for a fixed type
assignment the pairing count is
$\prod_u(ndx_u)!$ divided by
$\prod_{u<v}(ndy_{uv})!\prod_u 2^{ndy_{uu}/2}(ndy_{uu}/2)!$.
Use Stirling after dividing by the total pairing count and multiplying
by the number of assignments. The error also covers summing over
tables, $p,j$ and sizes and conditioning on simplicity as in
\sectionref{sec:graphs}. It is $o_d(1/q)$ and tends to zero with $n$ at fixed $d$.

Before conditioning on properness, two independent type draws
have probability at least $t^2/p$ of the same positive colour,
by Cauchy--Schwarz. Grouping these forbidden pairs in the relative
entropy gives $D\ge-\log(1-t^2/p)\ge t^2/p$.
We can discard $D>10\ell/d$ directly by \eqref{eq:pair}.
Otherwise
\[
 \sum_u x_u\norm{v_u-x}_1\le\sqrt{2D},
 \qquad v_{uv}=y_{uv}/x_u
\]
by Pinsker's inequality, ignoring zero rows.
Given the table, assign targets independently with law $v_u$
to the stubs in row $u$, conditional on the total histogram for
that row. The probability of the histogram at its mean costs only
another $O(d^2\log(nd)/n)$ in the rate, by Stirling.
Thus one may multiply the vertex test probabilities
\emph{before} imposing the histograms. This calculation up to
\eqref{eq:pair} and the independent draws only needs $p=O(d)$.
In particular it applies to the larger range of partial colourings
used for the poor-vertex estimate in \sectionref{sec:graphs}.

For part (a) suppose either $f<\fr$ or the truncated sum fails at
$\fr\le f\le f_0$. Start with $Y=S\setminus(F\cup Z)$.
In the second case only, remove the at most $Bfn$ vertices with
$U_z\ge\ell$. Then $H_z=0$ throughout $Y$, and in the second case
$\sum_{z\in Y}U_z\le Bf\ell n$. We enumerate the two bits for
$F,Y$ without testing the validity of $F$ or enumerating the extra
bans in $Z$. Put $u=1-t$ and $w=|Y|/n$. Then
$t-w\le (1+B)f+\rho_Z$ and $w\ge0.8$ for sufficiently small $f_0$.
The rate before local tests is at most
\begin{equation}\label{eq:before}
 t\left(\log q+\tfrac d2\log(1-1/q)\right)
 +O_B(\ell(u+f+\rho_Z))+o_d(1/q).
\end{equation}
Indeed $t\log p+(d/2)\log(1-t^2/p)$ is at most the leading
term plus $O(\ell u)$ by $p\le q$ and the mean value theorem.
The exterior, $F$ and $S\setminus Y$ cost at most the sum of
binary entropies at $u,tf,t-w$. Each binary entropy at $x$ is
at most $3\ell x+\log(1+d^{-3})$, by maximising the difference.

\subsection*{Estimating one source row}
For a type represented in $Y$, write $v_i$ for the target
probability of colour $i$, $u_i$ for its part in $F$ and $v_0$ for
the exterior mass. The own colour has probability zero. Put
$R_0=d/Q$ and $a=e^{-r}$, and call a tested label large in this row if
$d v_i>R_0+\tfrac12\log\ell$. Drop all $g$ large labels from
the coverage requirement when bounding $\pr(H_z=0)$.
There are $k=Q-j-g>0$ required labels left for large $d$,
since $g\le d/(R_0+\tfrac12\log\ell)$ and $j=O(q/\ell)$.
Their total mass is $1-v_0-\sum_{\rm large}v_i$.

Use Lemma~\ref{lem:tangent} at this mass. Each dropped large label
contributes at most
$a[O(1)-(1+\epsilon_k)(d v_i-R_0)]$ relative to the base log probability.
This is negative, and for large $d$ at most
$-c a(\log\ell/\ell)d v_i$ for an absolute $c>0$.
For all remaining labels $(1-v_i)^{d-1}\ge a/(2\sqrt\ell)$.
Thus applying \eqref{eq:unique} to the \emph{original} coverage
requirement, and only then bounding its probability, gives
\begin{align}
 \log\E[\1_{\{H_z=0\}}e^{-U_z}]
 \le\log p_0+a\left[(1+o_d(1))R_0 j
     -(1-o_d(1))d v_0-c'\frac{\log\ell}{\ell}d\sum_i u_i\right]
                                                      \label{eq:rowtest}
\end{align}
for a fixed $c'>0$. Without the factor $e^{-U_z}$ the same
bound holds with the last term omitted. All errors multiplying
nonnegative terms are uniform. In particular no additive error
is charged to an unchanged row.

\subsection*{Summing the rows}
We may restrict to tables satisfying the consequences of the
spectral bound \eqref{eq:graph}, for the cuts between $Y$ and
the exterior, and between $Y$ and $F$. These cuts are fixed by
the types and the stub table. Thus restricting the tables makes no
change to the independent calculation within a table.
Here $1-w=O_B(u+f+\rho_Z)$.
Summed over vertices of $Y$ and divided by $n$, the quantities
$d v_0$ and $d\sum_i u_i$ equal respectively
\[
 d w u+O_B(\sqrt d\, (u+f+\rho_Z)),\qquad
 d w t f+O_B(\sqrt d\, (u+f+\rho_Z)).
\]
Indeed centre the two set indicators before applying the operator
norm bound, so the error uses the \emph{complement} size of $Y$.
This also works for overlapping sets by counting directed incidences.

Since $w\ge0.8$, $j/Q\le0.81u$,
$a d\asymp\ell^2$ and $-\log p_0=O(\ell)$,
\eqref{eq:rowtest} adds at most
\begin{equation}\label{eq:bonus}
 t\log p_0-c_7\ell^2 u - c_8 f\ell\log\ell
     +O_B(\ell(f+\rho_Z))+o_d(1/q)
\end{equation}
to the rate, with $c_7,c_8>0$ fixed. In this calculation the
spectral errors are bounded by
$O_B(a\sqrt d(u+f+\rho_Z))$. Without testing $U_z$ omit the
term in $c_8$.

Combine \eqref{eq:before} and \eqref{eq:bonus}. The term
$-c_7\ell^2 u$ absorbs $O_B(\ell u)$, and $\ell\rho_Z=o_d(1/q)$.
If $f<\fr$, omit the singleton test and use
$\ell f<1/(q\ell)$. Otherwise testing $e^{-\sum_{z\in Y}U_z}$
costs at most $B f\ell$ in the rate by Markov's inequality.
Since $B$ is fixed before increasing $d$, the term
$-c_8 f\ell\log\ell$ absorbs this and $O_B(\ell f)$.
In either case the rate is at most
$ts+o_d(1/q)\le-1/(2q)$, proving (a).

\subsection{From a positive fraction to many choices}
Suppose $f\ge f_0$. Let $x(i)$ denote the mass of colour $i$
and call it heavy if $d x(i)>R+K$, with $K$ a large fixed constant.
First suppose the mass of heavy colours is at least $t f_0/2$.
Test $e^{-H_z}$ on a proposed set $Y$ of at least $\eta_0 n$
vertices with $H_z\le\ell$. At source type $u$ let $v_u(i)$ be the
target mass of colour $i$ and put $X_{ui}=d v_u(i)$. Then
\eqref{eq:miss-mgf} gives, with $c_1=1-e^{-1}$,
\[
 \log \E e^{-H_z}\le -c_1\sum_{i\ \mathrm{tested}}e^{-X_{ui}}+o_d(1).
\]
Indeed $(1-v)^d\ge e^{-dv}-O(1/d)$ uniformly on $[0,1]$
by expanding $\log(1-v)$ on $[0,1/2]$ and using the exponential
tail elsewhere. The total error is $O(p/d)=o_d(1)$.
In addition to $1+R-x$ in the tangent for $e^{R-x}$ we can
keep $(x-R-1)_+$. The sum of these extra terms evaluated at $dx(i)$
is at least
\[
 \frac{K-1}{R+K}\sum_{i\ \mathrm{heavy}}d x(i)
 \ \ge\ p(K-1)f_0/4
\]
for large $d$. The positive part is 1-Lipschitz, and the
combined bound $(1+R-x)_+$ costs at most $1+R$ per omitted colour.
Replacing $X_{ui}$ by $dx(i)$ in the tangent and averaging over
the selected vertices with denominator $n$ costs at most
$O(e^{-R}(d\sqrt D+\ell))=o_d(1)$ in the rate,
by the bound on the row distances. The sum over all labels
of $1+R-dx(i)$ is $p$. The rate is at most
\[
 \log(4p+1)+\ell-c_1\eta_0 M_t(1+(K-1)f_0/4)+o_d(1),
\]
strictly below $-\ell$ on choosing $K$ large enough. This excludes
the heavy case.

Otherwise the mass of $F$ in non-heavy colours is at least $t f_0/2$.
Use the same pairing table, marking a proposed set $Y$ of at
least $\eta_0 n/10$ failures. All but $o_d(n)$ vertices have source
rows $u$ with $\norm{v_u-x}_1\le d^{-1/4}$, by the row distance
bound. Fix such a row. Among non-heavy colours discard those with
$d v_u(i)>R+K+1$. There are at most $d^{3/4}$ such colours,
since each requires an increase exceeding $1/d$ over $x(i)$.
Their original mass is at most $d^{3/4}(R+K)/d=o_d(1)$.
Also discard the source colour. Thus the remaining tested colours
carry target mass at least $f_0/4$ in $F$ for large $d$.

At each tested vertex in this row independently take a Poisson
number of draws of mean $d$. Its colour counts are independent. For each retained $i$ the
probability of a single occurrence in $F$ and no other occurrence
is $d\,v_u(i,F)e^{-d v_u(i)}$, where $v_u(i,F)$ is its target mass
in $F$. Hence the expected number of such colours is at least
\[
 \tfrac14 f_0 d e^{-R-K-1}\ge 2a_0\ell^2
\]
for a suitable $a_0>0$, since $R\le r$ and $d e^{-r}\asymp\ell^2$.
The lower tail below $a_0\ell^2$ costs $\exp(-\Omega(\ell^2))$
by Chernoff, even after conditioning back to exactly $d$ draws,
which costs $O(\sqrt d)$. At least $\eta_0 n/20$ proposed failures
have such rows. Multiply their individual bounds for exactly $d$
draws, then impose each row's histogram once. The resulting decay
absorbs this conditioning, the $\exp(O(n\ell))$ assignments and
the cost of conditioning on simplicity.
This proves (b).
\hfill$\square$

%% file: connectivity/redraw.tex
% !TeX root = ../main.tex
\section{A sparse redraw}\label{sec:redraw}

We explain the deterministic use of Lemma~\ref{lem:count} before
choosing the probability law. Write $C_y$ for the current list
at $y\in S$ and $p_y=|C_y|$, treating immovable sites as singletons.
In addition to Lemma~\ref{lem:count}, assume the graph estimates of
\sectionref{sec:graphs}. Suppose that
\begin{equation}\label{eq:columns}
 m_i=\sum_{y\in F}\frac{\1_{\{i\in C_y\}}}{p_y}
                       \le 5n\ell/d\qquad\text{for every }i.
\end{equation}
At $z\in S$ take all its neighbours in $S$ except immovable sites
and endpoints of edges within the neighbourhood. Independently
at each retained site, with probability $1/\ell$ redraw uniformly
from its list, and otherwise keep its colour. Write $K_z$ for this
kernel. The sites form an independent set, hence their lists stay fixed.
Only the centre's list after this experiment will be tested.

\begin{lemma}\label{lem:boost}
Assume \eqref{eq:columns}. There is an absolute $c_3>0$ such that
the following implications hold. In $K_zY_z$, evaluate $Y_z$ using
the lists and changeable sites after the redraw.
\begin{align*}
 \fr\le f\le f_0 &\implies
       n^{-1}\sum_{z\in S}K_z\1_{\{z\in F\}}>2f,\\
 f>f_0,\ \#\{z\in S:p_z<c_3\ell\}>2\eta_0 n &\implies
       n^{-1}\sum_{z\in S}K_z\1_{\{p_z<c_3\ell\}}
                   \le\eta_0/5+\rho_Z+o_d(1).
\end{align*}
Consequently, under the two inequalities
\begin{equation}\label{eq:local}
 \left|\frac1n\sum_{z\in S}(I-K_z)Y_z\right|
       \le \fr/10,\quad
 Y_z=\1_{\{z\in F\}}\quad\text{and}\quad Y_z=\1_{\{p_z<c_3\ell\}},
\end{equation}
at most $2\eta_0 n$ sites in $S$ have $p_z<c_3\ell$.
\end{lemma}

\begin{proof}
Put $b_{yi}=\1_{\{y\in F,\ i\in C_y\}}/p_y$, extending by zero off
$S$, and $L_{zi}=\sum_{y\sim z} b_{yi}$. We first show that for a
large absolute constant $K_1$,
\begin{equation}\label{eq:loads}
 \#\{(z,i):L_{zi}>K_1\ell\}\le C_4 f n .
\end{equation}
Fix a colour $i$, and let $A$ be the set of these $s$ centres.
If $s>m_i$, put $k=\ceil{m_i}\le s$ and let $B'$ consist of the
$k$ vertices with most neighbours in $A$. Since $b_{yi}\in[0,1]$
and $\sum_y b_{yi}=m_i$,
\[
 K_1\ell s < \sum_{z\in A}L_{zi}\le \1_A^\top A_G\1_{B'}.
\]
For $s\le n/(2d^2)$, apply \eqref{eq:set} with $j=6$ on
$A\cup B'$ to bound this by $24s$. Otherwise
$H(k)\le H(s)\le O(\ell s)$ and $dk/n\le 5\ell+d/n$
by \eqref{eq:columns}. Thus \eqref{eq:cut} bounds the same quantity
by $O(\ell s)$. For sufficiently large absolute $K_1$ this is
impossible. Hence $s\le m_i$, and summing $\sum_i m_i=ftn$
proves \eqref{eq:loads} with $C_4=1$.

Let $V_z$ count the colours of $U_z$ with $L_{zi}\le K_1\ell$
and with the sole blocker retained. At any $z\notin Z$ each such
colour becomes available with probability at least $c_4/\ell$
for $c_4=e^{-2K_1}/2$. Indeed, its sole blocker changes with
probability at least $1/(2\ell)$ and other neighbours avoid it with
probability at least
$\prod_y(1-b_{yi}/\ell)\ge e^{-2K_1}$, with the product over the
other retained neighbours. An unretained neighbour cannot acquire
a new colour. Let $V'_z$ count the released colours among these $V_z$ labels.
The draws are independent, so \eqref{eq:miss-mgf} with
$\lambda\to\infty$ and with $\lambda=\log 2$ yields
\begin{equation}\label{eq:released}
 \pr(V'_z>0)\ge c_5\min(V_z/\ell,1),\qquad
 \pr(V'_z<c_4 V_z/(2\ell))\le \exp(-c_4 V_z/(8\ell)).
\end{equation}
For the first inequality use $1-e^{-c_4 V_z/\ell}$ as a lower
bound and take $c_5=1-e^{-c_4}$. All tested colours differ from the
unchanged centre colour.

Choose $B>4/c_5$ in Lemma~\ref{lem:count}, which fixes $f_0,a_0$.
No constant in \eqref{eq:loads} depends on $B$.
The total loss from $U_z$ to $V_z$ is $O(fn)$ by \eqref{eq:loads}
and the triangle estimate of \sectionref{sec:graphs}.
Indeed immovable sites are outside $F$, and at most two endpoints
are lost at any of at most $n/(d\ell^{12})$ exceptional centres.
If $f\le f_0$, the first inequality of \eqref{eq:released} and
Lemma~\ref{lem:count}(a) give
\[
 \sum_{z\in S}K_z\1_{\{z\in F\}}
 \ge c_5(B-O(1/\ell))fn>2fn .
\]
The initial sum is $ftn$, so \eqref{eq:local} excludes this case.

For $f>f_0$ proceed as follows. Take $c_3=\min(1/2,c_4a_0/4)$.
If more than $2\eta_0 n$ sites have $p_z<c_3\ell$, then at least
$\eta_0 n$ have $H_z\le\ell$ by excluding $Z$.
By Lemma~\ref{lem:count}(b), outside $\eta_0 n/10$ exceptions
we have $U_z\ge a_0\ell^2$. Since the total loss is $O(n)$, all but
$\eta_0 n/5$ have $V_z\ge a_0\ell^2/2$. Away from $Z$ at those sites
the conditional probability of $p_z<c_3\ell$ is $o_d(1)$ by
\eqref{eq:released}. Charging all exceptions, including $Z$, one
each gives the second implication. This contradicts the second test
of \eqref{eq:local} when more than $2\eta_0n$ sites are short.
\end{proof}

\lead{A point about conditioning.}
The sole blocker may be identified using the original colours.
We have used this information only to bound the transition probability
from the present state. Neither test in \eqref{eq:local} selects a
site according to that information. This distinction permits the
application to a weighted law that need not be stationary.

%% file: connectivity/paths.tex
% !TeX root = ../main.tex
\section{Connectivity after sparse prescriptions}\label{sec:paths}
We prove Proposition~\ref{prop:seq}(a). The first part of the
proof adapts the batch argument of \JS, Sections 3--4. Use $q_1=\ceil{0.74q}$ target classes,
keeping $q_0=\ceil{3q/4}$ as the comparison parameter for the counts.
Call the colours used by neighbours in $W$ the personal bans.
For $Z_0=N(W)\cap U$ we have $|Z_0|\le d|W|\le n/(2\ell^{10})$.
Use the target of \sectionref{sec:graphs} on $U\setminus Z_0$,
leaving at least $0.02q$ fresh colours within the first $q_1$ names.
Give $Z_0$ a target from those colours. Indeed every induced subgraph
of $Z_0$ has average degree at most $d/(2\ell^{10})+C\sqrt d=o_d(q)$
by \eqref{eq:graph}. Deleting minimum-degree vertices and assigning
in reverse order works since there are fewer than $h$ personal bans.

Extend the target to $W$ by the prescribed colours and call the
result $\tau$. Start from any proper $q$-colouring $\sigma$ agreeing
with the prescription. We construct a path from $\sigma$ to $\tau$
in $R_q(G)$ without changing any colour on $W$. Write $\omega$
for the current colouring, initially $\sigma$. The target $\tau$
stays fixed.

Order the $q_1$ classes $\{v\in U:\tau(v)=b\}$ by decreasing size,
allowing empty classes. Once we have given all vertices of a class
their colour in $\tau$, we leave those vertices unchanged and keep
that colour off the remaining active vertices. After the first $j$
classes, the remaining set $S$ has size $tn$ with
$t\le 1-j/q_1\le 1-j/q_0$, and the remaining palette has size $p=q-j$.
For the next colour $b$, we must first recolour the vertices of $S$
until none has colour $b$ in $\omega$. Vertices of $W$ with colour $b$
keep it throughout.

\subsection{A batch argument after a sufficient decrease in size}
Apply this argument when $r\le L-1/10$, and in the band when
$t\le1-C_0/\ell$. In these cases use the common poor-vertex
estimate of \sectionref{sec:graphs}.

\lead{First two rounds.}
In each round simultaneously delete all vertices with at least
$h+5$ alternatives absent among their remaining neighbours, ignoring
personal bans when counting. Choose $\alpha_0<\delta/4$. Since
$M=qe^{-r}\ge0.4\ell$ throughout \eqref{eq:threshold},
$h+5\le2\delta M$ for large $d$. Every survivor was therefore
poor at the start of its round. If the initial size exceeds
$(1-\xi)n$, the first round leaves at most $(1-2\xi)n$ sites.
Once the size is at most $(1-\xi)n$ the next round leaves at most
$d^{-\alpha}n$. Decreasing the set preserves the upper bounds on
$t$ used in the estimate. Give each deleted vertex four alternatives
excluding $b$ and all personal bans.

\lead{Subsequent rounds.}
The remainder has size at most $d^{-\alpha}n\le n/\ell^{10}$.
From a current set $S$ delete all vertices of
remaining degree at most $p/2$. Each survivor contributes more
than $p/4$ in absolute value to
$(A_G-(d/n)\1\1^\top)\1_S$ at its coordinate, since $d|S|/n\le p/4$.
By \eqref{eq:graph} at most $16 C^2 d|S|/p^2$ survive.
The surviving fraction is $O(\ell^2/d)$, so after ten rounds
at most $d^{-9}n$ remain.
Delete these serially, always at degree at most three.

In these later rounds, including the serial deletions, at least
$p/2-h-2$ choices avoid the remaining neighbours, the old colour,
$b$ and the fewer than $h$ permanent bans. Select four choices
each occurring at most $C\ell$ times on neighbours in the original
active colouring. This is possible for large absolute $C$, since
the counts sum to at most $d$ and $p\ge d/(4\ell)$.

\lead{Realising the changes.}
Draw an arrow to each neighbour whose original colour is a candidate.
Every arrow points to an earlier deletion. Start with a batch of
$\min\{\floor{d^{-6}n},|I_b|\}$ users from
$I_b=\{z\in S:\omega_z=b\}$ and repeatedly add every site reached
by an arrow. Count the whole serial set and its outgoing arrows first.
Then count the ten degree rounds and finally the two early rounds.
The closure size is at most
\[
 (d^{-6}+d^{-9})n(1+4C\ell)^{11}(1+d)^2\le d^{-3}n .
\]
Give this set a proper colouring from its four candidates by
$3$-degeneracy. Perform the changes in deletion order. Every old
blocker has already moved and the new colours do not conflict.
No candidate is $b$, so each nonempty batch strictly decreases
the number of users of $b$. Recompute after each batch. Once $b$
is absent from $S$, give $b$ to the vertices $v\in S$ with
$\tau(v)=b$, one at a time. They form an independent set and none
has a neighbour of colour $b$ in $W$, since $\tau$ is proper.

\subsection{When removing even one colour could be expensive}
In the band, when $t>1-C_0/\ell$, do not add any temporary
ban on the use of $b$.
Use the uniform law on the component of the present state under
single-site changes on $S$. We claim that this component contains
a state such that, for a fixed $c_9>0$, the set $D$ of sites with
current legal list size below $c_9\ell$ satisfies
\begin{equation}\label{eq:target}
 |D|\le n/\ell^{16},\qquad |D\cap I_b|\le n/(d\ell^4),
 \qquad I_b=\{z\in S:\omega_z=b\}.
\end{equation}
Only a single specified $b$ needs to pass the test.

For this search and the following grid estimates, put back the
vertices $W_j$ of $W$ whose colours are among the $q-j$ remaining ones.
They are immovable, with singleton lists. Their edges express exactly
the personal bans on $S$. Other prescribed sites and previously settled
classes use colours outside this palette. Write $\widetilde S=S\cup W_j$.
The slack between $q_1$ and $q_0$ pays for including these sites.
Indeed $q_1/q_0\le1-\gamma\le1-|W|/n$, so
\[
 |\widetilde S|\le (1-j/q_1)(n-|W|)+|W|\le n(1-j/q_0).
\]
Thus Lemma~\ref{lem:count} applies on $\widetilde S$ with $Z=W_j$
and $|Z|\le\gamma n\le\rho_Z n$. Through the end of
\sectionref{sec:grid}, write $S$ for this enlarged set. All tests of
\eqref{eq:target} may include the immovable sites because
$\gamma=o_d(1/(d\ell^4))$. The conditional space is unchanged.

Under the uniform law on the component, fixing all colours off
an independent set leaves the product of the uniform one-site laws.
Every legal filling is reachable by changing these sites one at a
time. We use this fact to find a state satisfying \eqref{eq:columns}
and \eqref{eq:local}.

Fix a mask of neighbours for each centre and write $P_z$ for
conditional averaging on the retained sites. For either test put
$R_z=(I-P_z)Y_z$ and $T=n^{-1}\sum_z R_z$. Since $P_zR_z=0$,
\[
 \E T^2=\frac1n\sum_z\E[R_z(T-P_zT)]=O(d^3/n).
\]
Indeed $|R_z|\le1$ and each residual depends only on colours within
distance two of its centre. Changing neighbours of $z$ can therefore
affect only the $O(d^3)$ residuals within distance three.
Averaging over masks and using convexity gives the same bound
for the residuals of $K_z$.
For \eqref{eq:columns} use the single-site experiments at $y$ on
$\1_{\{\omega_y=i\}}$, with mean $\1_{\{i\in C_y\}}/p_y$ on the
fibre. Here only centres within distance one are affected,
giving second moment $O(d/n)$.
The number of users is at most $4n\ell/d$ by \sectionref{sec:graphs}.
Chebyshev's inequality with tolerances $\fr/10$ and $\ell/d$,
respectively, gives total failure probability
\[
 O\left(\frac{d^3}{n\fr^2}+\frac{p d^3}{n\ell^2}\right)=o_d(1).
\]
Thus except with probability $o_d(1)$ Lemma~\ref{lem:boost}
gives at most $n/500$ lists shorter than some fixed multiple of $\ell$.

\subsection{Improving that estimate on the active graph}\label{sec:grid}
We give the details needed to use Stages~2 and~3 of the proof of
\JS, Proposition~7.1, on $S$.
Here $d/p=r+O_{C_0}(1)$ and $p\exp(-d/p)\asymp_{C_0}\ell$.
All empirical averages have denominator $n$. A test of uniform
redraws on independent neighbours in $S$ has residual average
of second moment $O(d^3/n)$ by the component argument above.
Selecting neighbours by list length is valid here. After removing
triangle endpoints the candidate neighbours are independent, so
all their lists are fixed by their exterior. Thus
$O(1+\log\ell)$ scalar tests can use tolerance $\ell^{-20}$.
The following changes ensure uniformity in $S$ and the bans.

\begin{enumerate}[label=(\alph*)]
\item Include the immovable vertices $Z=W_j$ in the set $T$ of short
lists. Skip them as centres and hold them fixed as neighbours.
Their neighbours remain eligible for the grid, since the edges to
$W_j$ already express all bans. The fraction $|Z|/n$ is negligible
at all grid scales. The initial fraction
$|T|/n$ is at most $1/200$. Use $p$ in place of $q$.
For fixed proposed $S,T$, assignments on $S$ and $Z\subseteq T$,
reveal edges touching $S\setminus T$. This determines the lists
there, since edges encode every restriction there.
For a tested centre in $T\setminus Z$, the internal independent-edge
indicators for each label involve only edges to $T$.
The external degree is bounded by the degree into the full complement
of $T$, so the same spectral exceptional-set estimate applies.
The count of proposed data is at most $\exp((1+o_d(1))n\ell)$
up to polynomial factors. There is no union over arbitrary personal
lists. Thus the exposure and truncation calculation of \JS,
Section~7, gives their grid bound with the same parameters
$t_0=1/200,t_1=1/100,P=2$. Only a constant lower bound on
$p e^{-d/p}/\ell$ is used there.
\item Let $m$ be the initial short-list threshold, so
$T=Z\cup\{y:p_y<m\}$. For dyadic $a$ down to the first value
below $\ell^{-13}$ write $u_a=c a^{1/50}\ell\le m$,
with $c>0$ sufficiently small. At each $z\in S\setminus Z$
redraw its neighbours outside $T$, omitting triangle endpoints,
and write $b_z$ for the conditional mean of $p_z$ after this redraw.
Test $\1_{\{p_z<u_a,\ b_z\ge2u_a\}}$ at \emph{every} such centre.
Membership of the centre in $T$ can change on the fibre, but
$b_z$ is fixed there. The conditional mean of the test is at most
$e^{-\Omega(u_a)}$ by the coupon lower tail. Every remaining short
centre outside $Z$ lies in $T\setminus Z$ and has $b_z<2u_a$.
By (a) there are at most $an$ of these. Thus, outside probability
$o_d(1)$, the fraction of lists shorter than $u_a$ is at most
\[
 a+|Z|/n+\ell^{-20}+e^{-\Omega(u_a)}\le2a
\]
even at the last grid point.
It follows that the reciprocal lengths on $S$ sum to $O(n/\ell)$
and at most $2n/\ell^{13}$ are singletons.
Apply the final step of \JS, Section~7 with the reciprocals
extended by zero off $S$ and the indicator of singletons augmented
by $Z$. At all but $O(\ell^4 n/d)$ centres, the sum over neighbours
of those reciprocals is $O(d/\ell)$ and at most $d/\ell^2$
neighbours are singletons or in $Z$. Thus the conditional expected
list size after redrawing all eligible neighbours is at least
$c'\ell$ by Jensen, since $p-d/\ell^2-O(1)$ labels remain before
the random draws. The coupon lower tail and empirical test give
the first bound in \eqref{eq:target} for a sufficiently small
constant threshold.
\end{enumerate}

For the second bound in \eqref{eq:target}, redraw only neighbours
of length at least that threshold, again omitting triangle endpoints and $Z$.
Outside $O(n/(d\ell^{12}))$ centres, at most $d/\ell^2$
neighbours are short or in $Z$, by applying the centred adjacency
bound to their indicator. Jensen again gives expected length at
least $c''\ell$ at all these centres outside $Z$.
Test the indicator that the centre has colour $b$, the prediction
is at least $c''\ell$, and the actual length is below
$c''\ell/2$. The predicted mean of this indicator summed over
centres is at most $|I_b|d^{-c'''}$ for some fixed $c'''>0$
by the coupon lower tail. Use $|I_b|\le4n\ell/d$.
The residual tolerance $1/(d\ell^5)$ costs failure probability
$O(d^5\ell^{10}/n)=o_d(1)$. Absorb $|Z|$ and the exceptional
centres and decrease $c_9$ to obtain both assertions in
\eqref{eq:target} in one state. All these tests were for a fixed
component and a fixed $b$. The graph estimates used for them were
simultaneous, so existence in every component follows without any
union over components.

\subsection{Clearing all users at once}
Return to the free set $S$, reinstating the personal bans.
Restrict $D,I_b$ to $S$. List sizes on $S$ are unchanged.
In a state satisfying \eqref{eq:target}, temporarily order the sites
by deletion, without changing the colouring. Give each site
$k=\floor{c_9\ell/4}$ candidate colours, avoiding $b$, its present
colour and all personal bans. First delete $S\setminus D$,
giving each of its vertices $k$ currently legal choices.
Then delete simultaneously all vertices in $D$ with degree at
most $p/2$ in $D$. Denote the remainder by $D'$. As in the batch argument above, the centred adjacency bound gives
\[
 |D'|\le O(d/p^2)|D|=O(n/(d\ell^{14})).
\]
Delete $D'$ serially in minimum-degree order. Each such degree
is below $p/2$ since every subset of $D$ has average degree
at most $d/\ell^{16}+O(\sqrt d)$. In both stages within $D$
take candidates absent at the neighbours still present at the start
of the corresponding deletion, and with at most $C\ell$ blockers
each in the original state. There are at least $p/2-h-2$ choices
before this last constraint, and the counts of blockers sum to
at most $d$.

Draw arrows to the original blockers of all the candidates.
Arrows go strictly backwards. Sites outside $D$ have no outgoing
arrows, and a site in $D$ has at most $O(\ell^2)$ of them.
Take the closure of \emph{all} of $I_b$ under these arrows.
The number of sites of the closure outside $I_b$ is at most
\[
 O(\ell^2)|I_b\cap D|+(1+O(\ell^2))^2|D'|
                  =O(n/(d\ell^2)).
\]
Indeed count all of $D'$ from the start. From there the only further
layers are $D\setminus D'$ and $S\setminus D$.
Every edge in the closure touches the added set, since $I_b$ is
independent. The incident-edge estimate of \sectionref{sec:graphs}
gives an orientation of outdegree $o_d(\ell)$ on those edges.
Thus every induced subgraph of the closure has average degree
$o_d(\ell)$ and the closure can be properly coloured from the $k$
candidates per vertex. Make the changes in deletion order. Every
old blocker has already moved and every new colour is compatible.
After reaching the selected state, this clears $b$ from $S$ in one pass. We can now give $b$ to each $v\in S$ with $\tau(v)=b$ in turn.
Iteration proves connectivity under every allowed prescription.

%% file: mixing/forms.tex
% !TeX root = ../main.tex
\section{A weighted square estimate}\label{sec:forms}

Let $C_v=C_v(\sigma)$ be the current legal list, $a_v=|C_v|$.
Write $\sigma_v^i$ for the configuration after assigning $i$ at $v$.
Define $g_{v,i}=f(\sigma_v^i)-f(\sigma)$ for $i\in C_v$ and set it
to zero otherwise. With free sites understood throughout,
\[
 A_vf=-s_v\sum_i g_{v,i},\qquad
 \cE=\tfrac12\mu\sum_{v,i}s_v g_{v,i}^2 .
\]
Expand $B_w$ from \eqref{eq:B} according to whether two changes
occur at the same site, conflict, or can be made in either order.
Following \JS, Section~5, put
\begin{align}
 S&=\tfrac12\mu\sum_{v,i} a_v s_v^2 g_{v,i}^2,\qquad
 J=\mu\sum_{v}\sum_{u\sim v}\sum_i s_v s_u g_{v,i}g_{u,i},\label{eq:SJ}\\
 H_w&=\tfrac14\mu\sum_{x\ne y}w_{xy}
               \sum_{\square(x,y)}s_xs_y\Delta^2,\qquad H=H_{\rm all} .
 \label{eq:H}
\end{align}
An ordered square at $\sigma$ consists of a nontrivial change
$x\to i$ and a nontrivial change $y\to j$ possible in either order.
Then $\Delta=g_{x,i}(\sigma_y^j)-g_{x,i}(\sigma)$ equals the
corresponding difference for $y$. The sum in $J$ is over ordered edges.
Use subscript $R$ for weights one within ambient distance $R$ and
zero elsewhere, and subscript $\mathrm{all}$ for all pairs.

\subsection{The diagonal, edges and squares}
The diagonal in $B_w$ is $S$ by conditional variance. The two
separately legal changes that cannot be made together are precisely
changes at adjacent vertices to the same new colour. These give
$J$. On a square the four configurations have equal mass. If both
rates are constant along the parallel changes, summing the four
ordered cross products gives $s_xs_y\Delta^2$, by taking a difference
along each axis. Thus $B_w=S+J+H_w$ for constant rates per choice.
For the rates \eqref{eq:rates} the identity still holds pair by
pair off the diagonal at distance greater than one.

\subsection{The environment of a directed change}
Use \eqref{eq:rates}. A directed move
$\zeta=(x,u,i)$ changes the colour at $x$ from $u$ to $i\ne u$.
Its environment $\tau$ is the colouring off $x$, legal at both ends.
Write $\mu_\zeta$ for the uniform law on these environments when
nonempty. For functions of the move including its environment, put
\[
 [Z]=\tfrac12\mu\sum_{x\in U}\sum_{i\in C_x\setminus\{\sigma_x\}}
 Z_{(x,\sigma_x,i)}(\sigma_{-x}),\qquad F=\sqrt{s_x}\,g_{x,i}.
\]
In particular $[F^2]=\cE$ and $[a_xs_x F^2]=S$. The brackets need not have mass one. Inside an environment the list $\widehat C_y$ of $y\ne x$ must avoid both $u,i$ if
$y\sim x$. Put $p_y=|\widehat C_y|$ and $p_x=a_x$. Rates are
evaluated at the source, so $p_y\le a_y\le p_y+1$. For $Y\subseteq U$
define
\[
 \cD_{\zeta,Y}(F)=\tfrac12\mu_\zeta
   \sum_{y\in Y\setminus\{x\}}\sum_{j\in\widehat C_y}s_y
                 (F(\tau_y^j)-F(\tau))^2.
\]
Use $\cD_{\zeta,w}$ when each term at $y$ is weighted by $w_{xy}$
and $\cD_\zeta$ for all free vertices. Within brackets a scalar
indexed by $\zeta$ is constant over its environments.

\begin{lemma}\label{lem:square}
For weights as in \sectionref{sec:criterion}, sufficiently large absolute $\kappa$ and sufficiently
large $d$,
\[
 B_w\ge S/2+J+H_w/8,\qquad [\cD_{\zeta,w}(F)]\le C(S+H_w).
\]
Both bounds hold also with all weights equal to one, giving $\norm{Af}_\mu^2$
on the left in the first.
\end{lemma}
\begin{proof}
We spell out the localisation of the rate argument of \JS, Section 5.
Write $\chi_x$ for the indicator that the second change in a square
alters $s_x$, and put
\[
 D_*=\mu\sum_{x\ne y}\sum_{\square(x,y)}
                s_x^3 s_y\chi_x g_{x,i}^2 .
\]
This sum is supported on adjacent pairs, where $w_{xy}=1$.
The square calculation gives
\[
 B_w\ge S+J+H_w/4-CD_*,
 \qquad [\cD_{\zeta,w}(F)]\le C(H_w+D_*).
\]
Indeed if the two parallel increments are $d_0,d_1$ in the first
direction and $e_0,e_1$ in the second, the sum of the four products is
$(u_1d_1-u_0d_0)(v_1e_1-v_0e_0)$ for the corresponding rates
$u_0,u_1,v_0,v_1$. Expand using $d_1-d_0=e_1-e_0=\Delta$.
The rate difference $|u_1-u_0|$ is at most $u_1u_0\chi_x$ because
the list length changes by at most one. The same holds in the other
direction. Young's inequality and averaging the initial corner
give the first bound, since parallel rate ratios are at most two.
The second uses $|\sqrt{u_1}-\sqrt{u_0}|\le C u_0^{3/2}\chi_x$.

We bound $D_*$ using only $S$ and the adjacent squares $H_1$.
This is necessary since the other weights may vanish. Reverse the
second move in squares where $a_x$ increases. The old squared
increment is bounded by twice the new square plus $2\Delta^2$.
A decrease uses a previously available colour and, for the rate
to change, starts with $a_x>\kappa\ell$. Thus
\[
 D_*\le \frac{C H_1}{(\kappa\ell)^2}
 +C\left[F^2 s_x^2\sum_{j\in C_x}\sum_{y\sim x}
                     s_y\1_{\{j\in\widehat C_y\}}\right].
\]
Condition on $\zeta$ and all colours except at the free neighbours
of $x$, holding fixed also the two endpoints of any edge among them.
The remaining $Y$ have a product law $\nu$ on the lists
$\widehat C_y$, with $s_y$ fixed. Write
\[
 t_j=\sum_{y\in Y}s_y\1_{\{j\in\widehat C_y\}},\qquad
 Z=\sum_{j:t_j>10\ell}t_j\1_{\{j\in C_x\}} .
\]
For any set $I$ of colours, $\nu(I\subseteq C_x)\le
\exp(-\sum_{j\in I}t_j)$ by independence and $s_y\le1/p_y$.
Permanent bans can only remove colours from $C_x$ in this test.
Expanding the exponential as a product gives
$\log \nu[e^{Z/2}]\le qd^{-5}\le2d^{-4}$. The small $t_j$ cost $O(S/\kappa)$ since
$10\ell a_xs_x^2\le(10/\kappa)a_xs_x$. Each omitted site adds
at most $s_x^2 p_y s_y\le a_xs_x/(\kappa\ell)$ inside the
coefficient of $F^2$. For $Z$, use
\[
 \nu[F^2 Z/2]\le\Ent_\nu(F^2)+2d^{-4}\nu[F^2]
 \le C\kappa\ell\sum_{y\in Y}\cD_{\nu,y}(F)+2d^{-4}\nu[F^2].
\]
The first step is Jensen under density proportional to $F^2$.
The second is the product entropy bound in \JS, Section 5. Its
one-coordinate coefficient is $2(\log p_y+2)/(p_ys_y)$ for
$p_y\ge2$, bounded by $C\kappa\ell$, and $\cD_{\nu,y}$ is the
one-site form with rate $s_y$ per entry. Divide by $(\kappa\ell)^2$,
use $a_xs_x\ge1/(\kappa\ell)$ and average. Only neighbouring
derivatives were taken, so
\[
 D_*\le C S/\kappa+C(H_1+D_*)/(\kappa\ell).
\]
Absorbing the last error and using $H_1\le H_w$ proves the lemma.
\end{proof}

For the remainder fix $\cE=1$ and $\norm{Af}_\mu^2\le\delta_* n$ as in
Proposition~\ref{prop:seq}(c). Since $S\le1$ and
$|J|\le 2d/(\kappa\ell)$ by the adjacency norm, Lemma~\ref{lem:square}
implies
\begin{equation}\label{eq:sub}
 H=O(\delta_* n+d),\qquad [\cD_\zeta(F)]=O(\delta_* n+d),\qquad [F^2]=1.
\end{equation}
We use this bound on the full sum $H$ only for estimates averaged
over the graph. The test at the selected site will need $H_w$.

%% file: mixing/empirical.tex
% !TeX root = ../main.tex
\section{Transferring empirical estimates}\label{sec:emp}
A redraw preserves the uniform conditional law. Our estimates
must also hold when a move and its environment are sampled with
probability $[F^2\,\cdot\,]$. The squared increment $F^2$ can give
a rare colouring a large weight. We bound the effect of this change
of measure by the single-site energies in \eqref{eq:sub}.

Call $M=q e^{-d/q}\le K_0\ell$ the \emph{window}. Above it we
still assume $q\le2d$. Choose $K_0$ sufficiently large after
$\eps,\kappa$, in particular
$K_0\ge\max(100\kappa,2\kappa/\theta_*)$.
Here $\theta_*$ is the smaller of the two constants obtained in
\sectionref{sec:flow}, one from the fixed-slack argument of \JS,
Proposition~7.1, and the other from the sparse redraw in the band.
For the list threshold $m$ and the number $j_*$ of levels in
\sectionref{sec:sweep} take
\[
 (m,j_*)=\begin{cases}
 (0.30\ell,5)&\text{in the window},\\
 (\kappa\ell,1)&\text{above it}.
 \end{cases}
\]

\begin{lemma}\label{lem:emp}
Assume \eqref{eq:sub}. Except with probability $o_d(1)$ under
$[F^2\,\cdot\,]$,
at most $2n/\ell^{10}$ free vertices have $p_v<m$. In the window
also, with the constants $\epsilon_0,c_1,C_1>0$ as in \JS, Lemma 8.2, allowing smaller $\epsilon_0,c_1$ and larger $C_1$,
\begin{equation}\label{eq:bulk}
 \begin{split}
 |\{v\in U:\sigma_v=i,\ a_v\le 2\epsilon_0\ell\}|
                &\le 2n/(d\ell^4)\quad(i\in[q]),\\
 |\{v\in U:a_v\le C_1\ell\}|&\ge c_1 n/2 .
 \end{split}
\end{equation}
The last two counts use the source of the directed move.
\end{lemma}

We need the same short-list count for an ordinary colouring, with
at most one extra ban at each of up to $d$ additional free sites.
Write $D'$ for this event including the prescriptions, assume it
nonempty, and put $\mu'=\pi(\cdot\mid D')$. Counting all permanent
bans in the list lengths, we will also show
\begin{equation}\label{eq:ordinary}
 \mu'\big(|\{v\in U:a_v<m\}|>2n/\ell^{10}\big)=o_d(1).
\end{equation}

\subsection{One probability space at a time}
Keep the entire graph. Give every prescribed vertex its fixed colour
and a singleton list. For a directed move also give the mark $x$
its source colour and a singleton list, and forbid the target colour
at its free neighbours. The other lists are exactly the legal lists
in the environment. For the ordinary estimate use the actual extra
bans in $D'$. Denote the resulting lists by $C_y$ and their sizes by
$p_y$ throughout this section and the next. At most
$\gamma n+2d+1\le\rho_Z n$ sites are immovable or have an extra ban,
where $\rho_Z=1/(d\ell^{10})$.
A neighbour of a prescribed vertex only sees its colour as usual.
Restoring the original $p_x$ at a mark can only increase its length.

For a move work conditionally on $\zeta$, and then sum over moves
with the bracket weights. For the ordinary estimate use $\mu'$ and
$F=1$. In either case denote the resulting integral by brackets.
Although the unweighted brackets may have total mass larger than
one, in both applications
\[
 [F^2]=1,\qquad D/n=O_\kappa(\delta_*),\quad
 D=[\cD_\zeta(F)]\ \text{for moves},\qquad D=0\ \text{otherwise}.
\]
This follows from \eqref{eq:sub} and $d/n=o_d(\delta_*)$.
Only the unweighted conditional laws are used for resampling.

\subsection{A conditional resampling inequality}
Let $P_j$ be conditional expectations on a finite probability space
and $\mathcal A$ a fixed weighted average over $j$. For scalar or
Euclidean vector tests $R_j$ with $P_jR_j=0$ and $\|R_j\|\le2$, put
$T=\mathcal A R_j$. Suppose a nonnegative $H$ satisfies
\[
 \|T\|\le H,\qquad
 \mathcal A(\|R_j\|+P_j\|R_j\|)\le C H .
\]
If $\|T-T'\|+|H-H'|\le e$ on every fibre of every $P_j$,
then for every real $G$, with $0/0=0$,
\begin{equation}\label{eq:relative}
 \E[G^2\|T\|^2/H]\le
 C'\left(e\E G^2+\mathcal A\E(G-P_jG)^2\right).
\end{equation}
Here $C'$ depends only on $C$.

\begin{proof}
Write $X$ for the left side and $L=T/H$. Where $H=0$ the averaged
bound forces both $R_j$ and its conditional copy to vanish almost
surely for every index of positive weight. For each $j$ take a
conditionally independent copy on the same fibre, denoted by a
prime. Pair $R_j$ with
\[
 G^2L-G'^2L'=(G-G')(GL+G'L')+GG'(L-L').
\]
Averaging gives $X$ since $P_jR_j=0$. Both $H\|L-L'\|$ and
$H'\|L-L'\|$ are at most $e$. Thus $2|GG'|\le G^2+G'^2$ and
exchange of the copies bound the last term by $Ce\E G^2$,
using the hypothesis on $\mathcal A(\|R_j\|+P_j\|R_j\|)$.
For the first term Cauchy--Schwarz gives squared factors
$2\mathcal A\E(G-P_jG)^2$ and at most
\[
 2\mathcal A\E\left[G^2\left(
   \langle L,R_j\rangle^2+\langle L,R'_j\rangle^2\right)\right]
 \le 4CX .
\]
Indeed $\|R_j\|^2\le2\|R_j\|$ and the conditional mean of
$\|R'_j\|$ is $P_j\|R_j\|$.
Absorb half of $X$.
\end{proof}

For $R_j=(I-P_j)Y_j$ with $\|Y_j\|\le1$ take $H=2$.
For scalar $0\le Y_j\le1$ we may instead take
$H=\mathcal A(Y_j+P_jY_j)$ with $C=3$.
If one average is at least twice the other, $T^2/H$ is then
at least one sixth of the larger.

\subsection{Application to the colouring tests}
Average over all $n$ centres, including independent masks in the
index when needed. A test at a centre redraws an independent set,
possibly retaining some sites according to their lists. The candidate
set is fixed by the graph, the prescription and the mark. The lists
are determined by its exterior, so retaining sites in this manner
still gives a conditional expectation. Singletons contribute nothing.
If at most $b$ experiments per mask use a given site, product variance
and $p_y s_y\ge1/(\kappa\ell+1)$ at moving sites give
\[
 \mathcal A[(F-P_j F)^2]\le(\kappa\ell+1)bD/n .
\]
Here one may fix all the masks in advance and average afterwards.
For one-site and neighbour tests depending through distance two,
$b\le d$ and $e=O(d^3/n)$ by counting affected centres.
Thus \eqref{eq:relative} gives
\begin{equation}\label{eq:test}
 [F^2\|T\|^2/H]\le C_\kappa(e+\ell b\delta_*).
\end{equation}
With $H=2$, tolerance $\ell^{-20}$ holds simultaneously for
$O(1+\log\ell)$ scalar or vector tests except with probability
$o_d(1)$ under $[F^2\,\cdot\,]$. For two projections we use
$I-PQ=(I-P)Q+(I-Q)$ on the original sample.

\lead{Accuracy for every colour.}
Test all colours at once by taking $Y_v$ to be the unit vector
of the centre colour, optionally multiplied by a list-size indicator.
For a one-site redraw $b=1$, so the mean squared Euclidean error is
$O_\kappa(d^3/n+\ell\delta_*)=o_d((d\ell^5)^{-2})$.

For a neighbour redraw let $Y_v$ be any multiple in $[0,1]$ of
that unit vector, with both test and prediction determined within
distance two. The centre colour stays fixed on this fibre. Thus
$R_v$ has only coordinate $\sigma_v$ and has norm at most one.
In the last display of the proof of \eqref{eq:relative}, each of
the two squared inner products is at most $L_{\sigma_v}^2$.
By the independent-set bound,
$n^{-1}\sum_v L_{\sigma_v}^2\le(4\ell/d)\|L\|^2$. Thus with $H=2$
the second squared factor is $O((\ell/d)X)$. This saves $\ell/d$
on the variance term while the change on a fibre still costs
$O(d^3/n)$. For $r_i=n^{-1}\sum_v((I-P_v)Y_v)_i$ we obtain
\begin{equation}\label{eq:selector}
 [F^2\sum_i r_i^2]\le C_\kappa\left(d^3/n+(\ell/d)\ell d\delta_*\right)
             =o_d((d\ell^5)^{-2}).
\end{equation}
Indeed $n\ge d^6\ell$ and $\delta_*=(d^2\ell^{13})^{-1}$ give
\[
 (d\ell^5)^2(d^3/n+\ell^2\delta_*)\le\ell^9/d+1/\ell=o_d(1).
\]
The maximum coordinate is bounded by the Euclidean norm. Thus
Markov's inequality gives error at most $1/(d\ell^5)$ for every
colour simultaneously outside probability $o_d(1)$, without a
factor $q$ for a union bound.

%% file: mixing/flow.tex
% !TeX root = ../main.tex
\section{From average list lengths to two independent levels}\label{sec:flow}
We use the two conditional laws of \sectionref{sec:emp} on the full
graph, with singleton lists at immovable sites. Throughout this section
$Z$ is the set of immovable vertices and sites with an artificial ban,
$|Z|\le\rho_Z n$ with $\rho_Z=1/(d\ell^{10})$. We describe assertions holding simultaneously outside
probability $o_d(1)$ under $[F^2\,\cdot\,]$.

\subsection{The starting estimates for the redraws}
We first prove that at most $n/\ell^{16}$ lists have size below
$\theta_* M$ for some fixed $\theta_*>0$.
As in \sectionref{sec:grid}, include $Z$ in the exceptional set at
every grid scale. For these grid tests skip its centres and keep
its colours fixed in neighbour experiments. The exposure and truncation estimates there
apply with the whole graph as $S$. In particular off the exceptional
set all restrictions are represented by the actual edges, and no
additional lists need be enumerated.

When $r\le L-1/10$, follow the proof of \JS, Proposition 7.1 with
\eqref{eq:test} in place of their empirical identity. At stage zero
the poor-vertex bound of \sectionref{sec:graphs} supplies a positive
fraction of long lists, losing at most $|Z|$ of them. For $q>2d/\ell$
it directly gives the desired conclusion. Otherwise use their first
fixed grid test (with a smaller fixed input margin), then the dyadic
grid and final reciprocal estimate as in \sectionref{sec:grid}.
Throughout $M\ge c\ell$, the grid tolerance is $\ell^{-20}$ and
$|Z|/n=o_d(\ell^{-20})$. There are $O(1+\log\ell)$ tests.

In the band use the proof of Lemma~\ref{lem:boost} with $S=V$.
Here $f$ temporarily denotes the fraction of vertices able to change colour,
so $f\ge\fr$ by Lemma~\ref{lem:count}(a). In the sparse redraw
of \sectionref{sec:redraw} flexible sites in $Z$ remain eligible.
The one-site test in \sectionref{sec:emp} gives \eqref{eq:columns}.
Indeed the sum of projected probabilities over flexible sites is at
most the sum over all vertices, bounded by $4n\ell/d+n/(d\ell^5)$
using the independent-set bound. For the flexibility test $Y$ include the
independent masks of \sectionref{sec:redraw} in the average.
Use $H=\mathcal A(Y+PY)$, where $P$ denotes the projection for the
chosen centre and mask. On $\fr\le f\le f_0$ the proof of
Lemma~\ref{lem:boost} gives $\mathcal A PY\ge2f$, whereas
$\mathcal A Y=f$. Thus $T^2/H\ge f/3$. But \eqref{eq:test} bounds
its expectation by
\[
 O_\kappa(d^3/n+\ell d\delta_*)=o_d(\fr).
\]
This rules out the small fraction with probability $1-o_d(1)$.
For $f>f_0$ the short-list test in that proof needs only constant
accuracy $\eta_0/4$. Thus at most $n/500$ lists are shorter than
$c_3\ell$ outside probability $o_d(1)$.
Since $M\asymp\ell$ here, the grid of \sectionref{sec:grid}
finishes the first assertion. Take the smaller $\theta_*$ over
the two ranges and fix $K_0$ accordingly. Above the window
$\theta_* M\ge 2\kappa\ell$, proving both short-list bounds there.

For the rest of this section assume $M\le K_0\ell$.
We will use $M\ge(1/2-o_d(1))\ell$. This follows by substitution
for $r\le L-1/10$, and by \sectionref{sec:tangent} and $s\le-1/q$
in the remaining band.

\lead{Balance in the window.}
Write $I_i$ for all users of $i$, including the prescribed sites
and the source mark when present, and $D(I_i)$ for vertices outside
$I_i$ having no neighbour in it. Let $t_i=d|I_i|/n$ and
$z_{yi}=\1_{\{i\in C_y\}}/p_y$.
Following \JS, Lemma~8.2, call a neighbour short for this test
if $p_y<\theta_{\rm nbr}\ell$, where $\theta_{\rm nbr}=\theta_*/4$.
On the preceding count, all but $O(n/(d\ell^{12}))$ sites have at most
$d/\ell^2$ neighbours below that threshold, by \eqref{eq:graph}.
Omit triangle endpoints and keep short-list neighbours fixed.
Off these exceptional centres and $Z$, at most
$d/\ell^2+2$ names are lost before sampling. Jensen as in \JS,
Lemma 8.2 gives conditional expected length at least
$4\epsilon_0\ell$ for a sufficiently small fixed $\epsilon_0>0$.
Indeed this change to $q$ alters $d/q$ by only $O(1)$.
Use the identity test on $Z$ and count these sites separately.

At $v\notin Z$ test the event that $p_v\le2\epsilon_0\ell$ while
its conditional mean after the redraw is at least $4\epsilon_0\ell$.
Use coordinate $\sigma_v$ and the zero test on $Z$. Both the mean
and $\sigma_v$ are fixed on this fibre. The expected sum
after projection in coordinate $i$ is at most $|I_i|d^{-c\epsilon_0}$
by the coupon tail. Since $|I_i|\le4n\ell/d$, using
\eqref{eq:selector} and adding the exceptional centres and $Z$
gives at most $n/(d\ell^4)$ users of each $i$ with $p_v\le2\epsilon_0\ell$.

Now set $\theta=\min(\theta_{\rm nbr},2\epsilon_0)$ and
$B=\{y:p_y<\theta\ell\}$. Apply the one-site test for the centre colour
both with and without the restriction $p_y\le2\epsilon_0\ell$. The
projected probabilities are $z_{yi}$ with the same restriction
when imposed, including at singletons. Thus simultaneously
\begin{equation}\label{eq:users}
 \frac dn\sum_y z_{yi}=t_i+O(\ell^{-5}),\qquad
 \frac dn\sum_{y\in B}z_{yi}\le2/\ell^4,\qquad |B|\le n/\ell^{16}.
\end{equation}
The second estimate holds even with the larger restricted test set.

If $t_i\ge\ell/2$, users on longer lists contribute at least
$(|I_i|-n/(d\ell^4))(1-1/(2\epsilon_0\ell))$ to the sum of
$1-1/p_y$ on $I_i$. Subtracting $|I_i|$ in \eqref{eq:users} balances expected arrivals
and departures to within $O(n/(d\ell^5))$. A nonuser can acquire
$i$ only in $D(I_i)$. Hence the sum of $z_{yi}$ on $D(I_i)$ with
$p_y>2\epsilon_0\ell$ is at least $n\ell/(3d)$.
Each arrival has weight at most $1/(2\epsilon_0\ell)$, so
$|D(I_i)|\ge(2\epsilon_0/3)n\ell^2/d$. By \JS,
Lemma 8.1 with parameter $\epsilon_0/2$, $t_i\le d/q+C$.
This also holds for $t_i<\ell/2$, since $M\le K_0\ell$ implies
$d/q\ge\ell/2$ for large $d$. Since the mean is $d/q$,
at least half the colours satisfy $t_i\ge d/q-2C-1$. On these colours
the same lemma gives $\sum_i |D(I_i)|\le C'n\ell$, while their combined
arrival sum is at least $n/7$ for large $d$. Lists above $C_1\ell$
contribute at most $C'n/C_1\le n/14$ for suitable $C_1$, and each
vertex contributes at most one. This gives a positive density of lists of size at most
$C_1\ell$. For the move statement of \eqref{eq:bulk}, the actual
source lengths satisfy $a_y\ge p_y$ at every free site. Discarding
$Z$ costs $o_d(n)$ in the positive-density count. Elsewhere
$a_y=p_y$.

\subsection{Every colour is used often}
In the rest of this section call a centre regular if it lies outside $Z$ and its radius-two ball is a tree. Perform only identity
experiments at other centres. These omissions cost at most
$\sqrt\ell/d+O(\rho_Z)$ as a fraction of the vertices. At a
regular $w$ redraw all its neighbours, independently from their lists,
including deterministic draws for fixed vertices.
Write $N_w$ for the resulting list length at $w$, and $b_{wi}$ for
the probability of obtaining $i$ if $w$ is then redrawn.
The probabilities include both steps from the given state.

Test the event $p_w\le C_1\ell$ after the neighbour redraw.
At $\E N_w>2C_1\ell$ its probability is at most $d^{-C_1/4}$
by the coupon tail. Thus \eqref{eq:test} and the positive-density
estimate supply a common set $Y$ of at least $c_2n$ regular centres
with $\E N_w\le2C_1\ell$. Use the vector of centre colours as test and redraw neighbours,
then the centre. Splitting the difference into two projections as
in \sectionref{sec:emp} and allowing for the nonregular roots gives
\[
 \left|n^{-1}\sum_{w\text{ regular}} b_{wi}-t_i/d\right|
 \le 3\ell^{-20}\qquad\text{for every }i.
\]

If $t_i\le10\log\ell$, the quantities
$R_{wi}=\sum_{y\sim w,\,y\notin B}z_{yi}$ have mean at most
$10\log\ell+O(\ell^{-5})$ and variance at most
$C^2(d/n)\sum_{y\notin B} z_{yi}^2=O_\theta(1)$ across vertices,
by \eqref{eq:graph}. The remaining neighbour sum has mean at most
$2/\ell^4$. Hence at least $c_2 n/2$ members of $Y$ have
$R_{wi}\le11\log\ell$ and remaining sum at most $1/2$. At each such
member the chance of missing $i$ among the neighbour draws is at least
\[
 \tfrac12\exp(-(1+2/(\theta\ell))11\log\ell)\ge \ell^{-12}.
\]
Conditioning on missing $i$ increases the expected available count by
at most one, since every other label is only more likely to be drawn
by each neighbour. Jensen therefore gives
$b_{wi}\ge \ell^{-12}/(2C_1\ell+1)$. This contradicts the displayed
estimate of the mean of $b_{wi}$. Thus $t_i>10\log\ell$ for every colour.

\subsection{A second level of redraws}
Write $m_i=(d/n)\sum_{y\notin B}z_{yi}\ge9\log\ell$. The row cut in
\JS, Section 14 applied with cap $\lambda=1/(\theta\ell)$ shows that
at most $C_\theta n\ell/d$ rows have $R_{wi}<m_i/2$. Indeed on a set
of $s$ such rows the relative error is at least half, whereas the cut
bounds it by
\[
 C\left(\sqrt{\lambda\ell/m_i+n\ell/(ds)}
                +\lambda\ell/m_i+n\ell/(ds)\right).
\]
The latter is below half for $s\ge C_\theta n\ell/d$ with a suitable
constant. Thus there are only $O_\theta(n)$ exceptional
\emph{pairs} $(w,i)$, since $q=O(d/\ell)$.

Call $w$ good if it is regular with at most $d/\ell^3$ neighbours in
$B$. Freeze any neighbour $p$ as parent and write $b^{(p)}_{wi}$
for the preceding two-step probability when $p$ is omitted from
the redraw. For good $w$, every output atom is $O_\theta(1/\ell)$.
Indeed after conditioning on the short-list draws, at least
$q'=q-d/\ell^3-1$ labels remain, and the expected list is at least
$q'\exp(-d(1+2/(\theta\ell))/q')\ge c_\theta\ell$ by Jensen. The coupon
lower tail bounds the probability of fewer than half this number by
$d^{-\Omega_\theta(1)}$. Outside the exceptional pairs,
$b^{(p)}_{wi}\le\exp(-R_{wi}+1)\le \ell^{-4}$, since a necessary miss
loses at most one draw. Consequently, putting
$h_w=\max_p\sum_i(b^{(p)}_{wi})^2$ at good sites and zero elsewhere,
\[
 \frac1n\sum_w h_w\le \ell^{-4}+O_\theta(\ell^{-2}).
\]
Here ordinary pairs cost their total probability times $\ell^{-4}$.
Each exceptional pair costs $O_\theta(\ell^{-2})$ even for the most
unfavourable parent.

By \eqref{eq:graph} the fraction of sites failing goodness is at most
$O(\ell^6/d)+\sqrt\ell/d+O(\rho_Z)$. Apply \eqref{eq:graph} again,
to their indicator and to $h$. All but $O_\theta(n\ell^6/d)$ centres
are regular, see at most $d/\ell^3$ bad children, and have neighbour
sum of the $h_w$ at most $C_\theta d/\ell^2$.

\subsection{Averaging both levels}
At each regular root $v$ redraw the second level and then the first.
Write $Q_2,Q_1$ for the respective conditional expectations, suppressing
$v$. On all other roots use identities. In both levels redraw every
site, with a deterministic draw for a singleton. The graph and fixed
data alone specify both operations. Write $Y_v=\1_{\{p_v<0.30\ell\}}$.

At a regular root, conditional on the original configuration the final
child colours are independent. Indeed the second-level sites have
independent draws and each family of siblings supplies inputs to
just one first-level draw. The output at child $w$ has probabilities
$b^{(v)}_{wi}$ when $w$ is good. For the typical roots identified above
condition on all bad child outputs. At least $q'=q-d/\ell^3$ labels
remain. For each remaining label add the negative logarithms of its
avoidance probabilities over the good children. The sum over labels
is at most
\[
 \sum_{w\ {\rm good},\,w\sim v}\sum_i
       \big(b^{(v)}_{wi}+2(b^{(v)}_{wi})^2\big)
 \le d+O_\theta(d/\ell^2).
\]
Here all atoms are below $1/2$ for sufficiently large $d$.
Jensen gives expected list length at least
\[
 q'\exp(-(d+O_\theta(d/\ell^2))/q')\ge(1/2-o_d(1))\ell .
\]
The lower-tail exponent at $0.30\ell$ is at least
$(0.04-o_d(1))\ell$ by the coupon bound, so $Q_2Q_1Y_v\le d^{-1/30}$.
The classification of children was used only to bound this probability.

Write $u_0,u_1,u_2$ for the averages over roots of $Y_v,Q_1Y_v,Q_2Q_1Y_v$,
respectively. We average over all $n$ vertices with $Y_v=0$ outside the free set. Identity experiments at nonregular roots
affect these averages by at most $\sqrt\ell/d+O(\rho_Z)=o_d(\ell^{-10})$.
On the preceding event $u_2=o_d(\ell^{-10})$.
The estimate \eqref{eq:test} gives $|u_0-u_1|\le\ell^{-20}$ except
with probability $o_d(1)$. Use its relative form on the second level
with test $Q_1Y_v$. Here $b\le d^2$ and $e=O(d^5/n)$ because each
fibre changes at most $d^2$ sites and the predictions depend only on
the radius-three ball. Thus
\[
 \left[F^2\frac{(u_1-u_2)^2}{u_1+u_2}\right]
 \le O_\kappa(d^5/n+\ell d^2\delta_*)=o_d(\ell^{-10}).
\]
If $u_1\ge\ell^{-10}/2$ and $u_2\le\ell^{-10}/4$, the quotient is
at least $\ell^{-10}/12$. Markov's inequality excludes this event
outside probability $o_d(1)$. This proves Lemma~\ref{lem:emp}
and \eqref{eq:ordinary}.

%% file: mixing/sign.tex
% !TeX root = ../main.tex
\section{The signed interaction between adjacent sites}\label{sec:sign}
\begin{lemma}\label{lem:sign}
Under \eqref{eq:sub},
\begin{equation}\label{eq:sign}
 J\ge-\beta(1+H_2)-o_d(1),
\end{equation}
where $\beta=o_d(1)$ in the window and $\beta\le C/\sqrt\kappa$
above it, with $C$ absolute.
\end{lemma}

Fix the colour proposed by both ends of an edge. Its users form
an independent set. Following \JS, Sections~11--12, we randomise
how many of these users to reveal. Conditional on the record,
we obtain an independent-set model for the remaining choices.
One comparison between a pair of stars and each individual star
keeps the mixed differences within distance two. A separate
estimate will use the full mixed cost divided by $n$.

\subsection{From colourings to independent sets}
Fix a target colour $i$. Make one draw at each free user of $i$, independently across
users. Record a single alternative with probability $\lambda_v$
for each possible alternative, keeping $i$ with the remaining
probability. Use
\[
 \begin{array}{c|ccc}
 &\lambda_v&\lambda& M_1\\\hline
 \text{window}&1/\max\{\epsilon_0\ell,a_v-1\}&1/(\epsilon_0\ell)
                          &\max\{2,\kappa/\epsilon_0\}\\
 \text{above}&s_v&1/(\kappa\ell)&1
 \end{array}
\]
where $\epsilon_0$ in Lemma~\ref{lem:emp} is at most $1/2$.
Here $\lambda$ bounds the activities and $M_1$ compares them to the
rates. We have $s_v\le\lambda_v\le M_1 s_v$, $\lambda_v\le\lambda$
and $(a_v-1)\lambda_v\le1$. Use the same formulas to evaluate
$\lambda_v$ on any colouring.

Call the recorded colouring the background $\omega$. Let $D_i$
consist of free vertices with $i\in L_v$ that neither use $i$ in
$\omega$ nor have a free neighbour using it there. Conditional on
$\omega$, the set $I$ of former users that recorded alternatives has
probability on independent sets of $G[D_i]$ proportional to
$\prod_{v\in I}\lambda_v(\omega)$. Indeed every such set gives
one preimage. All factors for keeping $i$ agree in every preimage,
since no neighbour of a vertex keeping $i$ was replaced. The same
invariance of the list holds at a replaced vertex. A prescribed
neighbour of colour $i$ is excluded by $i\in L_v$.

Write $\nu$ for this law, and call the vertices in $I$ occupied.
A vertex of $D_i$ is available if it and all its neighbours are
vacant. A \emph{birth} adds an available vertex to $I$. On available
sites set $G_v=(s_v(\omega)/\lambda_v(\omega))g_{v,i}(\sigma)$
where $\sigma$ is the preimage, and set $G_v=0$ elsewhere.
For any such field put
\[
 \mathsf E=\nu\sum_v\lambda_vG_v^2,\qquad
 \mathsf J=\nu\sum_{v,u\sim v}\lambda_v\lambda_u G_vG_u,\qquad
 \mathsf H_R=\nu\sum_{v,w}\lambda_v\lambda_w G_{vw}^2
                         \1_{\{\dist_G(v,w)\le R\}},
\]
where $G_{vw}=G_v(I\cup\{w\})-G_v(I)$ for distinct nonadjacent
available $v,w$ and zero otherwise. For background expectation
$\E_i$, as in \JS, Section 11,
\begin{equation}\label{eq:lift}
 \sum_i\E_i\mathsf J=J,\qquad
 \sum_i\E_i\mathsf E\le2,\qquad
 \sum_i\E_i\mathsf H_R\le4M_1H_R .
\end{equation}
On availability the list agrees with the preimage, giving the
first two assertions since $\lambda_v G_v=s_v g_{v,i}$ everywhere
and $s_v^2/\lambda_v\le s_v$. A birth at $w$ leaves the list at
$v$ unchanged. Its mixed square has coefficient
$s_v^2\lambda_w/\lambda_v\le M_1s_v s_w$ and still involves the
same two sites. The common target $i$ is unique for each such
ordered colouring square. This proves the third assertion.

In the window we require at least $c_2n$ vertices in $D_i$ of
activity at least $c_2/\ell$, for some fixed $c_2>0$. The total
$\mathsf E$ in \eqref{eq:lift} on backgrounds failing this test is
$o_d(1)$. Indeed on \eqref{eq:bulk} a user remaining at $i$
has $a_v<1+\epsilon_0\ell$. These users and their neighbours
remove at most $4n/\ell^4$ sites. The original prescriptions and
their neighbours cost at most $(d+1)\gamma n$ more. Recording any number of
neighbours all initially coloured $i$ increases a legal list by
at most one. Thus a positive fraction of the sites counted in
the second line of \eqref{eq:bulk} remain with the required
activity for every outcome. The $\mathsf E$ weight is at most
twice the corresponding squared-move probability.

Call backgrounds meeting the test \emph{sufficient}. Since the
others have $o_d(1)$ energy in total, a constant times their energy
is an affordable error. A factor growing with $d$ could spoil the bound.

\subsection{What is needed on an independent-set space}
For each fixed background it suffices to show
\begin{equation}\label{eq:targetHC}
 \mathsf J\ge -\alpha\,\mathsf E-o_d(1)(\mathsf E+\mathsf H_2)
            -C_{\eps,\kappa} d^2\mathsf H_\infty/(n\ell^2) ,
\end{equation}
where $\alpha=0$ on sufficient window backgrounds, $\alpha=O_{\eps,\kappa}(1)$
on the other window backgrounds, and $\alpha=C/\sqrt\kappa$ above the
window with $C$ absolute. Indeed, by \eqref{eq:lift} and \eqref{eq:sub},
$d^2 H/(n\ell^2)=O(d^2(\delta_*+d/n)/\ell^2)=o_d(1)$.
The factor $M_1$ on the local error is fixed before increasing $d$.

%% file: mixing/conditional.tex
% !TeX root = ../main.tex
\section{From edges to individual stars}\label{sec:cond}
Fix a background and work with the independent-set law $\nu$.
Write $\xi_v=\1_{\{v\in I\}}$, zero off $D_i$, and let $\Pi_D$
average over the spins in $D$ given the exterior. Intersect ambient
balls with $D_i$ after taking distances. Write $E_v=B_1(v)$ for
the star at $v$. We need three conditional means,
\[
 P_v^0=\Pi_{\{v\}}\xi_v,\qquad P_v=\Pi_{E_v}\xi_v,\qquad
 b_v=\Pi_{E_v}G_v .
\]
Here $P_v^0,P_v$ are occupation probabilities, given the exterior
of the vertex and of the star respectively.

Let $T$ consist of the sites in $D_i$ whose ambient radius-two balls
are trees. A star on a sum restricts to ordered edges in $G[T]$.
For such an edge put
\[
 D=E_v\cup E_u,\qquad a_v=\Pi_D G_v,\qquad
 t_v=\Pi_D\xi_v,\qquad Q_{vu}=\Pi_{E_v}\xi_u .
\]
The local symbols $a_v,t_v$ are edge-dependent means on the
union of the two stars. We will replace them by $b_v,P_v$ so
that each vertex has the same weight on all its edges. All these
occupation probabilities are bounded by $\lambda$. A feasible exterior
always allows an all-vacant filling. On a star centred in $D_i$ one
may then occupy the centre. In particular $P_v>0$ on $T$.

\subsection{The branch estimates at fixed distance}
For a field on availability of $v$, let $\cD_{v,Y}$ be its form for
the birth-and-death chain under $\pi_v=\nu(\cdot\mid v\text{ available})$,
restricted to changes in $Y$. The law $\pi_v$ has $N[v]$ fixed vacant.
A birth at $w$ has rate $\lambda_w$ and a death rate one. Reversibility
counts both directions by the birth term, giving
\begin{equation}\label{eq:trace}
 \sum_v\lambda_v\nu(v\text{ available})\,\cD_{v,B_R(v)}(G_v)
 =\mathsf H_R .
\end{equation}

We use the sparse-edge argument of \JS, Lemma 12.2 and prove a
one-level version of their Lemma 12.3,
\begin{equation}\label{eq:branches}
 \mathsf J=\nu\sum_{v,u}^*\frac{\lambda_v\lambda_u a_v a_u}{1-t_v-t_u}
       +o_d(1)(\mathsf E+\mathsf H_2).
\end{equation}
First remove the edges touching $D_i\setminus T$. They have
an orientation of outdegree at most $j=o_d(\ell)$ by
\sectionref{sec:graphs}. Write $A_v$ for availability at $v$,
and $K_u=\sum_{y\sim u}\lambda_y\1_{A_y}$ with activities zero
off $D_i$. In the argument of \JS, Lemma 12.2, Cauchy--Schwarz
bounds the absolute contribution in one orientation by
\[
 \left(\nu\sum_{v\to u}\lambda_v\lambda_u
     \1_{A_u}K_uG_v^2\right)^{1/2}
 \left(\nu\sum_{v\to u}\frac{\lambda_v\lambda_u
      \1_{A_v}G_u^2}{K_u}\right)^{1/2}.
\]
The second square is at most $\mathsf E$ by summing into $u$
with $0/0=0$. For the first square fix an arrow $v\to u$.
The terms in $K_u$ from $N[v]$ total at most $3\lambda$, by
the common-neighbour bound. For every other available $y\sim u$
write $G_v^2\le2G_{vy}^2+2G_v(I\cup\{y\})^2$ on $A_v\cap A_u$.
In the last term reverse the birth. Then $y$ is the unique occupied
neighbour of $u$, so these terms summed over $y$ cost at most
$2\nu[G_v^2]$. The differences use vertices at distance two.
Summing over the outgoing arrows costs at most
$j\lambda(3\mathsf E+2\mathsf H_2)$ in the first square. This
proves the required error bound.

For a remaining edge $vu$ let $X_u$ consist of the neighbours
of $u$ in $D_i$ other than $v$.
Given the exterior of $D$ and both endpoints vacant, $X_u$ and
$X_v$ have independent product laws, allowing forced vacancies.
Thus $\Pi_D\1_{A_v\cap A_u}=(\Pi_D\1_{A_v})(\Pi_D\1_{A_u})/(1-t_v-t_u)$.
Put
\[
 h_{vu}=\1_{A_v}a_v/(\Pi_D\1_{A_v}),\quad
 e_{vu}=G_v-h_{vu}.
\]
On $A_v$ the only unfixed coordinates of $D$ are $X_u$.
There $h_{vu}$ is the mean of $G_v$ over precisely those coordinates. Consequently
\begin{equation}\label{eq:resid}
 \pi_v[e_{vu}^2]+\pi_v[\1_{A_u}K_u e_{vu}^2]
 \le C\cD_{v,X_u}(G_v),\qquad
 \sum_{v,u}^*\lambda_v\nu[e_{vu}^2]\le C\mathsf H_2 .
\end{equation}
For the first term use product variance. In the second, on the
all-vacant corner of $X_u$, the weight $K_u$ is $\lambda_v$
plus the sum of the unblocked activities there. Apply the vacant-corner
inequality of \JS, Lemma 12.1 to $e_{vu}$. Here is a direct proof
for these product distributions. Write $w$ for the all-vacant
probability, $e_j$ for the state with just site $j$ occupied and
$A$ for the sum of the unblocked activities. For any $F$,
\[
 A w F(0)^2
 \le2\sum_j w\lambda_j F(e_j)^2
     +2\sum_j w\lambda_j(F(e_j)-F(0))^2
 \le2\E F^2+2\cD(F).
\]
The first sum uses disjoint states and the second counts births
from the vacant state. The extra $\lambda_v w F(0)^2$ is at most
$\E F^2$. Now use the first estimate, since the differences of
$e_{vu}$ on $X_u$ are those of $G_v$. The sets
$X_u$ are disjoint for fixed $v$, giving the sum by \eqref{eq:trace}.

Now $\Pi_D(h_{vu}h_{uv})=a_va_u/(1-t_v-t_u)$.
Expand $G_v G_u-h_{vu}h_{uv}=e_{vu}G_u+e_{uv}G_v-e_{vu}e_{uv}$.
We have
\[
 \sum_{v,u}^*\lambda_v\lambda_u
       \nu[\1_{A_v\cap A_u}G_u^2/K_u]\le\mathsf E
\]
by summing over $v$ first, using zero off joint availability.
Pair this with the second term in \eqref{eq:resid} by Cauchy--Schwarz.
Each cross term costs $O(\sqrt{\lambda\mathsf E\mathsf H_2})$.
The product of errors costs $O(\lambda\mathsf H_2)$ by the other
bound in \eqref{eq:resid}. This proves \eqref{eq:branches}.

\subsection{One comparison for both endpoints}
We show that $a_v,t_v$ in \eqref{eq:branches} may be replaced by
$b_v,P_v$ at the same error order. Passing from the exterior of $D$
to that of $E_v$ reveals only sites on the $u$ side. Given vacancy at
$u$, these observations leave the $v$ side unchanged. Both $\xi_v$ and
$h_{vu}$ vanish when $u$ is occupied, and $\Pi_D h_{vu}=a_v$. Hence
\[
 \rho_{vu}=\frac{1-Q_{vu}}{1-t_u},\qquad
 P_v=t_v\rho_{vu},\qquad b_v=a_v\rho_{vu}+r_{vu},\quad
 r_{vu}=\Pi_{E_v}e_{vu}.
\]
Since $\rho_{vu}\ge1-\lambda\ge1/2$, squaring
$a_v=(b_v-r_{vu})/\rho_{vu}$ gives
\[
 M_{vu}:=\nu[a_v^2 t_u]=\nu[a_v^2 Q_{vu}]
       \le 8\nu[b_v^2Q_{vu}]+8\lambda\nu[r_{vu}^2].
\]
Put $R_v=\sum_{u\sim v}Q_{vu}$. Independence of branches given vacancy
at $v$ and the birth-to-death ratio give
\[
 P_v\le\lambda_v e^{-R_v},\qquad
 b_v^2\le(P_v/\lambda_v)\Pi_{E_v}G_v^2 .
\]
In the first bound, conditioning on root vacancy only increases each
child's occupancy. The second follows by Cauchy--Schwarz since
$\Pi_{E_v}\1_{\{v\text{ available}\}}=P_v/\lambda_v$.
Using $R_ve^{-R_v}\le1$ and \eqref{eq:resid} now gives
\[
 \sum_{v,u}^*\lambda_v M_{vu}\le C(\mathsf E+\lambda\mathsf H_2).
\]

Put $\delta_v=b_v-a_v$, $s=1-t_v-t_u$ and
$\Delta=P_v+P_u-t_v-t_u$. The exact remainder is
\[
 \frac{b_vb_u}{s-\Delta}-\frac{a_va_u}{s}
 -\frac{\delta_v a_u+\delta_u a_v}{s}-\frac{a_va_u\Delta}{s^2}
 =
 \frac{(\delta_v+a_v\Delta/s)(\delta_u+a_u\Delta/s)}{s-\Delta}.
\]
The linear terms vanish under $\Pi_D$ by iterated expectation,
since $\Pi_D b_v=a_v$ and $\Pi_D P_v=t_v$. Since $0\le Q_{vu}\le\lambda$
and $\Pi_D Q_{vu}=t_u$, we have
\[
 \Pi_D(\rho_{vu}-1)^2\le4\lambda t_u,\quad
 \nu\delta_v^2\le 2\nu r_{vu}^2+8\lambda M_{vu},\quad
 \Pi_D\Delta^2\le8\lambda(t_v^2t_u+t_u^2t_v)\le16\lambda\min(t_u,t_v).
\]
Both denominators are at least $1-2\lambda$. Bound the product by half
the sum of the squares and sum with $\lambda_v\lambda_u$. By the last
two estimates and \eqref{eq:resid}, the error is
$O(\lambda\mathsf H_2+\lambda^2\mathsf E)$. This proves the substitution.

\subsection{A choice of weights for the spatial estimate}
For $v\in T$ and $u\sim v$ in $D_i$ use the set $X_u$ just
defined, whether or not $u\in T$. Let $c_u$ indicate vacancy
of all of $X_u$. Under $\pi_v$, given the exterior of $B_2(v)$,
write $r_u$ for its probability. This is a product over $X_u$,
since each grandchild is blocked or has its own independent spin.
Define at all such exteriors
\[
 B_v'=\sum_{u\sim v}\lambda_u c_u,\quad
 M_v=\sum_{u\sim v}\lambda_u r_u,\quad
 w_v'=\min(1+M_v,\sqrt\ell).
\]
The last two are exterior-measurable. On every filling,
\begin{equation}\label{eq:row}
 P_v\le\lambda_v e^{-B_v'/2},\qquad (A_G P)_v\le M_v.
\end{equation}
Indeed the odds of root occupation given the star exterior are
$\lambda_v\prod_u(1+\lambda_uc_u)^{-1}$. In the star of $u$,
conditioning on vacancy of $u$ leaves the children in $X_u$
independent of $v$ with the same vacancy product $r_u$ as above.
Their other neighbours are outside $B_2(v)$ by the tree assumption.
Requiring vacancy of $v$ too only decreases the probability,
so $P_u\le\lambda_u r_u$.

We reduce the weight at a vertex with large neighbour sum.
The bound \eqref{eq:row} gives a denominator that depends only on
its two-level neighbourhood and the fixed exterior. On $T$ put
\[
 p_v=\frac{P_v}{1+(P_v/\lambda)M_vw_v'},\qquad
 z_v=\lambda_v b_v/\sqrt{p_v},
\]
and set both to zero elsewhere. Keep $P$ on the whole graph.
Then $p_v\le\lambda$ and $p_v(A_Gp)_v\le\lambda/w_v'$ on $T$.
The main expression after the substitution in \eqref{eq:branches} is
\begin{equation}\label{eq:spform}
 \nu\sum_{v,u\sim v}\frac{\sqrt{p_vp_u}}{1-P_v-P_u}z_vz_u .
\end{equation}
The numerator is unchanged. To restore the denominators after
a pointwise estimate valid for every vector, apply the estimate
to $(e^{sP_v}z_v)_v$ and integrate against $e^{-s}\,ds$ on
$[0,\infty)$. This costs a factor at most $(1-2\lambda)^{-1}$.

\subsection{Controlling the change of weights}
For events $L_v$ measurable outside $B_2(v)$ we claim, with absolute $C$,
\begin{equation}\label{eq:z}
 \nu\sum_{v\in T} z_v^2\1_{L_v}\le
 C\nu\sum_{v\in T}\lambda_v G_v^2\1_{L_v}
        +C\lambda\sqrt\ell\,\mathsf H_2 .
\end{equation}
Use $(\lambda_v b_v)^2/P_v\le\lambda_v\Pi_{E_v}G_v^2$ and undo this
projection. Its multiplier $(1+(P_v/\lambda)M_v w_v')\1_{L_v}$ is
fixed on the fibre. By \eqref{eq:row} it suffices to bound, under
availability at $v$ and given the exterior of $B_2(v)$,
\[
 \E[(1+M_v w_v'e^{-B_v'/2})F^2]\le
 C\E F^2+C\lambda\sqrt\ell\,\cD(F),\qquad F=G_v ,
\]
with the conditional birth-and-death form on the grandchildren.

Drop the subscript $v$ and write $B=B_v'$. With all other blocks
fixed, averaging block $X_u$ gives
\[
 r_u\E_u F^2\le 2\E_u[c_u F^2]+3\Var_u F.
\]
Indeed multiply $(\E_u F)^2\le 2F^2+2(F-\E_u F)^2$ by $c_u$
and take expectations. Multiply the displayed inequality by
$\lambda_u e^{-(B-\lambda_uc_u)/2}$, constant on this block.
Sum and use product variance within each disjoint block to obtain
\begin{align*}
 M\E[e^{-B/2}F^2]
 &\le 2e^{1/2}\E[B e^{-B/2}F^2]+3\lambda\cD(F)\\
 &\le \tfrac12 M\E[e^{-B/2}F^2]+C e^{-c M}\E F^2+3\lambda\cD(F).
\end{align*}
The last bound splits at $B=M/(4e^{1/2})$. Absorb the first term,
multiply by $w_v'$ and use $(1+M)e^{-cM}=O(1)$.
Integrate with $\lambda_v\nu(A_v)$ and use \eqref{eq:trace}.
This proves \eqref{eq:z}.

%% file: mixing/spatial.tex
% !TeX root = ../main.tex
\section{Using the occupation probabilities as vertex weights}\label{sec:spatial}
Use the two occupation probabilities from \sectionref{sec:cond}.
Their sums over the ambient graph, before trimming, give
\[
 m_0=(d/n)\sum_v P_v^0,\qquad m_1=(d/n)\sum_v P_v .
\]
We first obtain a bound on \eqref{eq:spform} on every
background. We then improve that bound on the backgrounds carrying
most of the energy in the window.

\subsection{A weaker row condition}
We use the weighted adjacency inequality of \JS, Lemma 14.1.
We first record a consequence. If a vector $s$ satisfies
$0\le s_v\le a$ and $s_v(A_Gs)_v\le a$ for every vertex, then
\begin{equation}\label{eq:spatial}
 \sum_{v,u\sim v}\sqrt{s_v s_u}\,z_v z_u
 \ \ge\ -C(\sqrt{a\ell}+a\ell)\sum_v z_v^2
\end{equation}
for every real vector $z$. This extends the argument for
\JS, Lemma 14.2.

The result is immediate for $a=0$. Suppose $0<a\ell\le1$ and let
$m=(d/n)\sum_v s_v$. For any $k$ rows $X$ the row cut applied
to $s/a$ gives
\[
 \left|\sum_{v\in X}((A_Gs)_v-m)\right|\le
 C\big(\sqrt{mk(ak+mn/d)\ell}+(ak+mn/d)\ell\big).
\]
For $k\ge K n\ell/d$, after division
by $k$ this is $O(\sqrt{m(a\ell+m/K)}+a\ell+m/K)$.
Thus outside a set of $O(n\ell/d)$ rows,
\[
 (A_G s)_v\le C_1(m+a\ell),\qquad
 (A_G s)_v\ge m/2\quad\text{if }m>C_2,
\]
by choosing large absolute $K,C_1,C_2$. The edges meeting the
exceptional rows have an orientation of outdegree $O(\ell)$.
Indeed on any induced set of size $k$ use the same cut between
the whole set and its exceptional part, of size at most
$\min(k,O(n\ell/d))$. Both the mean and error are $O(k\ell)$.
For edges oriented with outdegree at most $j$, Cauchy--Schwarz gives
\begin{equation}\label{eq:orient}
 \sum_{v\to u}\sqrt{s_vs_u}|z_vz_u|\le
 (j\sum_v z_v^2)^{1/2}(\sum_u s_u(A_Gs)_u z_u^2)^{1/2}
 \le\sqrt{ja}\sum_v z_v^2.
\end{equation}

Elsewhere use $b=a$ for $m\le C_2$, $b=2a/m$ otherwise.
Then $s_v\le b$ and $b C_1(m+a\ell)\le C a$. Apply \JS, Lemma 14.1
with weights $s_v/b$ on these vertices, zero elsewhere, parameter
$D=\max(\ell,C_1(m+a\ell)/b)$ and inputs $z_v/\sqrt{s_v}$ on
the support. The removed mean is positive semidefinite and the
centred form costs $C b\sqrt{D\ell}\sum_v z_v^2$, proving
\eqref{eq:spatial}. For $a\ell>1$ first divide $s$ by $a\ell$.
The estimate also holds on any induced set by zeroing other weights.

Apply this to $p$ at $a=\lambda=C_0/\ell$, with $C_0=1/\kappa$
above the window and $1/\epsilon_0$ inside. Use the integral after
\eqref{eq:spform} and then \eqref{eq:z}. This gives cost
$C\mathsf E/\sqrt\kappa+o_d(1)\mathsf H_2$ above the window,
with $C$ absolute, and $O_{\epsilon_0}(1)\mathsf E+o_d(1)\mathsf H_2$
on any window background. Together with \eqref{eq:lift} this handles all backgrounds except
the sufficient ones in the window.

For the sharper estimate we need a relation between the two
occupation probabilities. At any tree star
$P_v\le\lambda\exp(-(A_GP^0)_v)$. Indeed for a vacant root
its neighbours' singleton probabilities give their exact occupations
under this vacancy and fixed star exterior. This also gives
\begin{equation}\label{eq:lower}
 P_v\ge\frac{\lambda_v}{1+\lambda_v}
 \exp\left(-\frac{(A_GP^0)_v}{1-2\lambda}\right)
 \quad(v\in D_i,\ B_1(v)\text{ a tree},\ \xi_v=0).
\end{equation}
For occupied $v$ the neighbouring singleton probabilities vanish,
so the upper bound still holds.

\subsection{The mean on a typical sample under the squared field}
In the window put $L_0=\ell-2\log\ell$. We first show that
$\min(m_0,m_1)\le L_0+O(1)$ on every sample. For any vector
$0\le y\le\lambda$ with $m=(d/n)\sum y_v\in[L_0,2\ell]$,
\begin{equation}\label{eq:miss}
 \frac1n\sum_v e^{-(A_Gy)_v}\le C_{C_0}(e^{-m}+\ell/d).
\end{equation}
To see this, let $x>0$ be the fraction of rows with
$(A_Gy)_v\le m-t$, $0\le t\le m$. Take these rows for $X$ in
\eqref{eq:cut} and average over a random $Y$ with inclusion
probabilities $y_v/\lambda$. Writing $b=mn/(d\lambda)$, concavity
gives $\E H(|Y|)\le H(b)$, and Cauchy--Schwarz separates the two
factors under the square root. Multiply by $\lambda/(nx)$ to get
\[
 t\le C(\sqrt{ma}+a),\qquad
 a=\lambda\log(\ee/x)+\frac m{dx}\log(\ee n/b).
\]
Since $a\ge c t^2/m$ and $\lambda m$ is bounded,
$x\le e^{1-c't^2}+C'\ell^3/(dt^2)$ for $t>0$. Integrate this bound
against $e^t$ from one to $m$, using
$\int_1^m e^t t^{-2}dt=O(e^m/m^2)$ by splitting at $m/2$.
The smaller values of $t$ cost a constant before multiplying by
$e^{-m}$. This proves \eqref{eq:miss}.

If $m_0\ge L_0+K$ for a large fixed $K$, scale down $P^0$ to have
mean parameter $L_0+K$. The upper bound on $P$ only increases.
The non-tree stars contribute at most $\lambda/\ell^{12}$ to $m_1$.
By \eqref{eq:miss},
$m_1\le C'_{C_0}(\ell e^{-K}+1)+o_d(1)<\ell/3$, proving the claim.

We must control large $m_0$ under a distribution weighted
by a squared increment. Use the switch
$\phi=\min(1,\max(0,m_0-L_0-K+1))$, increasing $K$ so that
the last estimate holds with $K-1$ in place of $K$.
Where $\phi>0$ we have $m_0-2m_1\ge\ell/4$ for large $d$.

Fix $w$, write $F=G_w$ and use $\pi_w$ of \eqref{eq:trace}.
On tree stars $N[v]$ disjoint from $N[w]$, let $K_v$ and
$\Var_v$ be the conditional mean and variance given the star
exterior. Availability at $w$ is determined by this exterior,
so $K_vP_v^0=P_v$ by the tower law. Refilling the star
changes the singleton probabilities only within distance two.
Thus $\phi$ changes by at most $\Delta_*=d(d+1)^2\lambda/n$.
Split $\phi F$ into its conditional mean and remainder to obtain
\[
 K_v[P_v^0(\phi F)^2]\le2P_v K_v[(\phi F)^2]
                         +2\lambda\Var_v(\phi F),\qquad
 \Var_v(\phi F)\le2\Var_v F+2\Delta_*^2 K_v[F^2].
\]
For the second inequality predict $\phi F$ by $\phi_0 K_vF$,
using any value $\phi_0$ of the switch on the fibre.

Here $\Var_v F$ costs at most twice the conditional birth form
on the star.
Indeed, given a vacant centre the unblocked leaves are independent.
Use their product mean as predictor. The variance on that part
costs at most its birth form by product variance. The only possible
extra state, with occupied centre, has mass $\lambda_v$ times
the all-vacant state. Compare through the latter state. This
costs at most twice the centre birth term plus $2\lambda_v$
times the vacant-centre variance contribution, and $2\lambda_v\le1$.

Sum with factor $d/n$ and integrate. Omitting centres loses
$O(d\lambda((d\ell^{12})^{-1}+d^2/n))=o_d(1)$ from the
coefficient of $(\phi F)^2$. Each birth belongs to at most
$d+1$ stars. Consequently
\[
 \tfrac\ell5\pi_w[(\phi F)^2]\le
 \frac{8d\lambda(d+1)}n\cD_{w,V}(F)+4d\lambda\Delta_*^2\pi_w[F^2].
\]
Multiply by $\lambda_w\nu(w\text{ available})$ and sum using
\eqref{eq:trace}. Since $\phi=1$ for $m_0\ge L_0+K$, this gives
\begin{equation}\label{eq:global}
 U_*:=\nu\sum_w\lambda_wG_w^2\1_{\{m_0\ge L_0+K\}}
 \le O_{C_0}\left(\frac{d^7}{n^2\ell^4}\mathsf E+
                  \frac{d^2}{n\ell^2}\mathsf H_\infty\right).
\end{equation}
On $m_0>L_0+K+1$ use \eqref{eq:spatial} with $a=\lambda$.
Changing a filling of $B_2(v)$ changes $m_0$ by $O(d^4\lambda/n)<1$.
Thus the exterior event that some filling exceeds $L_0+K+1$
implies $m_0\ge L_0+K$ on every filling. By \eqref{eq:z},
\[
 \nu\sum_v z_v^2\1_{\{m_0>L_0+K+1\}}
 \le C U_*+C\lambda\sqrt\ell\,\mathsf H_2 .
\]

\subsection{Sufficient backgrounds with bounded mean}
Now assume the background is sufficient and $m_0\le L_0+K+1$.
The variance among vertices
of $(A_G P^0)_v$ is at most $C^2\lambda m_0=O(1)$ by \eqref{eq:graph}.
A positive fraction of sites therefore have activity at least
$c_2/\ell$, lie in $T$, are vacant and have
$(A_GP^0)_v\le L_0+O(1)$. Indeed the occupied set is independent and
contains at most $4n\ell/d$ sites. By \eqref{eq:lower} these sites
satisfy $P_v\ge c\ell/d$. Apply \eqref{eq:graph} to their indicator.
Outside a set $X_0$ of $O(n/d)$ vertices we have
$(A_G P)_v\ge c'\ell$, so $M_v\ge c'\ell$ on $T\setminus X_0$ by \eqref{eq:row}.
There $w_v'=\sqrt\ell$, and both $p_v$ and $p_v(A_Gp)_v$ are at most
$\lambda/\sqrt\ell$. Hence by \eqref{eq:spatial} the induced edges
cost only $o_d(1)\sum z_v^2$. The edges meeting $X_0$ admit an
orientation with outdegree $o_d(\ell)$ by \sectionref{sec:graphs}.
Use \eqref{eq:orient} with $a=\lambda$ there for the same error.
Restore the denominators and use \eqref{eq:z}. Together with
\eqref{eq:global} and the coarse bounds, this proves \eqref{eq:targetHC}
and Lemma~\ref{lem:sign}.

%% file: mixing/sweep.tex
% !TeX root = ../main.tex
\section{How to test the vertex selected by a move}\label{sec:sweep}

The estimates of \sectionref{sec:emp} concern the fraction of vertices
with a short list. That fraction could carry most of the energy of the moves.
We show that such concentration forces large mixed differences.
\begin{lemma}\label{lem:list}
There are weights $0\le w_{xy}\le1$ depending only on the free
and ambient graphs and the fixed parameters. They equal one
through ambient distance two, have row sums $O(d^2)$ and satisfy
under \eqref{eq:sub}
\begin{equation}\label{eq:list}
 1\le C_*(S+H_w)+o_d(1).
\end{equation}
The constant $C_*\ge1$ may depend on $\kappa,\eps,K_0$ in the window
and is absolute above it. Also, for $\mu'$ as in \eqref{eq:ordinary}
and every free vertex $x$,
$\mu'(a_x<m)\le o_d(1)$.
\end{lemma}

We adapt \JS, Section~10. First test a vertex whose neighbours
usually have long lists. To handle a vertex surrounded by short
lists, we trace failed predictions back to a few types of rare
events. We iterate the predictions while keeping each actual
resampling within two levels. Thus the recursion can revisit a
vertex and requires no large tree neighbourhood. Throughout these tests and \sectionref{sec:weights}
distances are in the free graph $G[U]$, with balls $B_j^f$.

There are two versions of the test. For a move with fixed $\zeta$
use its environment law $\mu_\zeta$, lists of lengths $p_v$, and
function $F$. Restore $p_x=a_x$ as in \sectionref{sec:forms}. This can only
decrease the count of short lists. The distinguished vertex $x$ is
never updated.
For the second assertion use the state law $\mu'$, put $p_v=a_v$
and take $F=1$, again with $x$ fixed during the tests. Expectations
below include the initial law and the randomness of the test.
Every update preserves that initial law, including in the state
version where we never need to condition on the value at $x$.

\subsection{Terminal sites}
Put $D_1=d/\ell^3$ and $D_0=D_1/2$. Using free neighbours, define
\[
 T_0=\{v:p_v<m\},\quad
 T_i=\{v:|N(v)\cap T_{i-1}|>D_1\}\quad (1\le i\le j_*),\quad
 T=\bigcup_{i=1}^{j_*} T_i .
\]
A terminal site is one in $T_0\setminus T_{j_*}$. Let $P_0$ be the sites with at least $D_0$
terminal neighbours. On $|T_0|\le2n/\ell^{10}$ we have
$|T|=O(n/(d\ell^4))$. Indeed apply \eqref{eq:graph} to the
indicator of each set extended by zero. Its size decreases by
a factor $O(\ell^6/d)$ per iteration. Every $v\in T\setminus P_0$
has at least $D_0$ neighbours in $T$. For $v\in T_1$ this uses
$T_0\setminus(T_0\setminus T_{j_*})\subseteq T_{j_*}$.

\subsection{Two local experiments}
For each free vertex $g$ choose an optional free
parent $p$, meaning one particular neighbour held fixed.
Let $A(g,p)$ be the free neighbours of $g$ after omitting $x$,
the parent if present, and the endpoints of any edge within the
neighbourhood. This is an independent set. The closed prescription excludes
fewer than $h$ colours per site, and the move or extra bans
exclude at most two more. For a neighbour $j$ let
$Y_j=N_f(j)\setminus\{g\}$ where $N_f$ denotes free neighbours.

In a breadth-first tree of $B_2^f(g)$ discard directions from $g$
containing an endpoint of a non-tree edge. From $A(g,p)$
retain only undiscarded children $j$ with $x\notin Y_j$. Write
$C(g,p)$ for these children. Only a bounded number of neighbours are lost. The ball has at
most five extra edges and $g,x$ have at most two common neighbours
when distinct. If $g=x$, the sets $Y_j$ already exclude $x$. The retained $Y_j$ are disjoint, their union is independent
and avoids $g$ and its neighbours, and $A(j,g)=Y_j$. All these
choices are fixed before seeing the colours.

The first experiment redraws at $A(g,p)$. The second redraws instead
at $\bigcup_{j\in C(g,p)}Y_j$. In either case use independent
conditional uniform draws at sites with list length at least
$0.01\ell$ in the window and at least $m$ above it. At shorter
lists keep the old colour. The two experiments are indexed by
distance. They may be used separately. Each gives a product projection
conditional on the exterior of the independent set and the colours
at the skipped sites. In particular each preserves the initial law.

Above the window a terminal $g$ has at most $D_1$ short neighbours.
The chance its list is short after the first experiment is at most
$d^{-c'}$ for $c'=10^{-6}$, by the coupon lower tail.
Indeed the
conditional mean is at least
\[
 q'\exp\left(-\frac d{q'}\frac m{m-1}\right)\ge M/2\ge 4m,\qquad
 q'=q-D_1-O(\ell).
\]
Here $d/q'-d/q=o_d(1)$ and the additional loss in the exponent
is at most $2/\kappa$. Call this prediction of shortness with
probability at most $d^{-c'}$ the event $R_1(g,p)$ above the window.

\subsection{A coupon calculation inside the window}
For the local experiment use the atom bound $A/\ell$ and a skip
bound $d^{-c}$ with $A=100$ and $c=c'$. Let
\[
 (v_0,v_1,v_2,v_3,v_4)=(3.345,2.67,1.91,1.31,0.97),
 \qquad z(v)=e^{-v/2}/2.
\]
We give the calculation once, allowing preliminary random choices
at the children. At a fixed root, suppose good children independently
produce random vectors $(h_{ji})_{i=1}^q$. Each is the conditional
probability vector of its next output, or the zero vector for a skip.
Suppose each skip has probability at most $d^{-c}$, nonzero entries
are at most $A/\ell$, and
\[
 p_{ji}=\E h_{ji},\qquad \sum_{j,i}p_{ji}^2\le vd/\ell,
 \qquad 0\le v\le v_0.
\]
The outputs will be independent conditional on the preliminary data.
All other neighbours together with the fixed bans may remove up to
$5D_1+O(\ell)$ labels. A skipped good child also removes its fixed label.
Given the vectors write
\[
 X_i=\prod_j(1-h_{ji}),\quad W_i=\E X_i=e^{-t_i},\quad
 t_i=-\sum_j\log(1-p_{ji}).
\]

After deleting labels as above, write $Z=\sum_i X_i$ on the remaining
labels, the conditional mean number of choices. Except on an event
of preliminary probability at most $\exp(-d/\ell^{10})$,
\begin{equation}\label{eq:cap}
 Z\ge(z(v)-o_d(1))\ell,\quad
 \sum_i X_i^2\le (1+a)Z-(z(v)-o_d(1))\ell,\qquad a=\ell^{7/2}/d ,
\end{equation}
where both sums use the same retained labels.
The truncation at $a$ makes the estimate simultaneous over the
additional deletions. This permits the other neighbours to have
arbitrary output laws.

\begin{proof}
Taylor expansion gives $\sum_i t_i\le qR$ for
$R=(d/q)(1+v/(2\ell(1-A/\ell)))$. Take
$L_i=e^{-R}(1+R-t_i)_+$. The tangent bound gives
$L_i\le W_i$ and
$\sum_i L_i\ge q e^{-R}\ge(z(v)-o_d(1))\ell$.
In the window $e^{-R}=O(\ell^2/d)$, so $L_i=O(\ell^3/d)$.
Whenever $L_i>0$, $t_i\le R+1$, and independence gives
\[
 \E X_i^2/W_i^2
 \le\exp\left((2A/\ell)\sum_j p_{ji}\right)\le C
\]
by $\E h_{ji}^2\le (A/\ell)p_{ji}$. Since $L_i\ell^{1/4}\le a$,
\[
 \E\min(X_i,a)
 \ge L_i\E\min(X_i/W_i,\ell^{1/4})
 \ge L_i(1-C\ell^{-1/4}).
\]
Here we used $\min(s,b)\ge s-s^2/b$ for $s\ge0$.

The function $\min(e^t,a)$ is $a$-Lipschitz. Changing one child's
vector changes $\sum_i\min(X_i,a)$ by at most $4a$, since the two
vectors have $\ell^1$ distance at most two and $\log(1-h)$ has
derivative of magnitude at most two here. A downward deviation of one
costs at most $\exp(-\Omega(d/\ell^7))$ by bounded differences.
By the binomial tail, the number of skips is at most $D_1$ except
with probability $\exp(-\Omega(d/\ell^2))$. Deleting any
$6D_1+O(\ell)$ labels costs at most $O(\sqrt\ell)$ in the truncated sum.
Now use $x^2+\min(x,a)\le(1+a)x$ for $0\le x\le1$ and sum over
the remaining labels. This proves both bounds.
\end{proof}

For the marked-site test, given \eqref{eq:cap}, the probability of having fewer than
$(1-\ell^{-1/4})Z$ choices at the root is at most
$\exp(-\Omega(\sqrt\ell))$ by the coupon lower tail in \JS,
Section 2. The chance of fewer than $0.01\ell$ is at most $d^{-c'}$
since $z(v)>0.093$. Consequently, after redrawing the root with the
same skip rule, the squared Euclidean norm of its output law,
including skips, is at most
\[
 (1+o_d(1))\frac{\sum_i X_i^2}{Z^2}+o_d(1/\ell)
 \le\frac{1+o_d(1)}{4z(v)\ell}.
\]

Indeed the contribution to the probability of output $i$ on the
large-list event is at most $X_i/((1-\ell^{-1/4})Z)$, and the rest
has total mass $o_d(1/\ell)$. The last inequality maximises the
ratio given \eqref{eq:cap}. These bounds persist on averaging over
the other neighbour outputs by convexity. For $s=1,\dots,4$ the values
$1/(4z(v_{s-1}))$ are bounded above by $2.663$, $1.900$, $1.300$ and
$0.963$, respectively, each strictly below $v_s$. Finally $z(v_4)>0.307$ gives probability
at most $d^{-c'}$ of fewer than $0.30\ell$ choices by the same
coupon bound. In the deterministic case with no skips among good
children the calculation of \eqref{eq:cap} holds without exceptions.

%% file: mixing/levels.tex
% !TeX root = ../main.tex
\section{A deterministic recursion for short lists}\label{sec:levels}
Work first inside the window. Each prediction below is a function
of the current colouring. No experiment need be run along an entire
path of the recursion.

At $(g,p)$ with $g\ne x$ and $1\le s\le4$, let $R_s(g,p)$ mean
that after the first experiment and then a redraw of $g$ itself,
the predicted chance of skipping $g$ is at most $d^{-c'}$ and
the squared norm of its output law is at most $v_s/\ell$.
Let $R_5(g,p)$ mean that after the first experiment alone the chance
of a short list at $g$ is at most $d^{-c'}$. This last test is
defined also at $x$. At the base,
\[
 g\notin T_1\quad\Longrightarrow\quad R_1(g,p)\qquad(g\ne x).
\]
Indeed at most $D_1$ neighbours have short lists. Each other retained
child redraws uniformly with squared norm at most $1/(0.30\ell)$,
so the deterministic coupon calculation applies with $v=v_0$.

\subsection{The only exceptional events}
Here $p$ is absent or a free neighbour of $g$.
For $2\le s\le5$, with $g\ne x$ unless $s=5$, define
\[
 E_s(g,p)=
 \big\{|\{j\in C(g,p):R_{s-1}(j,g)\text{ fails}\}|\le sD_1\big\}
 \cap\{R_s(g,p)\text{ fails}\}.
\]
We claim that under the second experiment at $(g,p)$, on every fibre,
\begin{equation}\label{eq:rare}
 \pr(E_s(g,p)\mid\text{fibre})\le\exp(-d/\ell^{10}).
\end{equation}
Fix the exterior of the second level and the skipped colours there.
For $j\in C(g,p)$ the first experiment at $(j,g)$ averages exactly
the active sites of $Y_j$. All its other relevant data are fixed.
Indeed the other $Y_{j'}$ are disjoint from $Y_j$ and have no edges
to it, and every neighbour of $j$ is either $g$ or in $Y_j$.
Thus $R_{s-1}(j,g)$ is constant on this fibre.

When the first part of $E_s$ holds, call the passing retained children
good. Their prospective distributions in the first experiment at
$(g,p)$ are independent random vectors under the second experiment.
Set a vector to zero if its child will skip. Otherwise it is uniform
on a list of size at least $0.01\ell$. By the child predictions, each
skip has probability at most $d^{-c'}$, and the squared norm of each
averaged vector is at most $v_{s-1}/\ell$ since zeroing only removes
probability mass. The other neighbours and all fixed bans cost at most
$sD_1+O(\ell)$ labels. Apply \eqref{eq:cap} and the consequences that
follow it. The bound is uniform over those excluded labels, so after
the preliminary draws we may condition on the other neighbour outputs.
This proves \eqref{eq:rare} without conditioning on membership in $T_s$.

\subsection{Following the failed predictions}
Let $B_s(g,p)$ indicate $g\notin T_s$ and failure of $R_s(g,p)$.
Thus $B_1=0$ and for $2\le s\le5$,
\[
 B_s(g,p)\le \1_{E_s(g,p)}
     +D_1^{-1}\sum_{j\in C(g,p)}B_{s-1}(j,g).
\]
Indeed if $B_s=1$ and $E_s$ fails, there are more than $sD_1$ failures among
the children, of which at most $D_1$ are in $T_{s-1}$.
Follow the retained directions from $(g,p)$ for $k$ steps, each
predecessor becoming the new parent. Write $\cP_k(g,p)$ for the
resulting walks with endpoint and parent $(w,b)$, taking $(g,p)$
at length zero. The recursion is pointwise and permits repeated
vertices. Since the mark is never a child, all tests are defined.
We obtain
\begin{equation}\label{eq:terminal}
 \1_{\{g\text{ terminal}\}}\le
 \1_{\{p_g<m,\,R_{j_*}(g,p)\}}+
 \sum_{k=0}^3D_1^{-k}\sum_{\cP_k(g,p)}\1_{E_{5-k}(w,b)} .
\end{equation}
Above the window use $j_*=1$ and omit the walk sum by the one-step
bound. In the window the walk coefficients sum to at most
$\sum_{k=0}^3(d/D_1)^k=O(\ell^9)$. The first event in
\eqref{eq:terminal} has probability at most $d^{-c'}$ on each
first-experiment fibre since $R_{j_*}$ is constant there.

\subsection{A uniform estimate for a centre with many terminal neighbours}
At $z$ use no parent. Let $A_z$ be the event that at least
$h_0=\ceil{D_0/4}$ children $u\in C(z,\varnothing)$ have short lists
and satisfy $R_{j_*}(u,z)$. The second experiment at $z$ is the product of the
first experiments at \emph{all} retained children. The predictions are fixed on the fibre. For each passing child,
its short-list event depends only on the redraws of its own
$Y_u$. These sets are disjoint, so the events are independent. Thus
\[
 \pr(A_z\mid\text{fibre})\le\binom d{h_0} d^{-c'h_0}
        \le \exp(-\Omega(d/\ell^2)).
\]
When $z\in P_0$ and $A_z$ fails, at least $D_0/2$ retained terminal
children fail their prediction since only a bounded number of children
were omitted. Apply \eqref{eq:terminal} to each of these failures.
Thus for each $z$ there is a deterministic list of events and
nonnegative coefficients, depending on the graph and the marked
location, such that
\begin{equation}\label{eq:centre}
 \1_{\{z\in P_0\}}\le\sum_a l_{za}\1_{E_{za}},\qquad
 \sum_a l_{za}=O(\ell^{12}).
\end{equation}
Use $A_z$ with coefficient one and the walk terms in
\eqref{eq:terminal} for every retained child multiplied by $2/D_0$.
Above the window only $A_z$ is needed. Each event has conditional
probability at most $e^{-L_*}$, $L_*=d/\ell^{10}$, under its
\emph{own} projection. Each projection uses at most $d^2$ sites in
$B_6^f(z)$. Let $Y_{za}$ be this set before skipping short lists.

\subsection{Testing an event against a squared field}
For each event of conditional probability at most $e^{-L_*}$
under its projection on $Y$, use $(L_*/2)\1_E$ in the entropy
variational inequality conditional on the fibre. Integrating yields
\begin{equation}\label{eq:rare-cost}
 \E[F^2\1_E]\le \frac{2e^{-L_*/2}}{L_*}\E F^2
      + C_\kappa\frac{\ell^{11}}d\cD_{\zeta,Y}(F).
\end{equation}
Indeed the conditional entropy of $F^2$ costs at most $C_\kappa\ell$
times the sum of site forms by the same product inequality as in
\sectionref{sec:forms}. Above the window $p_y s_y\ge1/2$ on
updated sites, so the constant is absolute. The expectation is for
the original environment law, or the ordinary law with $F=1$ and
all form terms zero. The first event of \eqref{eq:terminal} uses
the simpler bound $2d^{-c'}\E F^2+C_\kappa\cD_{\zeta,A(g,p)}(F)$
by subtracting the conditional mean and using product variance.

At $x$ take no parent. Using \eqref{eq:terminal}, we can now bound
$\E[F^2\1_{\{x\text{ terminal}\}}]$ by $o_d(1)\E F^2$ and a weighted
sum of single-site costs. After taking out $C_\kappa$ the first
experiment uses weight one on neighbours. The sum over walks has
weight at most $O(\ell^{20}/d)$ at any site, even if every projection
uses it, and total weight at most $O(d\ell^{20})$. These bounds use
the graph alone and apply under every feasible prescription.

%% file: mixing/weights.tex
% !TeX root = ../main.tex
\section{Testing distant sites without distant derivatives}\label{sec:weights}
A vertex can belong to $T_{j_*}$ even if there is no nearby centre
with many terminal neighbours. We assign weights to distant
centres. We need two properties at once. A local test may change a weight by a polynomial factor, which
its exponentially small failure probability can absorb. This
argument fails for changes in the field $F$ itself. For these we
use the small norm of the matrix of long walks.

\subsection{Weights and their sensitivity}
For any $T\subseteq U$ with $|T|\le n/d$ put
$t_v=1$ on $T$ and $t_v=d^{-3}$ elsewhere. With $A_f$ the free
adjacency matrix define
\[
 L=\frac8{D_0}\operatorname{diag}(t)A_f\operatorname{diag}(t),
 \qquad Z=(I-L)^{-1},\qquad m_z^x=\frac{Z_{xz}}{\sum_y Z_{xy}} .
\]
We distinguish the matrix $Z$ from the scalar coupon mean used above.
By \eqref{eq:graph},
$\norm{A_f[T,T]}_{\rm op}\le 1+C\sqrt d$. The terms
touching $T^c$ add at most $3d^{-2}$ before scaling. Thus
\[
 \norm L_{\rm op}\le\rho=C'\ell^3/\sqrt d,\qquad
 Z=\sum_{s\ge0}L^s,\qquad
 0\le m_z^x\1_{\{\dist_f(x,z)>j\}}\le
       \left(\sum_{s>j} L^s\right)_{xz}.
\]
Here $\dist_f$ denotes free distance. The last matrix has norm
at most $\rho^{j+1}/(1-\rho)$. The comparison is entrywise and
uses the identity term in the row sum.

When $T$ is the set from \sectionref{sec:sweep}, each row of $L$
sends at most $8d^{-2}/D_0$ to $T^c$ and each row in
$T\setminus P_0$ sends at least eight to $T$. Using $Z=I+ZL$
and dividing by the row sum gives
\begin{equation}\label{eq:mass}
 \sum_{z\in P_0}m_z^x\ge 1-8d^{-2}/D_0-1/8\ge1/2
                    \qquad(x\in T).
\end{equation}
Indeed the $T^c$ part has no identity contribution, while
$8\sum_{z\in T\setminus P_0} Z_{xz}\le\sum_y(ZL)_{xy}$.

An edit to $T$ within any free ball of radius twelve, with both
sizes admissible, changes any nonzero $m_z^x$ by a factor at most
$d^{C_0}$ in either direction, where $C_0=350$ suffices.
Zeros correspond to distinct components and are unchanged.
Indeed all entries of $Z$ are at most two by the norm bound.
Between two points in the edit ball they are at least $d^{-168}$
by a path through its centre of length at most $24$, each step
having weight at least $d^{-7}$. Split walks meeting the ball at
their first and last visits to it. For fixed entry and exit points
the sum of the intervening walks is precisely the corresponding
entry of $Z$, since excursions are allowed. The incoming and
outgoing steps each change by at most $d^3$. This also covers
walks starting or ending inside the ball, with the corresponding
step absent. Walks missing it are unchanged. The entrywise factor
is at most $d^{175}$, giving the claimed factor after normalisation.

\subsection{Paying for a fractional set of nearby pairs}
Let $\cJ=\{|T_0|\le2n/\ell^{10},\ x\in T_0\cap T_{j_*}\}$.
Since $x\in T$ here, \eqref{eq:mass} and \eqref{eq:centre} give
\begin{equation}\label{eq:weightedtest}
 \tfrac12\E[F^2\1_\cJ]
 \le \sum_{z,a} l_{za}\E[F^2\1_\cJ m_z^x\1_{E_{za}}].
\end{equation}
Set the multiplier to zero off $\cJ$. Split the sum at free
distance $32$ from $x$. Define the deterministic matrices
\[
 D=(8/D_0)A_f,\qquad W_a=2\sum_{i=0}^{2a+1}D^i\qquad(a=12,32).
\]
For $\dist_f(x,z)\le a$ we have $Z_{xz}\le(W_a)_{xz}$ for
every admissible $T$. Indeed $L\le D$ entrywise. The tail after
length $2a+1$ has norm at most $2\rho^{2a+2}=o_d(d^{-a})$,
whereas a shortest path alone contributes at least $d^{-a}$ to
the sum of powers of $D$. Both the maximum row sum and the operator
norm of $W_a$ are at most $2\sum_{i=0}^{2a+1}(16\ell^3)^i
=O(\ell^{6a+3})$ by symmetry.

For nearby $z$ use $W_{32}$ in \eqref{eq:weightedtest}, drop $\cJ$
and apply \eqref{eq:rare-cost} to each event separately.
The first term then costs $o_d(1)\E F^2$. After taking out $C_\kappa$,
the resulting coefficient of the derivative at $y$ is bounded by
\[
 \frac{\ell^{11}}d\sum_{z:\,\dist_f(x,z)\le32}
 (W_{32})_{xz}\sum_a l_{za}\1_{\{y\in Y_{za}\}} .
\]
This is $O(\ell^{218}/d)$ at every site, with sum $O(d\ell^{218})$
since $|Y_{za}|\le d^2$. Both bounds are uniform. In particular one
does not have to pay for a full ball of radius $32$.

\subsection{Distant centres}
Fix $z$ at distance greater than $32$ and one event $E_{za}$.
Start in stationarity and apply the event's own projection. Write
$Q_{za}=\1_\cJ m_z^x\1_{E_{za}}$, so that the corresponding term
inside the sum in \eqref{eq:weightedtest} is
$\E[F_{\rm end}^2 (Q_{za})_{\rm end}]$. We first bound its version
with $F_{\rm start}^2$ instead.

The projection changes at most $d^2$ sites in $B^f_6(z)$.
Thus $T_0$ can change on at most $2d^3$ sites, and $T$ changes
only inside $B^f_{12}(z)$. If the final $\cJ$ holds then throughout
the experiment $|T_0|\le3n/\ell^{10}$, so $|T|\le n/d$ by the same
spectral estimate. The weights at the start therefore dominate those
at the end up to $d^{C_0}$. With starting weights zero for inadmissible
sizes, this comparison also holds when the final multiplier vanishes.
Condition on the start, use the uniform probability bound for each
event and sum the starting row. This costs at most
\[
 C\ell^{12}d^{C_0}e^{-L_*}\E F^2=o_d(1)\E F^2.
\]
This finishes the distant estimate for $F=1$.

For a move, realise the projection by individual updates in a
fixed order, counting skips as identities. Each step is reversible
under $\mu_\zeta$. We must bound the expectation of the end
multiplier times
\[
 |F_{\rm end}^2-F_{\rm start}^2|
 \le\sum_{\rm steps}
       |F_{\rm before}^2-F_{\rm after}^2|.
\]
For these terms the factor $d^{C_0}$ would be too large.

\subsection{Retaining the middle of each walk}
Complete the environment at either colour of the marked move at
$x$, at either endpoint of a step. Call the resulting ordinary
colouring $\sigma$. Let $T^\circ(\sigma)$ be computed with
the ordinary free list lengths $a_v$ there, without the extra
ban from the marked move. Write $L^\circ$ for its matrix $L$.
We claim
\begin{equation}\label{eq:compare}
 (Q_{za})_{\rm end}\le V_{xz}(\sigma),\qquad
 V=W_{12}D\left(\sum_{s\ge13}(L^\circ)^s\right)D W_{12},
\end{equation}
taking $V=0$ for an inadmissible $T^\circ$.
Indeed the additional edit affects $T_0$ only at neighbours of $x$
and $T$ within $B^f_6(x)$, so the same size argument applies.
Outside the two balls $B^f_6(x)$ and $B^f_{12}(z)$ membership in
$T$ is unchanged. Bound the normalised entry by $Z_{xz}$ at the end.
In each walk from $x$ to $z$, take the first visit to the second ball
and the last visit to the first ball before that visit.
Between them there are at least $33-6-12=15$ steps. Bound the two
boundary steps by $D$. The intervening steps have unchanged weights.
Summing prefixes and suffixes without restrictions costs at most
$W_{12}$ at each end, since their endpoints are in the respective
balls. This proves \eqref{eq:compare}.

\subsection{Counting the four corners}
For a nontrivial update at $y\in B_6^f(z)$ write $c,i$ for the
two colours of the marked move at $x$ and $j,b$ for those of the
update at $y$. Since $x,y$ are nonadjacent, the four colourings
$\sigma^{uv}$ with $u\in\{c,i\}$ and $v\in\{j,b\}$ are legal with
the same rates at both sites. Write $g_x^{uv},g_y^{uv}$ for the
increments from that corner to the opposite colour in each coordinate.
Then
\[
 (Q_{za})_{\rm end}|F_{\rm before}^2-F_{\rm after}^2|
 \le s_x\sum_{u,v} V_{xz}(\sigma^{uv})|g_x^{uv}|\,|g_y^{uv}|.
\]
Indeed the difference of the two $x$ increments is the difference of
the two $y$ increments. Use the difference of squares and note that
each absolute increment is unchanged when its own edge is reversed.
Each resulting product uses a single corner, where \eqref{eq:compare}
applies.

Drop all remaining restrictions from other steps. Before this step
the environment is stationary for the fixed mark. The transition
probability to $b$ is at most $C_\kappa s_y$ by the redraw threshold,
with an absolute constant above the window. Enlarge to all legal
pairs of changes. Uniformity and reversal at either site make the
four corner sums identical in the move brackets. At this common
colouring put $h_x^2=\frac12\sum_i s_xg_{x,i}^2$ with $h_x\ge0$.
Then $\sum_i s_x|g_{x,i}|\le\sqrt2h_x$ since $a_xs_x\le1$,
and likewise at $y$.
Each site is used
at most once per projection. Since $V$ is common to all the marks and
tests at this colouring and $\sum_a l_{za}=O(\ell^{12})$, summing
in the move brackets bounds the cost by
\[
 C_\kappa\ell^{12}\mu\sum_{x,z}h_x V_{xz}(\sigma)
                                     \sum_{y\in B_6^f(z)}h_y .
\]
The radius-six incidence matrix has norm at most $2d^6$. Thus this
is bounded by
\[
 C_\kappa\ell^{12}d^6\norm{W_{12}}_{\rm op}^2
  \norm D_{\rm op}^2\frac{\rho^{13}}{1-\rho}\,\mu\sum_xh_x^2
    =o_d(1)\cE ,
\]
since $d^6\rho^{13}=O(d^{-1/2}\ell^{39})$. There is no full
mixed cost in this estimate.

\begin{proof}[Completion of Lemma~\ref{lem:list}]
If $p_x<m$, either the empirical short-list count fails, $x$ is
terminal or $\cJ$ holds. For moves use Lemma~\ref{lem:emp},
\eqref{eq:terminal} and \eqref{eq:weightedtest} respectively.
Choose $w_{xy}=1$ through ambient distance two, including the
diagonal. This covers the first experiment at $x$. Elsewhere
use the sum of the coefficients from the terminal test and nearby
centres, after removing $C_\kappa$. They are $O(\ell^{218}/d)=o_d(1)$
per site with sum $O(d\ell^{218})=o_d(d^2)$ per row. The
distance-two ball adds $O(d^2)$ to the row sum. These weights
use only the graphs and the fixed parameters, so one choice works
for every feasible prescription of the colours on the pinned set. Lemma~\ref{lem:square} now gives
\[
 [F^2\1_{\{p_x<m\}}]\le C_\kappa(S+H_w)+o_d(1).
\]
On the complement $a_xs_x\ge1/(4\kappa)$ in the window and
equals one above. Recall $[a_xs_x F^2]=S$. This proves
\eqref{eq:list} with the stated constants. For the ordinary law
use \eqref{eq:ordinary} and the same tests with $F=1$. All the
difference terms then vanish, as required.
\end{proof}

%% file: mixing/finish.tex
% !TeX root = ../main.tex
\section{Completing the colouring argument}\label{sec:finish}

\begin{proof}[Proof of Proposition~\ref{prop:seq}(b)]
For every free vertex $x$, by Lemma~\ref{lem:list} and the uniform
one-site law,
\[
 \mu'(X_x=i)\le 1/m+\mu'(a_x<m)\le 1/2
\]
uniformly for sufficiently large $d$.
This holds also under any feasible additional bans allowed in
\eqref{eq:ordinary}. Given $i\in L_x$, no prescribed neighbour uses $i$.
Forbid $i$ at the free neighbours of $x$ one by one. The conditional probability of
avoiding $i$ at each next site is at least $1/2$, so feasibility
persists and all free neighbours avoid $i$ with probability at
least $2^{-d}$ under $\mu$. In that event $i$ is legal at $x$ and
has conditional probability at least $1/q$. This proves (b).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:seq}(c)]
Choose $\kappa$ sufficiently large for Lemma~\ref{lem:square} and
for the coefficient $\beta$ in Lemma~\ref{lem:sign} to be at most
$1/(64C_*)$ above the window. This is possible because the constant
in the signed bound and the coefficient $C_*$ in Lemma~\ref{lem:list}
are absolute there. Choose $K_0$ next, then $d$ sufficiently large
that this bound on $\beta$ also holds in the window. There $C_*$
is fixed before growing $d$. Use the weights in Lemma~\ref{lem:list}.
Since $H_w\ge H_2$, we get
$S+H_w\ge1/(2C_*)$ and
\begin{align*}
 B_w &\ge S/2+H_w/8-\beta(1+H_w)-o_d(1)\\
     &\ge (S+H_w)/16-\beta-o_d(1)\ \ge\ 1/(128 C_*)
\end{align*}
for sufficiently large $d$. Together with \sectionref{sec:paths} this
proves Proposition~\ref{prop:seq} and completes part (ii) of
the main theorem with the asserted coefficient.
\end{proof}

\lead{Scope.}
Each use of the conditional estimates starts from a closed set of
at most $\gamma n$ prescribed vertices. The argument gives no
guarantee for arbitrary boundary conditions or vertex-dependent
palettes.

%% file: mixing/degree.tex
% !TeX root = ../main.tex
\section{Degree dependence and the cost of accuracy}\label{sec:degree}
A test at one vertex
already precludes an absolute coefficient in either entropy
inequality near the transition. The argument leaves open the
dependence on $d$ in the leading mixing coefficient.

\begin{proposition}
On any nonempty graph admitting a proper $q$-colouring the coefficient of
\eqref{eq:LS} is at least $\log q$. Assume \eqref{eq:threshold}
and $d/q=\ell-2\log\ell+O(1)$. With high probability on the
random regular graph the entropy tensorisation coefficient is at
least $(1-o_d(1))\ell/\log\ell$.
\end{proposition}
\begin{proof}
Use the uniform law on ordinary colourings. For a site $v$ and
a name $i$ let $g=f^2=q\1_{\{X_v=i\}}$, with $f\ge0$. Then
$\Ent_\pi(g)=\log q$. Only $v$ contributes to the two denominators.
Since the conditional law at $v$ is uniform on $a_v$ choices,
the variance and entropy denominators are respectively
\[
 \pi[1-1/a_v\mid X_v=i]=\pi[1-1/a_v],\qquad
 \pi[\log a_v\mid X_v=i]=\pi[\log a_v]
\]
by symmetry. This proves the first bound.

For the second bound we need an upper bound on the mean legal
list size. We first show that almost all colour classes are large
enough to block most vertices. Write $I_i$ for the set of vertices
of colour $i$. At $W=\varnothing$ the generator $A$ has a uniform
spectral gap throughout \eqref{eq:threshold}.
Indeed $B_w(f)\le\norm{Af}^2$ and \eqref{eq:criterion} give
a gap at least $c/(1+K/n)\ge c/2$, since the space is connected
and $K=O(d^{5/2}\ell^{12})\le n$ for large $d$ and $n\ge d^6\ell$. Thus $\Var_\pi(|I_i|)\le 2n/(cq)$,
since the expected variance of the indicator at any one site
is at most $1/q$ and the rate multiplier is at most one.
The mean is $n/q$, so
\[
 \sum_{i=1}^q\pi\left(d|I_i|/n<d/q-1\right)
 \le 2d^2/(cn)=o_d(1).
\]

Now use the assumption $d/q=\ell-2\log\ell+O(1)$.
By \JS, Lemma~8.1 with the constant chosen for this window,
with high probability every independent set $I$ with
$d|I|/n\ge d/q-1$ has at most $Cn\ell^2/d$ vertices outside it
with no neighbour in it. Each legal choice other than a vertex's
own colour corresponds to adding it to one such class $I_i$,
or to a smaller class for which we use the trivial bound $n$.
Summing over classes gives
\[
 \frac1n\sum_v\pi[a_v]\le 1+Cq\ell^2/d+o_d(1)=O(\ell).
\]
For some $v$ Jensen's inequality therefore gives
$\pi[\log a_v]\le\log\ell+O(1)$. The one-vertex test at this
$v$ gives the result since $\log q=(1-o_d(1))\ell$.
\end{proof}

\input{mixing/uniform}

\subsection{Scope of the Lean proofs}\label{sec:lean}

The formal proofs cover both parts of the main theorem in
Section~\ref{sec:results} and identify the first connected palette
for typical degrees. The graph is uniform among simple labelled
$d$-regular graphs with $nd$ even. Each step of the chain updates
one uniformly chosen vertex.

\paragraph{Isolation and mixing}
For sufficiently large fixed $d$, \texttt{main153} gives the
exponential count simultaneously for all $q$ in the band with
$s\ge e^{-\ell^2/10}$. The convergence in distribution in
Corollary~\ref{cor:cycles} holds for each such $q$ separately.
For all $q$ satisfying~\eqref{eq:threshold}, the mixing proof gives
connectivity, \eqref{eq:LS}, \eqref{eq:ET} and the pointwise
relative error bound from every start. The result
\texttt{growing157} covers all $q\ge b$ uniformly for
$d^6\log d\le n$ with coefficient $O(d^3(\log d)^{11})$.
For $q>2d$ the conclusion concerns total variation.
The formalisation also covers the construction of an initial
colouring in Section~\ref{sec:sampler} and the accuracy of the
resulting sampler. It does not count machine operations.

\paragraph{The first connected palette}
For sufficiently large fixed $d$, \texttt{below157} proves the
conclusion we use from Jenssen and Schiller~\cite[Theorem~1.1]{JS}.
With high probability, simultaneously for all feasible $q\ge2$
with $d/q\ge L+1/10$, there are at least $q!$ components.
The proof extends the count of isolated colourings towards the
colourability threshold. Near that threshold it also uses the
frozen-core argument of \JS~\cite[Lemma~24.1]{JS}. A frozen core
is a nonempty set of vertices in which each vertex sees every
other colour on its neighbours in the set. No vertex of the core
can be the first to change colour, so the $q!$ permutations of
the colours give distinct components. This proof avoids a lower
bound on the total number of proper colourings.

Combining this result with the two tests, \texttt{transition157}
gives $q_{\mathrm{conn}}\in\{a+1,b\}$. For typical $d$,
\texttt{first157} gives the exact formula in the abstract.
When $b=a+2$, the status of $a+1$ remains open.

\paragraph{Reproducing the verification}
The \href{https://github.com/magnusmhalldorsson/entropy-random-restrictions/tree/main/optimal-mixing}{proof archive and verification guide}
include the sources and the replay logs.
On 31 December 2026 we rebuilt all 2,273 project modules from
source using Lean~4.34.1 and the pinned versions of the external
libraries. The kernel replayed the proofs in \texttt{Main153} and
\texttt{JSMain157} successfully. The axiom checks reported only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\subsection{A consequence for recolouring distance}
There is also a quick way to recover a linear diameter bound under
\eqref{eq:threshold}, now including the finer window.
For each fixed colouring let $F$ denote distance from it in the
graph of proper colourings, with an edge for one legal change.
By connectivity this distance is finite. The range of $F$
on each conditional fibre is at most one. If
$H(\lambda)=\log\pi[e^{\lambda F}]$, apply \eqref{eq:LS}
to $f=e^{\lambda F/2}$ to obtain
\[
 \lambda H'(\lambda)-H(\lambda)\le C_d n\lambda^2/4 .
\]
Indeed the conditional variance of $f$ is at most its mean
squared difference from its minimum on the fibre. Pointwise
that squared difference is at most $\lambda^2 f^2/4$ for either
sign of $\lambda$, by $1-e^{-x}\le x$ for $x\ge0$.

Integrating the derivative of $H(\lambda)/\lambda$ from zero
for $\lambda>0$, and doing the same for $-F$, gives
\[
 \log\pi[\exp(\pm\lambda(F-\pi[F]))]\le C_d n\lambda^2/4.
\]
Every colouring has mass at least $q^{-n}$. Hence both extremes
of $F$ are within $n\sqrt{C_d\log q}$ of its mean, by optimising
$\lambda$. This proves the diameter bound $2n\sqrt{C_d\log q}$.
At fixed degree this recovers the order in \JS\ for the
common part of the two ranges. The argument uses only the
functional inequality and gives no efficient procedure for finding
a shortest path.

%% file: mixing/uniform.tex
% !TeX root = ../main.tex
\subsection{The cost of additional accuracy}\label{sec:uniform}
For the chain in part (ii) use the entropy bound to reach constant
accuracy and the gap for the subsequent steps. In fact
there are absolute $c_0,C>0$ such that
\[
 c_0/n\le\operatorname{gap}(P)\le 1/n,\qquad
 (n-1)\log(1/\eta)\le t_\infty(\eta)
 \le Cn\big(d^3\ell^{11}\log n+\log(1/\eta)\big),
\]
where $t_\infty(\eta)$ is the first time when all pointwise relative
errors are at most $\eta$. For the lower bound on the gap use $n(I-P)\ge A$ as quadratic
forms, since each rate multiplier is at most one.
For the other direction a nonconstant function of one vertex has
only one nonzero conditional variance, bounded above in expectation
by its total variance. On a mean-zero eigenfunction with eigenvalue
at least $1-1/n$ the pointwise guarantee implies $(1-1/n)^t\le\eta$
by evaluating at a state maximising its absolute value.
This gives the lower bound.

For the upper bound use \sectionref{sec:mix} first at error $1/2$,
taking $k=O(d^3\ell^{11}n\log n)$ steps. Every density
$P^k g_\sigma$ is then within $1/2$ of one in $L^2(\pi)$.
Since $P$ is an average of orthogonal projections, its spectrum is
nonnegative. Thus for $j\ge0$,
\[
 \left|\frac{P^{2k+j}(\sigma,\tau)}{\pi(\tau)}-1\right|
 =|\av{P^kg_\sigma-1,P^j(P^kg_\tau-1)}|
 \le \tfrac14 e^{-c_0 j/n}.
\]
This proves the assertion and leaves the dependence of the
initial $n\log n$ term on the degree open.

%% file: isolation/frozen.tex
% !TeX root = ../main.tex

\section{Isolated colourings and their overlaps}\label{sec:lower}
We prove part (i) of the main theorem by counting pairs of isolated
colourings. Our question is how much the two colourings can agree
without reducing the exponential rate of the count. Independent
colourings give rate $2s$, while identical pairs have rate at most $s$.
The difference can be as small as $e^{-\ell^2/10}$. We first show that
every competing overlap other than independence must come from two
colourings that agree almost everywhere after relabelling.
Section~\ref{sec:matching} deals with these pairs at the precision
of the gap.

Fix sufficiently large $d$ and a palette $q$ with
$|r-L|\le1/10$ and $s\ge e^{-\ell^2/10}$. Only $n$ tends to
infinity in the graph limit. Recall $r=d/q$, $Q=q-1$ and
$\ell=\log d$. Put $M=q e^{-r}$ and $A=\log q-r/2$.
We have $M=(1/2+o_d(1))\ell\exp(L-r)$, hence
$0.44\ell\le M\le0.56\ell$. Write $p(t,k)$ for the probability
that $t$ independent uniform draws hit all $k$ names, so $p_0=p(d,Q)$.
For $0\le i,j\le2$ the estimate in \sectionref{sec:tangent} gives
\begin{equation}\label{eq:approx}
 \log p(d-i,Q-j)=-M+O(\ell^4/d),\qquad
 M\le A+O(\ell^4/d).
\end{equation}
Indeed the finite increment bounds there still apply with $d-i$
draws and $Q-j$ names. These shifts change the leading term by
$O(\ell^2/q)$. The second inequality uses
$s=A+\log p_0+O(\ell/q)>0$.

\lead{The overlap.}
In the pairing model each vertex has $d$ labelled stubs.
Two colourings give vertex types $a=(i,j)$ of proportions $x_a$.
We first optimise over real proportions with each colour occurring
on a fraction $1/q$ of the vertices in each colouring.
The overlap matrix $R$ is doubly stochastic. Write
\[
 R_{ij}=qx_{(i,j)},\quad S=\sum_{ij}(R_{ij}-1/q)^2,\qquad
 I=\KL{x}{\mathrm{Unif}([q]^2)} .
\]
We have $S=0$ at independence and $S=q-1$ for a permutation.
At a vertex of type $a$, read the types across its stubs as an
ordered word. Each letter $b$ must be compatible with $a$, written
$b\sim a$, meaning that both coordinates differ.
Isolation requires that the word hit every row and column of this
$Q\times Q$ table of compatible types.

Let $\pi_a$ be the distribution of valid words at source type $a$
and $v_a$ their mean letter frequencies. Then
$y_{ab}=x_a v_a(b)=x_b v_b(a)$ by reversal. By \JS~(71), the
expected count for this profile has exponential rate
\[
 \Phi=\mathcal H(x)+\sum_a x_a\mathcal H(\pi_a)-\tfrac d2\mathcal H(y),
\]
where $\mathcal H$ is Shannon entropy. Let $w_a$ be $x$ conditioned
on compatibility with $a$. Ignore zero-mass sources and put
\[
 h_a=\norm{\sqrt{v_a}-\sqrt{w_a}}_2^2,\qquad
 \bar h=\sum_a x_a h_a,\qquad
 t_a(b)=\frac{\sqrt{v_a(b)w_a(b)}}{1-h_a/2}.
\]
Reversal gives $v_a(b)>0\Rightarrow w_a(b)>0$, so the denominator
is positive. Write $C_2(t)$ for the probability that $d$ independent
draws from $t$ hit all rows and columns. The splitting inequality
and compatibility bound of \JS~(72)--(73) give
\begin{equation}\label{eq:rate}
 \Phi-2s\le -I+\frac d2\log(1+S/Q^2)-\frac d2\bar h
              +\sum_a x_a\log(C_2(t_a)/p_0^2).
\end{equation}

\subsection{An entropy bound with a saving on small entries}
Call a cell of $R$ matched if its entry is at least $0.99$.
Such cells lie in distinct rows and columns, which we also call matched.
Let $N$ count entries at most $1/(2q)$ in unmatched rows and matched
columns. We claim for an absolute $c_6>0$ that
\begin{equation}\label{eq:rowoverlap}
 I\ge(\log q-O(q^{-1/2}))\, S/q+c_6N/q^2 .
\end{equation}
For a probability row $u$ of $R$ put $s_u=\sum_j(u_j-1/q)^2$.
On an unmatched row use that
\[
 \frac{z\log(qz)-z+1/q}{(z-1/q)^2}
   =\int_0^1\frac{1-t}{1/q+t(z-1/q)}\,\dd t
\]
is decreasing, with the removable value understood. Its value at
$0.99$ exceeds $\log q$ for large $q$. For $z\le1/(2q)$ the numerator
is at least $(1-\log 2)/(2q)$, leaving a surplus of at least $c_6/q$
after subtracting $(z-1/q)^2\log q$.

On a matched row write the maximum as $1-v$, with $v\le0.01$.
With $h$ denoting binary entropy we have $\mathcal H(u)\le h(v)+v\log q$ and
$1/2\le s_u\le(1-v)^2+v^2$ for large $q$. Hence
\[
 \log q-\mathcal H(u)-s_u\log q
 \ge v(1-2v)\log q-h(v)
 \ge v(\tfrac12\log q+\log v-1)\ge-q^{-1/2}.
\]
This also holds at $v=0$ by continuity. Averaging the bounds on the
rows gives \eqref{eq:rowoverlap}.

\subsection{Keep the exponential saving cell by cell}
For a table $t$ write $\alpha,\beta$ for its row and column marginals
and $\Delta=t-\alpha\otimes\beta$. Define
\[
 M_0=\sum_i(\sqrt{(q-1)\alpha_i}-1)^2+
       \sum_j(\sqrt{(q-1)\beta_j}-1)^2,\qquad
 N_*=\#\{(i,j):(q-1)t_{ij}\ge1/40\}.
\]
A line is good if its marginal times $q-1$ is within $q^{-1/8}$ of one.
Let $\mathcal D$ consist of the cells counted by $N_*$ on two good
lines with $\Delta_{ij}>0$.

We need the estimate \emph{inside the proof} of \JS~Proposition~19.1,
before its last simplification. We integrate the bound in \JS~(81)
separately for each large cell and keep the dependence on its mass.
This gives
\begin{align}
 \log\frac{C_2(t)}{p_0^2}
 &\le (1+O(\ell^4/q))
       \sum_{(i,j)\in\mathcal D}e^{-d(\alpha_i+\beta_j-t_{ij})}
       +O(\ell^7 q^{-3/2})N_* \label{eq:keep}\\
 &\hspace{15mm}+ O(\ell^2 q^{-3/4}) M_0
                     +O(q^{1/4})\norm{\Delta}_2^2 .\nonumber
\end{align}
The norm on matrix entries is Euclidean. We detail the use of
these estimates without a fixed positive margin in \JS~(69).
\begin{itemize}
\item The comparison in \JS~Lemmas~19.2--19.3 after excluding a few cells uses
$M=O(\ell)$ and a lower bound $q^{-5}$ on the probability
of covering any set of good lines. The latter follows there
from $\exp(-(2+o_d(1))M)$ up to a negligible Poisson tail.
By \eqref{eq:approx}, $M\le(1/2+o_d(1))\ell$, which suffices.
Their singleton count uses $e^{-r}=O(\ell/q)$.
Thus the marginal and linear estimates (75)--(79) still apply.
\item For $N_*\ge1$, after subtracting the linear term,
the error from negative cells is bounded there by
$O(d e^{-2r})(q^{-1/2}+(N_*+M_0)/q)$.
For positive cells below $1/(40(q-1))$ the sum is bounded by
$O(d e^{-2r})(\ell^4/q+d q^{1/40+o_d(1)}\norm\Delta_2^2)$.
Since $d e^{-2r}=O(\ell^3/q)$, both fit \eqref{eq:keep}.
For $N_*=0$ use their second derivative bound (80), which gives
no constant error.
\item On $\mathcal D$ let $t_{ij}(u)=\alpha_i\beta_j+u\Delta_{ij}$.
The exponential in \JS~(81) has derivative equal to the integrand
below. Thus
\[
 \int_0^1 d\Delta_{ij}\,e^{-d(\alpha_i+\beta_j-t_{ij}(u))}\,\dd u
 = e^{-d(\alpha_i+\beta_j-t_{ij})}(1-e^{-d\Delta_{ij}}).
\]
We drop only the factor $1-e^{-d\Delta_{ij}}\le1$. Bounding all
these cells by the same exponential would lose the saving we need
when $R_{ij}$ is close to one.
\end{itemize}

We now compare each retained term for $t=t_a$ with its entry of
$R$, using the original colour names to index the cell.
Since $w_{a,ij}=x_{(i,j)}/\sum_{b\sim a}x_b$ on compatible
entries and the denominator is $1-O(1/q)$,
\[
 (q-1)w_{a,ij}=R_{ij}+O(1/q).
\]
The unnormalised entries $(v_a w_a)^{1/4}$ lie between the
corresponding square roots, so normalising to unit length gives
$\norm{\sqrt{t_a}-\sqrt{w_a}}_2^2\le4h_a$.
In particular among $\mathcal D$
there are at most $O(q^{5/4}h_a)$ cells with
$|(q-1)t_{a,ij}-R_{ij}|>q^{-1/8}$. Each costs
$\Omega(q^{-5/4})$ in squared distance, since both scaled entries
are bounded. Their exponential summands are $O(e^{-r})$ by the
good marginal bounds and $t_{ij}\le\min(\alpha_i,\beta_j)$.

Let $S_0$ be the sum of $(R_{ij}-1/q)^2$ over cells with $R_{ij}<0.99$,
including such cells in matched rows. Set
\[
 S_* = S-\tfrac14\left(S_0+
                 \sum_{(i,j)\ {\rm matched}}(1-R_{ij})\right).
\]
Each cell contributes a nonnegative amount to $S_*$.
For every remaining retained cell $u=R_{ij}\ge1/100$ we have
\[
 e^{-d(\alpha_i+\beta_j-t_{ij})}
 \le e^{-r}(1+O(\ell q^{-1/8}))e^{-r(1-u)},\qquad
 e^{-r(1-u)}\le u^2
 \begin{cases}
  1/2,&u<0.99,\\
  u,&u\ge0.99 .
 \end{cases}
\]
Indeed the first case uses $e^{-r/100}=o_d(1)$ and the second
uses $-3\log u\le 4(1-u)$. Replacing $u^2$ by $(u-1/q)^2$
costs a relative $1+O(1/q)$. For a matched cell $(u-1/q)^2\ge1/4$.
The first term in \eqref{eq:keep} is therefore at most
\[
 e^{-r}(1+O(\ell q^{-1/8}))S_*+O(e^{-r}q^{5/4}h_a).
\]

\subsection{Summing the errors}
For $h_a\ge q^{-1/2}$ bound the entire log ratio by
$-2\log p_0=O(\ell)=o_d(d)h_a$.
For the other sources use the deterministic comparisons from
\JS~(83)--(84) and the truncation following them,
\[
 N_*=O(S+qh_a),\qquad
 \norm{\Delta}_2^2=O(S/q^2+q^{-1/2}h_a),\qquad
 \sum_a x_a M_0(t_a)=O(S/q+q\bar h).
\]
The last bound is for all sources. Substitution into \eqref{eq:keep}
and $q e^{-r}=M$ give
\begin{equation}\label{eq:coarse}
 \sum_a x_a\log\frac{C_2(t_a)}{p_0^2}
 \le \frac Mq S_*+O(\ell^2 q^{-1/8}+\ell^7 q^{-1/2}) S/q
              +o_d(d)\bar h .
\end{equation}
At independence ($S=0$) only the last error remains.
For $S>0$ the saving $S-S_*$ will locate the competing overlaps.

%% file: isolation/coarse.tex
% !TeX root = ../main.tex
\section{Only almost identical colourings need a finer estimate}\label{sec:coarse}
Each matched entry pairs a colour of the first colouring with a
colour of the second. Give the paired colours the same name and
complete the relabelling arbitrarily. An unmatched row then contributes
at most $1/q$ to the fraction of vertices where the colourings differ.
A matched row contributes exactly $(1-R_{ii})/q$. Thus $E/q$ below
bounds the fraction of disagreements. Here $b$ counts unmatched rows.
\begin{lemma}\label{lem:close}
Permute the columns of $R$ to put all matched entries on the diagonal.
Let $J=\{i:R_{ii}\ge0.99\}$, $\delta_i=1-R_{ii}$ for $i\in J$,
and $b=q-|J|$. If $\Phi\ge2s$ and $S>0$, then
\[
 E:=b+\sum_{i\in J}\delta_i\le q^{0.90}.
\]
\end{lemma}

\begin{proof}
Use $\log(1+S/Q^2)\le S/Q^2$ in \eqref{eq:rate}.
By \eqref{eq:rowoverlap} and \eqref{eq:coarse}, the coefficient of
$S/q$ after setting aside the saving $M(S-S_*)/q$ is at most
$M-A+O(\ell^2q^{-1/8})$. Thus \eqref{eq:approx} gives
\[
 \ell\left(S_0+\sum_{i\in J}\delta_i\right)+N/q
       \le C\ell^2 q^{-1/8} S.
\]
In particular $m=|J|\ge S-S_0\ge S/2$. Of the $bm$ cells in
unmatched rows and matched columns, those omitted from $N$ each use
more than $1/(2q)$ of the total off-diagonal mass $\sum_{i\in J}\delta_i$
of those columns. Hence
\[
 bm/q\le N/q+2\sum_{i\in J}\delta_i\le C'\ell^2 q^{-1/8} S.
\]
Divide by $m\ge S/2>0$ to bound $b$, and use $S\le q$ for the deficits.
Together they give $E=O(\ell^2 q^{7/8})\le q^{0.90}$.
\end{proof}

%% file: isolation/matching.tex
% !TeX root = ../main.tex
\section{The cost of a missing column}\label{sec:matching}

Suppose $\Phi\ge2s$ and $S>0$. Use the relabelling and notation of
Lemma~\ref{lem:close}. An error of the size in \eqref{eq:approx}
could exceed $s$. We therefore keep the \emph{exact} cost of covering
all rows, and ask how often a column is still missing.

Since $S=\sum_{ij}R_{ij}^2-1$, the tangent of
$\frac d2\log(1+S/Q^2)$ at $S=q-1$ has value
$-\frac d2\log(1-1/q)$ and slope $r/(2Q)$. Use this tangent in
\eqref{eq:rate}, weakening the slope to $r/(2q)$ since $S\le q-1$.
Writing $R_i$ for row $i$ and using $I=\log q-q^{-1}\sum_i\mathcal H(R_i)$ gives
\begin{equation}\label{eq:exact}
 \Phi-2s\le -s+
 \frac1q\sum_i\left(\mathcal H(R_i)
      -\frac r2(1-\norm{R_i}_2^2)\right)
 -\frac d2\bar h+\sum_a x_a\log(C_2(t_a)/p_0).
\end{equation}
The last term is nonpositive. Equalising two row probabilities at
a time shows that the chance of hitting all rows is at most $p_0$.
The entropy of a matched row is at most $h(\delta_i)+\delta_i\log q$,
and any other row costs at most $\log q$. Thus
$\sum_i\mathcal H(R_i)=O(\ell E+1)$ by
$h(v)\le v\log(\ee/v)\le 3v\log q+q^{-3}$. Consequently
\begin{equation}\label{eq:h}
 \bar h\le C(E+1)/q^2 .
\end{equation}

\begin{lemma}\label{lem:column}
Put $T=\sum_{j\in J}\min(1,r\delta_j)$. Under the preceding conditions,
\[
 \sum_a x_a\log(C_2(t_a)/p_0)
 \le -e^{-r}(0.99 b+0.45 T)+o_d(d)\bar h+q e^{-d^{1/4}}.
\]
\end{lemma}
\begin{proof}
Take $\theta=q^{-1/48}$. Use only sources $a=(i,i)$ with
$i\in J$, $\delta_i\le\theta$ and $h_a\le\theta^2/q$.
The omitted $x$-mass is bounded by
$E/q+E/(q\theta)+q\bar h/\theta^2=o_d(1)$ using $E\le q^{0.90}$
and \eqref{eq:h}. Indeed the largest of the three bounds is
$O(q^{-1/10+1/24})$. Fix such a source and put $t=t_a$, with row
and column masses $\alpha_j,\beta_j$ indexed by names other than $i$.

Both marginals are $(1+O(\theta))/q$ on each name and
$q t_{jk}=R_{jk}+O(\theta)$. For $w_a$ this follows by removing
row and column $i$, since both have off-diagonal mass $\delta_i\le\theta$.
For $t$ use $\norm{\sqrt t-\sqrt{w_a}}_2^2\le4h_a$,
which persists under taking marginals by the reverse triangle inequality.

\lead{The row left when a column is missed.}
Delete column $j$. Row $j$ loses its diagonal cell.
Write $m_j=\alpha_j-t_{jj}$ for its remaining mass and set
\[
 u_j=1-e^{-d m_j},\qquad U=\sum_{j\ne i}u_j.
\]
Thus $u_j$ is the chance of hitting the surviving part of this row
in a Poisson number of draws of mean $d$. Every off-diagonal entry
of $R$ is below $0.99$. Hence each row $k\ne j$ retains mass at
least $0.005/q$, as does row $j$ if unmatched. In particular
$u_j=1-o_d(1)$ for unmatched names. On matched rows use $u_j\le d m_j$.
Their total off-diagonal mass under $w_a$ is $O(E/q)$, so under $t$
it is $O(E/q+h_a)$ by the square-root bound. Hence
\[
 U\le b+O(d(E/q+h_a))=O(\ell q^{0.90}),\qquad
 e^{-r}U=O(\ell^2 q^{-1/10})=o_d(1).
\]

Let $D$ be the event that every row is hit and $B_j$ the event
that column $j$ is missed in $d$ independent draws. We claim
\begin{equation}\label{eq:one}
 \pr(D\cap B_j)/p_0\ge (1-o_d(1))e^{-r}u_j-e^{-d^{1/4}} .
\end{equation}
Indeed $\pr(B_j)=(1-\beta_j)^d=(1+o_d(1))e^{-r}$.
Given $B_j$, draw from the remaining cells with probabilities
renormalised by $1/(1-\beta_j)$. For a lower bound on row coverage
take a Poisson number of draws of mean $D_-=d-d^{2/3}$ and subtract
the probability of exceeding $d$ draws, at most $e^{-\Omega(d^{1/3})}$.
The renormalisation can only increase the independent Poisson means.

Before deleting the column the product of row hit probabilities
is $(1+o_d(1))p_0$. Indeed $D_-\alpha_k=r+O(\ell\theta+\ell d^{-1/3})$
uniformly. Summing $\log(1-x)=-x+O(x^2)$ with $x=e^{-D_-\alpha_k}$
gives
\[
 \sum_{k\ne i}\log(1-e^{-D_-\alpha_k})
 =-M+O\big(\ell^2(\theta+d^{-1/3})+\ell^2/q\big)
 =\log p_0+o_d(1).
\]
For $k\ne j$ the post-deletion means are at least $0.005D_-/q$.
Their total decrease is at most $D_-\beta_j=O(\ell)$, and the
derivative of $\log(1-e^{-x})$ on this range is
$O(e^{-0.005D_-/q})$. Thus the log product over these rows
decreases by $o_d(1)$. For row $j$ the new hit probability is
at least $(D_-/d)u_j$ by concavity. This proves \eqref{eq:one},
as the Poisson tail divided by $p_0$ is below $e^{-d^{1/4}}$.

\lead{Two missing columns.}
For distinct $j,k$ different from the source name,
\begin{equation}\label{eq:two}
 \pr(D\cap B_j\cap B_k)/p_0\le C e^{-2r}u_j u_k .
\end{equation}
The two columns are missed with probability $O(e^{-2r})$.
Condition on missing both columns. The draws are still independent.
For each $v\in\{j,k\}$ with $u_v<1/2$, choose a position at which
row $v$ must be hit. If $m_v=0$ then $D$ is impossible. Otherwise
$dm_v=-\log(1-u_v)\le2u_v$. The mass of that row after both
deletions is at most $m_v/(1-\beta_j-\beta_k)$, so summing over
distinct witness positions costs at most $4u_v$ per marked row.
For $u_v\ge1/2$ use $1\le2u_v$.

For each choice of positions we require only a hit at the specified
positions, with no restriction on earlier draws. The other positions
remain independent and must cover all $Q-2$ rows outside $\{j,k\}$.
Giving all their probability mass to these rows, equalising it and
allowing $d$ draws can only help. Thus their success probability is
at most $p(d,Q-2)=(1+o_d(1))p_0$ by \eqref{eq:approx}. This proves
\eqref{eq:two} even when a surviving row has arbitrarily small mass.

\lead{Summing over the sources.}
The pair correction is $O(e^{-2r}U^2)=o_d(1)e^{-r}U$.
Subtract the first two inclusion--exclusion terms for
$\pr(D\cap\bigcup_j B_j)$ from $\pr(D)\le p_0$ to get
\[
 \log(C_2(t)/p_0)\le -(1-o_d(1))e^{-r}U+q e^{-d^{1/4}}.
\]
For matched $j\ne i$ let $l_j$ be the squared distance of the
square roots of $t$ and $w_a$ on row $j$ off the diagonal.
The mass there under $w_a$ is at least $(\delta_j-R_{ji})/q$.
Thus $m_j\ge0.9(\delta_j-R_{ji})/q-10l_j$ by the triangle
inequality on square roots. Since $1-e^{-z}$ is concave
and $1$-Lipschitz for $z\ge0$,
\[
 u_j\ge (1-e^{-0.9})\min(1,r\delta_j)-rR_{ji}-10d l_j.
\]
Here $\sum_j l_j\le4h_a$. At source $(i,i)$ omitting row $i$
and summing the terms $rR_{ji}$ costs at most
$\min(1,r\delta_i)+r\delta_i$ since column $i$ has off-diagonal
mass $\delta_i$. Averaging with $x_{(i,i)}\le1/q$ costs at most
$(1+r)T/q=o_d(1)T$. The squared distances cost
$O(de^{-r})\bar h=o_d(d)\bar h$. Since $1-e^{-0.9}>0.45$,
the retained sources have mass $1-o_d(1)$ and $C_2(t_a)\le p_0$
elsewhere, this proves the lemma.
\end{proof}

\subsection{Paying for the row entropies}
On a matched row even the entropy alone fits the bound.
For $\delta_i\le1/r$ use $h(v)\le zv+\log(1+e^{-z})$ with
$z=0.12\ell^2$. This gives
\[
 \mathcal H(R_i)\le (z+\log q)\delta_i+e^{-z}
       \le0.14\ell\,r\delta_i+e^{-z}
\]
for large $d$ since $r/\ell\to1$. Otherwise use
$\log 2+0.01\log q\le0.02\ell$. Thus the matched rows contribute
at most $0.14\ell T/q+e^{-0.12\ell^2}$ to \eqref{eq:exact}.

For an unmatched row let $z_i$ be its largest entry and $v_i$ its
mass on matched columns. Partition the row into the largest entry,
the remaining matched columns and the remaining unmatched columns.
Its entropy is at most $\log3+(1-z_i)\log b+v_i\log q$ and
$\norm{R_i}_2^2\le z_i$. Since $\log b\le0.90\log q$ and
$\sum_{i\notin J}v_i\le\sum_{j\in J}\delta_j\le0.01T$ for $r\ge100$,
these rows contribute at most $(0.41\ell b+0.01\ell T)/q$.
If $b=0$ this step is empty.

Now $q e^{-r}\ge0.44\ell$, and
$0.44\cdot0.99>0.41$ and $0.44\cdot0.45>0.14+0.01$.
Substitute Lemma~\ref{lem:column} into \eqref{eq:exact} to obtain
\[
 \Phi-2s\le-s+e^{-0.12\ell^2}+q e^{-d^{1/4}}<0,
\]
a contradiction. Indeed, after division by $s\ge e^{-\ell^2/10}$,
the two error terms sum to at most
$e^{-0.02\ell^2}+q\exp(\ell^2/10-d^{1/4})=o_d(1)$.

If $S=0$, \eqref{eq:coarse} gives
$\Phi-2s\le-(1/2-o_d(1))d\bar h$ with no additive error.
Equality forces the independent overlap and $v_a=w_a$ everywhere.
Then $t_a$ is uniform on the compatible table. The row and column
sequences are independent, so $C_2(t_a)=p_0^2$. Equality in \JS~(72)
forces uniform valid words at each source. This proves uniqueness
at exact balance.

\subsection{Transferring the moment calculation}
We now use the proofs of \JS, Sections~21--23, beyond the fixed-margin
hypothesis of their Lemma~17.1. For one colouring at exact balance,
the same inequality (72) and maximality of uniform row coverage
force $v_a=w_a$ and uniform valid words at equality.

The last draw gives the exact identity
\[
 p_0-p(d-1,Q)=(1-1/Q)^{d-1}p(d-1,Q-1).
\]
Indeed the last name must be the only one still missing.
By \eqref{eq:approx}, the parameter in \JS~Lemma~21.1 satisfies
\[
 \theta_{\rm JS}=\frac{p(d-1,Q)/p_0-1}{q-2}
      =-(1+o_d(1))e^{-r}/(q-2).
\]
Their transition matrix $\mathsf T$ acts on ordered pairs of distinct
colours. From $(i,j)$ take a uniform word of length $d$ on the
alphabet excluding $j$, covering that alphabet and starting with $i$.
For second letter $k$, move to $(j,k)$. Write $\mathsf T_0$ for its
restriction to the mean-zero space under the uniform law on pairs,
stationary by symmetry. Its eigenvalues are roots of
$z^2+(1-\theta_{\rm JS})z/Q-\theta_{\rm JS}=0$ or have modulus
$|\theta_{\rm JS}|$. Hence
\[
 (d-1)(|\theta_{\rm JS}|+\rho(\mathsf T_0)^2)=O(\ell^2/q)=o_d(1),
\]
where $\rho$ denotes spectral radius. These are the positivity
and summability conditions in \JS~Lemmas~21.1--21.2.

Their local quadratic bound (88) holds without a balance constraint.
Outside its neighbourhood, uniqueness at exact balance persists
as a strict rate loss for some fixed tolerance on all class proportions.
Otherwise a sequence of tolerances tending to zero would give,
by compactness of the joint laws of source and word and continuity
of entropy, another maximiser at exact balance. Use a common
tolerance for both moments. Here $d\ge q+1$ gives spare word positions
for the lattice and cycle arguments. The tolerance and the rate loss
may depend on $d,q$.

%% file: isolation/number.tex
% !TeX root = ../main.tex
\section{The count of isolated colourings and its fluctuations}\label{sec:howmany}

Let $Y$ count all isolated colourings with labelled colours.
At fixed degree the short cycles contribute a random factor to
this count. With $\mathsf T_0$ from \sectionref{sec:matching}, put
\[
 \lambda_j=\frac{(d-1)^j}{2j},\qquad
 \delta_j=\operatorname{tr}(\mathsf T_0^j),\qquad
 D_0=\det(I-(d-1)\mathsf T_0)^{-1/2}.
\]
Here $\delta_j$ now denotes the cycle correction. Take the positive
square root. Indeed the real roots of the quadratic in
\sectionref{sec:matching} are negative, nonreal roots come in conjugate
pairs, and $(d-1)|\theta_{\rm JS}|<1$ controls the other eigenvalues.

\begin{corollary}\label{cor:cycles}
Fix sufficiently large $d$ and $q$ with $|r-L|\le1/10$ and
$s\ge e^{-\ell^2/10}$. Let $N_j\sim\Pois(\lambda_j)$ independently.
For a uniform simple $d$-regular graph as $n\to\infty$ through $nd$ even,
\[
 e^{-ns}Y\ \Longrightarrow\
 D_0 e^{-\lambda_1\delta_1-\lambda_2\delta_2}
 \prod_{j\ge3}(1+\delta_j)^{N_j} e^{-\lambda_j\delta_j}.
\]
The limit is positive almost surely and nonconstant. In particular
$\log Y=ns+O_{\pr}(1)$, with any convention on $Y=0$.
\end{corollary}

\begin{proof}
In the pairing model let $Z$ count the isolated colourings
whose class proportions differ from $1/q$ by at most the common
tolerance $\varepsilon>0$ chosen in \sectionref{sec:matching}. This is the variable called $Y$
in \JS. Apply the calculation of \JS~Proposition~22.2 for
moments $m=1,2$ with this tolerance. For $m=1$ the directed
compatible types are the ordered colour pairs, and the operator on
their zero-sum space is $\mathsf T_0$. Thus $e^{-ns}\E Z\to D_0$.
In particular no divisibility of $n$ by $q$ is needed.
With $E_0=(qQ)^m/2$ unoriented compatible pairs, the covolumes
in \JS~Lemma~22.1 give a ratio $2^{1-E_0/2}$, cancelled by
$2^{E_0/2-1}$ from Stirling's formula and the Gaussian integral.

For $m=2$ the mean-zero space splits into two copies of the
one-coordinate space and their tensor product. Dividing by
$(\E Z)^2$ cancels the determinants of the two copies. We expand
the logarithm only on the remaining tensor product. By
$(d-1)\rho(\mathsf T_0)^2<1$, \JS~(90) gives
\[
 \frac{\E Z^2}{(\E Z)^2}\ \longrightarrow\
 \det(I-(d-1)\mathsf T_0\otimes\mathsf T_0)^{-1/2}
 =\exp\left(\sum_{j\ge1}\lambda_j\delta_j^2\right)<\infty.
\]
This is exactly the second moment of the random product starting
at $j=1$. In the pairing the asymptotic cycle means are $\lambda_j$,
counting loops and pairs of parallel edges at lengths one and two.
By \JS~Lemma~23.1 and the joint convergence argument following (90),
$Z/\E Z$ and these first two counts converge jointly to the product
starting at $j=1$ and $N_1,N_2$, respectively, with $0^0=1$.
A pairing gives a simple graph exactly when both counts vanish.
This event has limiting probability $e^{-\lambda_1-\lambda_2}>0$.
Conditioning on it gives the uniform simple graph. In the product
the first two powers become one, leaving
$e^{-\lambda_1\delta_1-\lambda_2\delta_2}$.

To remove the tolerance, let $x_i$ be the proportion of colour $i$
and $\Phi_1$ the first moment rate. In \JS~(72) for one colouring,
the negative divergence and log affinity terms are nonpositive,
and the coverage probability is at most $p_0$. Thus for $a=1/q$,
\[
 \Phi_1-s\le\frac d2\sum_i x_i\log\frac{1-x_i}{1-a}
          \le-\frac d{2(1-a)}\sum_i(x_i-a)^2
\]
by $\log z\le z-1$. If even one class is outside the tolerance, the
rate falls below $s$ by at least $d\varepsilon^2/(2(1-1/q))$. There are at most $(n+1)^{qQ^d}$ tables of
centre and ordered word counts, with uniform $O_{d,q}(\log n)$
Stirling errors in log counts. Hence $e^{-ns}\E(Y-Z)\to0$, also
after conditioning on simplicity. Markov's inequality gives
$e^{-ns}(Y-Z)\to0$ in probability under this conditioning.
Since $e^{-ns}\E Z\to D_0$ in the pairing model, the stated limit
follows.

Finally $1+\delta_j=\operatorname{tr}(\mathsf T^j)>0$ for $j\ge3$.
Indeed a closed walk of every such length exists and each compatible
transition extends to a covering word. The sum of
$\lambda_j\delta_j^2$ is finite, so the log product from $j=3$
converges almost surely by centring its independent terms.
Triangles already give nonconstant fluctuations. For a transition
$(i,j)\to(j,k)$ with $k\ne i$ the probability is
$(1-\theta_{\rm JS})/Q$, since the probability of returning to $i$
is $p(d-1,Q)/(Qp_0)$ by merging the first two draws.
Thus the $qQ(q-2)$ ordered triples give
\[
 1+\delta_3=(1-Q^{-2})(1-\theta_{\rm JS})^3,
 \qquad \delta_3\sim 3M/q^2>0
\]
as $d$ grows in the stated range. The factor involving $N_3$
therefore remains random and is independent of the positive product
over all longer cycles. This proves nonconstancy for every sufficiently
large fixed $d$.
\end{proof}

This proves part (i). Every isolated colouring uses all names,
since an omitted name gives a legal change. For the opposite sign
the same first moment bound gives $\E Y\le e^{ns+O_{d,q}(\log n)}$
on the pairing whenever $p_0>0$. Thus for fixed $s<0$ there are
no isolated states with high probability, also immediate if $p_0=0$.
Connectivity requires a separate argument and our proof in the
band uses $s\le-1/q$.

%% file: front/sampler.tex
% !TeX root = ../main.tex
\section{An initial colouring from the input alone}\label{sec:sampler}
The walk starts at a proper colouring. Here we construct one without
any auxiliary input using the slack between the regime of interest
and the number of colours needed by a greedy algorithm.
\begin{proposition}
Suppose $d$ is sufficiently large and $d^6\ell\le n$.
With high probability the following deterministic algorithm finds
a proper colouring in $O(nd)$ operations for every $q\le2d$ with
$r\le L+1/10$. In the range \eqref{eq:threshold}, for fixed $d$,
initialisation followed by single-site updates gives pointwise relative
error at most $\eta$ in $O_d(n\log(n/\eta))$ expected word operations.
\end{proposition}
\lead{Algorithm.}
Reserve $b_0=4\ceil{d^{3/4}}$ fresh names, leaving $k=q-b_0$.
In vertex label order assign the first of these $k$ colours absent
from the earlier coloured neighbours. Skip a vertex when none is
available. In the induced graph on skipped vertices, repeatedly
delete a vertex of degree below $b_0$. Colour these vertices in
reverse order from the reserved names. Report failure if deletion
stalls.

\begin{proof}
For analysis fix a perfect matching on $nd$ positions and put
the labelled vertex stubs in a uniform random order into those
positions, revealing $d$ positions per vertex. This produces a
uniform pairing. Before conditioning on simplicity, ignore loops
and extra copies of edges. Every unused position is marked by the
colour of its matched partner if that partner has already been
assigned to a coloured vertex, and is blank otherwise.
All these marks are determined by the past. A skip occurs exactly
when the next uniform sample of $d$ positions hits all $k$ labels.

Write $p_i$ for the proportion marked $i$. For draws with replacement,
\[
 \pr(\text{hit all})\le\prod_i(1-(1-p_i)^d)
 \le \exp(-k(1-1/k)^d).
\]
Indeed, given the number of hits of one label, the probability of
covering any fixed collection of the others decreases with that
number. This gives the product bound by induction. The second
inequality uses convexity and $\sum p_i\le1$.
Before the last $m=\ceil{n d^{-1/4}}$ vertices, replacing the
sample without replacement by one with replacement costs at most
$\binom d2/(dm)$ in probability by coupling until the first collision.
Since $d/k=r+O(\ell^2d^{-1/4})$ and $k(1-1/k)^d\ge0.43\ell$,
the conditional skip probability is at most $d^{-0.4}$ for large $d,n$.
A union bound over $m$ early skips costs at most
$(\ee d^{-0.15})^m$. This absorbs the simplicity conditioning
in \sectionref{sec:graphs} and a union over palettes, since
$d^2\log(nd)+\log(2d)=o(m\ell)$ as $n$ grows under the stated condition.

Thus at most $2m$ vertices are skipped. By the ambient spectral norm
bound \eqref{eq:graph}, every nonempty induced subgraph on these vertices
has average degree at most $2dm/n+O(\sqrt d)<b_0$. This proves
success. A queue for deletion and an array marking forbidden names
give $O(nd)$ operations. The same array implements each uniform
heat-bath step in $O(d)$ expected word operations. Thus $t$ updates together with initialisation cost $O(nd+td)$
in expectation on each graph where initialisation succeeds.
The main theorem gives the claimed accuracy on the intersection
of the two high probability events.
\end{proof}

\lead{Scope.}
This algorithm only supplies a start for the sampler. The common
target in the connectivity proof uses fewer colours and still
requires the construction of \sectionref{sec:graphs}.

%% file: front/references.tex
% !TeX root = ../main.tex
\clearpage
\pdfbookmark[1]{References}{references}